\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,mathtools,mathrsfs,fullpage}
\usepackage[shortlabels]{enumitem}
\usepackage[pagebackref,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{%
  \ifnum#1>0\quad#2\fi}

\hypersetup{pdftitle={Intrinsic loop mirrors},pdfauthor={Nero Budur},bookmarksdepth=2}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\A}{\mathbb A}

\def\bQ{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Pj}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\vct}{\mathbf v}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\gr}{\operatorname{gr}}

\newcommand{\Gm}{\mathbb G_m}

\newcommand{\Hom}{\operatorname{Hom}}

\title{Intrinsic loop mirrors}
\address{Department of Mathematics, KU Leuven, Celestijnenlaan 200B,
3001 Leuven, Belgium; YMSC, Tsinghua University, 100084 Beijing, China;
BCAM, Mazarredo 14, 48009 Bilbao, Spain}
\email{nero.budur@kuleuven.be}
\date{18 December 2026}
\makeatletter
\renewcommand*\l@section{\@tocline{1}{0pt}{1pc}{}{\small}}
\makeatother

\begin{document}

\begin{abstract}
Let \(X\) be the complement of a reduced simple normal crossings
anticanonical divisor in a smooth projective variety. Suppose that
the boundary supports an ample divisor and has a zero-dimensional
stratum. We establish further
loop mirror certificates for $X$: properties of the mirror constructed from the formal-loop cohomology introduced in \emph{Loops and mirrors} \cite{LoopsMirrors}
that can be verified directly from formal loops and their fusion
product. We take advantage of the direct algebraic definition of loop mirrors to
 prove that the affine loop mirror is normal and has
canonical singularities, identify polyvector fields on its smooth
locus, and reconstruct the loop-theta multiplication with coefficients recording numerical curve classes, identifying each coefficient with its Gross–Siebert logarithmic curve count. We also construct a relative mirror from loops and show it is the same
as the Gross--Siebert relative mirror if additional requirements on the starting degeneration hold. Whenever the loop mirror agrees with the enumerative mirror, our loop mirror certificates provide mirror certificates for the latter, as conjectured by Gross and Siebert.
\end{abstract}
\maketitle
\enlargethispage{5pt}
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}
\label{sec:companion-introduction}

The goal of this paper is to go beyond the mirror results of
\emph{Loops and mirrors} \cite{LoopsMirrors} and to establish further
\emph{loop mirror certificates}: properties of the proposed mirror
that can be verified directly from formal loops and their fusion
product. We take advantage of the direct algebraic definition of loop mirrors to
 prove that the affine loop mirror is normal and has
canonical singularities, identify polyvector fields on its smooth
locus, and reconstruct the loop-theta multiplication with coefficients recording numerical curve classes, identifying each coefficient with its Gross–Siebert logarithmic curve count. We also construct a relative mirror from loops and show it is the same
as the Gross--Siebert relative mirror if additional requirements on the starting degeneration hold. Whenever the loop mirror agrees with the enumerative mirror, our loop mirror certificates provide mirror certificates for the latter, as conjectured by Gross and Siebert.

\subsection{What was known from formal loops}

Let \(X\) be the complement of a reduced simple normal crossings
divisor \(D\) in a smooth projective variety \(M\). A formal loop
in \(X\) extends to an arc in \(M\); the orders of contact with
the components of \(D\) and the component of the stratum containing
its centre give its contact label. An ample divisor supported on
\(D\) gives a weight to each label. This gives the contact filtration
on the loop cohomology of $X$ which was introduced in \emph{Loops and mirrors} \cite{LoopsMirrors}. The fusion product on the latter was obtained by colliding marked
points of a formal source and specializing to a single
output loop. Moving the source coordinate by rotation gives the BV
operator \cite[Theorems~1.1--1.2]{LoopsMirrors}.

The absolute results below concern \emph{positive log Calabi--Yau
pairs with maximal boundary}: \(D\) supports an ample divisor
with positive coefficients, a rational volume form \(\Omega\)
has divisor \(-D\), and \(D\) has a zero-dimensional stratum.
The contact-closure classes give a distinguished loop-theta basis of
\(LH^0_\Omega(X)\), and the class of arcs in \(X\) is the unit.
The affine loop mirror is the spectrum of this algebra over
\(\C\). The first mirror certificates in \emph{Loops and mirrors} were
the contact degeneration to the boundary face algebra and the
semi-log-canonical Gorenstein property with trivial dualizing
sheaf. The face algebra remembers the individual components of
boundary intersections. When the mirror is smooth, the full
loop BV algebra is the algebra of its global polyvector fields,
with divergence as BV operator
\cite[Theorems~1.5--1.8]{LoopsMirrors}.

The \emph{arc trace} extracts the coefficient of the unit in the
theta basis. Applied to a fusion product of loop-theta functions, it gives a
sum of logarithmic point descendants without a smoothness
assumption on the mirror. In the smooth case the two-input trace
pairing recovers the whole product, which identifies the loop mirror
with the Gross--Siebert algebra after setting all curve-class
parameters to one. Without nondegeneracy this argument only
identifies the quotients by the trace radicals
\cite[Theorem~1.9 and \S19]{LoopsMirrors}.

The paper \emph{De Rham loop cohomology} \cite[Theorems~1.1--1.2 and~4.1]{DeRhamLH}
provides a different way to calculate fusion products. The Betti product
agrees with a de Rham construction by compact-support
specialization. On an affine collision factor that specialization
can be computed by a residue. We use this de Rham formula for fusion products here to detect
terms \emph{below} the leading contact weight: the boundary face
algebra alone cannot see them.

\subsection{The affine loop mirror and the Loop--Floer conjecture}
\label{surf:subsec-intro}

Let $M$ be a smooth connected projective complex $n$-fold,
$D=\bigcup_{i=1}^rD_i$ a reduced simple-normal-crossings divisor,
and $X=M\setminus D$. Fix a rational $n$-form $\Omega$ with
$\operatorname{div}_M\Omega=-D$. Assume that $D$ supports an ample
divisor $A=\sum_i k_iD_i$ with all $k_i\in\Z_{>0}$ and has a
zero-dimensional stratum. These are the positivity and maximal
boundary hypotheses. The affine loop mirror \(\check X\) is
the spectrum of \(LH^0_\Omega(X;\bQ)\otimes_{\bQ}\C\). For the filtration $F^A$ by
contact order with $A$, the contact Rees family is 
\[
Y_A=\operatorname{Spec}\mathcal R_A,
\qquad
\mathcal R_A=\bigoplus_{m\ge0}F_m^A\mathbb C[\check X]\,t^m.
\]

\begin{maintheorem}[Normality of the affine loop mirror]
\label{normal:thm}
The affine loop mirror $\check X$ is an integral normal
log-canonical Gorenstein variety of dimension $n$, with
$\omega_{\check X}\simeq\mathcal O_{\check X}$.

On a boundary-stratum refinement with simplicial dual complex
and connected boundary intersections, choose a positive ample
boundary divisor $A$ on the refined pair. For each codimension-one face $\rho$ of the boundary
cone complex, let $C_\rho$ be the corresponding closed boundary
curve and $\eta_\rho$ the generic point of the corresponding
double locus in the boundary face scheme. Then, as a complete local
$\C[[t]]$-algebra,
\begin{equation}\label{normal:eq-ridge}
 \widehat{\mathcal O}_{Y_A,\eta_\rho}
 \simeq \kappa(\eta_\rho)[[t,U,V]]/(UV-t^{A\cdot C_\rho}).
\end{equation}
\end{maintheorem}

This proves the normality conjecture of \cite[Conjecture~16.9]{LoopsMirrors}.
The contact degeneration in \cite[\S16]{LoopsMirrors} already gives a
connected semi-log-canonical Gorenstein mirror with trivial dualizing
sheaf. To prove regularity in codimension one, we fuse two inputs
centred at opposite ends of $C_\rho$, with large contact along every
divisor containing the curve. The first nonzero term has contact loss
$A\cdot C_\rho$. Its coefficient is positive by the de Rham
specialization formula of \cite[Theorem~4.1]{DeRhamLH}.
Section~\ref{normal:subsec-proof} proves this fusion statement and
\eqref{normal:eq-ridge}.

We extend the smooth polyvector comparison of
\cite[Theorem~1.8]{LoopsMirrors} to the normal mirror of Theorem~\ref{normal:thm}. The inclusion of the arc
stage sends the de Rham class of \(\Omega\) to a class \(u_\Omega\)
in degree \(n\). Double duals below are taken over the degree-zero
algebra of the complexified loop cohomology.

\begin{maintheorem}[Reflexive polyvectors and smoothness]\label{pv:thm}
Under the hypotheses of Theorem~\ref{normal:thm}, assume $n\ge1$.
The iterated BV bracket with functions defines a comparison
$\sigma_k:LH^k_\Omega(X;\C)\to\Gamma(\check X_{\rm reg},\bigwedge^k T_{\check X_{\rm reg}})$ for $k\ge0$.
\begin{enumerate}[(i)]
\item The maps $\sigma_k$ induce an isomorphism of sheaves of graded
BV algebras $\widetilde{LH^\bullet_\Omega(X;\C)}|_{\check X_{\rm reg}}\simeq\bigwedge^\bullet T_{\check X_{\rm reg}}$.
In degree \(k\), the double dual is canonically the space of global
\(k\)-vector fields on \(\check X_{\rm reg}\), or equivalently
\(\Hom_{\C[\check X]}(\bigwedge^k\Omega^1_{\C[\check X]/\C},\C[\check X])\).
On these sections the product, bracket and BV operator are exterior
product, Schouten bracket and divergence for the unique volume form
dual to \(\sigma_n(u_\Omega)\). The rank in degree \(k\) over the
degree-zero algebra is \(\binom nk\) for \(0\le k\le n\), and zero
otherwise.
\item The kernel of $\sigma_k$ is torsion over the degree-zero algebra, and its
cokernel is supported on $\check X_{\rm sing}$. Thus $\sigma_k$ is
an isomorphism exactly when \(LH^k_\Omega(X;\C)\) is reflexive. In top degree it
is split surjective and
the free summand generated by \(u_\Omega\) complements the torsion.
\item Smoothness of $\check X$ is equivalent to generation of the complex loop algebra over its degree-zero part by degree one. It is also equivalent to \(u_\Omega\) being in the image of the \(n\)-fold exterior product of degree-one classes over degree zero.
\end{enumerate}
\end{maintheorem}

The top-degree comparison also describes the singularities of
$Y=\check X$ directly from the loop operations. For the normal
Gorenstein $n$-fold $Y$, the Nash ideal of level one is the ideal
$\mathfrak n_{1,Y}$ given by
\[
 \operatorname{im}\bigl(\textstyle\bigwedge^n\Omega^1_{Y/\C}
          \longrightarrow\omega_Y\bigr)=\mathfrak n_{1,Y}\,\omega_Y.
\]
The map restricts to the identity on top forms over $Y_{\rm reg}$
\cite[Definition~2.9]{deFernexDocampo}.

\begin{corollary}[The Nash ideal from loop brackets]\label{nash:cor}
Under the hypotheses of Theorem~\ref{pv:thm}, let \(I\subset\C[\check X]\) be the
ideal generated by
\begin{equation}\label{nash:eq-ideal}
 \{\cdots\{\{a,f_1\},f_2\},\ldots,f_n\},
 \qquad a\in LH^n_\Omega(X;\C),\quad f_1,\ldots,f_n\in\C[\check X] .
\end{equation}
Then $I\mathcal O_Y=\mathfrak n_{1,Y}$ and
$\operatorname{Bl}_I Y$ is the Nash blow-up of $Y$. To generate $I$
it suffices to take $a=u_\Omega$ and $n$-tuples from any finite set of
algebra generators of \(\C[\check X]\). If $Y$ is locally a complete intersection,
then $I=\operatorname{Fitt}^{\C[\check X]}_{n}(\Omega^1_{\C[\check X]/\C})$.
\end{corollary}

In particular, a presentation of a complete intersection mirror
gives these loop-bracket values as Jacobian minors, up to the choice
of a local generator of the dualizing sheaf. The corresponding statement
for ordinary $SH^*_\Omega(X;\C)$ follows from the BV comparison
of \cite{LF}; see Section~\ref{nash:subsec}.

The following theorem extends the graded algebra comparison for smooth
surface mirrors in \cite[Theorem~1.10]{LoopsMirrors}, a case of the
Loop--Floer Conjecture \cite[Conjecture~1.3]{LoopsMirrors}. Here symplectic cohomology is taken for the standard Weinstein
completion, with the \(\Omega\)-grading and pair-of-pants product.
We use the Gross--Siebert theta algebra over \(\C\) with all
numerical curve monomials specialized to \(1\).

\begin{maintheorem}[Surface Loop--Floer comparison]\label{surf:thm-loop-floer}
Suppose $n=2$ in Theorem~\ref{normal:thm}.
\begin{enumerate}[(i)]
\item Let $\epsilon$ extract the coefficient of the arc class.
The pairing $(a,b)\mapsto\epsilon(ab)$ on \(LH^0_\Omega(X;\bQ)\) is nondegenerate.
The theta-basis identification and the marked surface mirror
equivalence identify the degree-zero loop and symplectic cohomology algebras over
\(\C\) with the same specialized Gross--Siebert algebra.
The surface $\check X$ has at worst Du Val singularities.
\item Over this common degree-zero ring the comparisons induce
isomorphisms of graded unital algebras
\[
 \bigoplus_{k\ge0}(LH^k_\Omega(X;\C))^{**}
 \ \simeq\ \Gamma(\check X_{\rm reg},\textstyle\bigwedge^\bullet T_{\check X_{\rm reg}})
 \ \simeq\ \bigoplus_{k\ge0}(SH^k_\Omega(X;\C))^{**},
\]
where the products on the double duals extend those on \(\check X_{\rm reg}\).
If $\check X$ is smooth, these are isomorphisms of the original
loop and symplectic cohomology algebras.
\item Both theories vanish outside degrees $0,1,2$. For
$y\in\check X_{\rm sing}$ let $r_y$ count the exceptional curves
over $y$ in the minimal resolution and write \(\C_y\) for its residue module.
As modules over \(\C[\check X]\),
\[
 SH^1_\Omega(X;\C)\simeq\operatorname{Der}_{\C}(\C[\check X]),\qquad
 SH^2_\Omega(X;\C)\simeq \C[\check X]\oplus\bigoplus_{y\in\check X_{\rm sing}}\C_y^{\,r_y}.
\]
\end{enumerate}
\end{maintheorem}

For a singular mirror, Theorem~\ref{pv:thm}(ii) splits off the
free summand generated by \(u_\Omega\) in \(LH^2_\Omega(X;\C)\). This surface mirror argument alone does not identify the degree-one
modules, the finite-length summands in degree two, and the products
of degree-one classes.

\subsection{The absolute case}

We now retain numerical curve classes as coefficients in the affine
mirror family. We use rational coefficients for loop cohomology and
extend scalars to $\C$ for mirror schemes.
Gross--Siebert construct intrinsic theta algebras by counting
genus-zero punctured logarithmic maps \cite{GSIntrinsic,GSCanonical}.
For affine log Calabi--Yau varieties containing an open algebraic
torus, Keel--Yu define a theta algebra using non-Archimedean analytic
disks \cite{KeelYu}; Johnston compares it with the logarithmic
construction under the hypotheses of
\cite[Corollary~1.2]{JohnstonComparison}.

Let $\Lambda_D$ be the contact-label set, retaining the connected
component of each boundary stratum. The fundamental classes
$\vartheta_p$ give a basis of \(LH^0_\Omega(X;\bQ)\) with $\vartheta_0=1$. Its
arc trace is $\epsilon(\sum_p b_p\vartheta_p)=b_0$.
Choose a finitely generated saturated sharp monoid $Q$ in the
lattice of numerical curve classes of $M$, containing all effective
classes, with $A\cdot\beta>0$ for $0\ne\beta\in Q$ and finite
slices of bounded $A$-degree. Define
\[
 \operatorname{aug}:\bQ[Q]\longrightarrow\bQ,\quad q^\beta\longmapsto1,
 \qquad
 \mathcal R^{\mathrm{loop}}_{M,D,Q}
       =\bigoplus_{p\in\Lambda_D}\bQ[Q]\Theta_p,
 \qquad
 \widetilde\epsilon\Bigl(\sum_p a_p\Theta_p\Bigr)=a_0.
\]
Here $q^\beta q^\gamma=q^{\beta+\gamma}$. The symbols $\Theta_p$
initially form a module basis, without a prescribed multiplication.
For $k=2,3$, let $\widetilde T_k$ denote the $\bQ[Q]$-multilinear
form obtained by recording numerical curve classes in collision
specialization. For $k\ge2$, let
$L_\beta(p_1,\ldots,p_k)\in\bQ$ be the genus-zero logarithmic
descendant with these input contacts, zero output contact, a
general output point, and insertion $\psi_{\mathrm{out}}^{k-2}$;
$\psi_{\mathrm{out}}$ is the first Chern class of the cotangent
line at the output marking.
Write $R^{\mathrm{GS}}_{M,D}$ for the Gross--Siebert algebra over
$\bQ[Q]$, with basis $\vartheta_p^{\mathrm{GS}}$, and
$\epsilon_{\mathrm{GS}}$ for its $\vartheta_0^{\mathrm{GS}}$
coefficient functional. Its structure constants are denoted
$N_{p,q}^{r,\beta}\in\bQ$. The radical below is the ideal of those classes whose two-input trace pairing with every class is zero.

\begin{maintheorem}[Comparison for every curve class]
\label{beta:thm-classwise-comparison}
Under the absolute hypotheses above, for $k=2,3$ and nonzero
input labels $p_1,\ldots,p_k\in\Lambda_D$, one has
\begin{equation}\label{beta:eq-classwise-traces}
 \widetilde T_k(\Theta_{p_1},\ldots,\Theta_{p_k})
 =\sum_{\beta\in Q}L_\beta(p_1,\ldots,p_k)q^\beta
 =\epsilon_{\mathrm{GS}}
       (\vartheta_{p_1}^{\mathrm{GS}}\cdots
        \vartheta_{p_k}^{\mathrm{GS}}).
\end{equation}
The forms are symmetric and independent of the finite
presentation, generic output, generic marked configuration,
source resolution, and boundary modification used to make the
labels divisorial, when curve classes are pushed to $M$.
Their augmentations satisfy
\begin{equation}\label{beta:eq-augmented-traces}
 \operatorname{aug}\widetilde T_k
      (\Theta_{p_1},\ldots,\Theta_{p_k})
       =\epsilon(\vartheta_{p_1}\cdots\vartheta_{p_k}).
\end{equation}
Under the identification of theta bases, loop fusion and the augmented
Gross--Siebert product induce the same multiplication on the quotient by the trace radical.
For every $d\ge2$ and nonzero input labels this gives
\begin{equation}\label{beta:eq-all-aug-traces}
 \epsilon(\vartheta_{p_1}\cdots\vartheta_{p_d})
       =\sum_{\beta\in Q}L_\beta(p_1,\ldots,p_d).
\end{equation}
\end{maintheorem}

Section~\ref{sec:logarithmic-invariants} defines the coefficient
monoid, the punctured-map algebra and the descendants
\eqref{beta:eq-log-descendant}. Definition~\ref{beta:def-refined-traces}
gives the collision forms and their unit conventions.

\begin{maintheorem}[Curve-class-valued loop algebra]
\label{beta:thm-coefficient-comparison}
Under the absolute hypotheses above, the trace radical vanishes and the
complex affine loop mirror has at worst canonical singularities.
The following hold.
\begin{enumerate}[(i)]
\item There is a unique $\bQ[Q]$-bilinear multiplication
$m_Q:\mathcal R^{\mathrm{loop}}_{M,D,Q}\otimes_{\bQ[Q]}
\mathcal R^{\mathrm{loop}}_{M,D,Q}\to
\mathcal R^{\mathrm{loop}}_{M,D,Q}$ satisfying
\begin{equation}\label{beta:eq-reconstruction-identity}
 \widetilde T_2\bigl(m_Q(a,b),c\bigr)
      =\widetilde T_3(a,b,c)
 \qquad
 (a,b,c\in\mathcal R^{\mathrm{loop}}_{M,D,Q}).
\end{equation}
It is associative and commutative, with unit $\Theta_0$.
Writing $ab=m_Q(a,b)$, one has
\[
 \widetilde T_2(a,b)=\widetilde\epsilon(ab),\qquad
 \widetilde T_3(a,b,c)=\widetilde\epsilon(abc).
\]
\item The basis identification is an $\bQ[Q]$-algebra isomorphism
\begin{equation}\label{beta:eq-polynomial-comparison}
 \Phi_Q:\mathcal R^{\mathrm{loop}}_{M,D,Q}
       \xrightarrow{\sim}R^{\mathrm{GS}}_{M,D},
 \qquad \Theta_p\longmapsto\vartheta_p^{\mathrm{GS}}.
\end{equation}
In particular,
\[
 \Theta_p\Theta_q
   =\sum_{r\in\Lambda_D}\sum_{\beta\in Q}
       N_{p,q}^{r,\beta}q^\beta\Theta_r,
\]
where each sum is finite.
\item The canonical map $\Theta_p\otimes1\mapsto\vartheta_p$ is an
algebra isomorphism
\[
 \mathcal R^{\mathrm{loop}}_{M,D,Q}
      \otimes_{\bQ[Q],\operatorname{aug}}\bQ
       \cong LH^0_\Omega(X).
\]
The algebra $\mathcal R^{\mathrm{loop}}_{M,D,Q}$ is free, hence
flat, over $\bQ[Q]$.
\item For $d\ge2$ and nonzero contact labels
$p_1,\ldots,p_d$, the higher trace satisfies
\begin{equation}\label{beta:eq-higher-refined-traces}
 \widetilde\epsilon(\Theta_{p_1}\cdots\Theta_{p_d})
     =\sum_{\beta\in Q}
         L_\beta(p_1,\ldots,p_d)q^\beta.
\end{equation}
The sum is finite. Insertions of $\Theta_0$ are removed by the
unit identity.
\end{enumerate}
\end{maintheorem}

By Proposition~\ref{pv:prop-trace}, nondegeneracy is equivalent to the
complexified trace being nonzero on every positive power of the ideal
of the singular locus.
The general nondegeneracy assertion does not follow from checking
a finite matrix of arc coefficients. In
Sections~\ref{trace:subsec}--\ref{trace:transverse} we first
identify the possible radical on the Gross--Siebert side by
taking residues of a volume form. An interior log canonical
centre would force a transverse constant-term functional to
be multiplicative. A collision on the corresponding boundary
stratum contradicts this. The quotient comparison of
Theorem~\ref{beta:thm-classwise-comparison} is all that we
use of the comparison at this step.

The curve-class family has normal integral total space and geometrically
normal integral fibres near the augmentation. If the boundary
intersections detect numerical curve classes, every geometric fibre
over the coefficient torus is isomorphic to the geometric augmentation
fibre (Corollary~\ref{normal:cor-coefficient-family}).

\subsection{The relative case}

For a projective log smooth degeneration, Gross--Siebert use the
central-fibre multiplicities to grade the punctured-map algebra by
a nonnegative height $h$. Their relative mirror is the height Proj of the graded algebra,
projective over the spectrum of its height-zero subalgebra
\cite[Construction~1.23]{GSIntrinsic}. The grading is distinct
from both the curve-class coefficients and the filtration used
in the absolute Rees compactification. The loop construction
below uses this relative height. A subscript $0$ denotes height zero,
while $LH^0$ denotes cohomological degree zero.

Fix normalized relative degeneration data
$g:(\mathcal Y,\mathcal D)\to(S,\{s_0\})$ with general fibre
dimension $n$, satisfying the \emph{additional degeneration requirements}
of Definition~\ref{proj:def-additional-degeneration-requirements}.
These are imposed in addition to the Gross--Siebert hypotheses
in Definition~\ref{proj:def-degeneration}; they do not follow
from those hypotheses. In particular,
$S=\A^1\setminus\{c_1,\ldots,c_s\}$ has coordinate $\tau$,
with $\tau(s_0)=0$, and
$U=\mathcal Y\setminus\mathcal D$ is affine with volume form
$\Omega_V$. The additional requirements include a smooth projective
compactification
\[
 \pi:\overline V\longrightarrow\Pj^1,\qquad
 \pi^{-1}(S)=\mathcal Y,\qquad
 E=(\overline V\setminus U)_{\mathrm{red}}
       =\bigcup_{i=1}^rE_i,\qquad
 L=\sum_{i=1}^r w_iE_i\ \text{ample},\quad w_i\in\Z_{>0}.
\]
Let \(B\) be the normalized good contact complex with integral labels \(B(\Z)\). For $p\in B(\Z)$ let
$v(p)=(v_1(p),\ldots,v_r(p))$ be its boundary-contact vector and put
$w(v(p))=\sum_iw_iv_i(p)$.
For a loop with source coordinate $z$, the units $\tau$ and
$\tau-c_a$ give valuation degrees
$h=\ord_z\tau$ and $\ell_a=\ord_z(\tau-c_a)$. Define
\[
 \mathsf A_j=
  \bigl(LH^0_{\Omega_V}(U;\bQ)\otimes_\bQ\C\bigr)_
       {h=j,\ \ell_a=0\ (1\le a\le s)},\qquad
 \mathsf A=\bigoplus_{j\ge0}\mathsf A_j,\qquad
 Y=Y_g^{\mathrm{loop}}=\operatorname{Proj}_h\mathsf A.
\]
The sector conditions select loops whose formal centres lie in
$\mathcal Y$. The multiplication on $\mathsf A$ is the restriction
of loop fusion, and its basis consists of the classes
$\vartheta_p$ for $p\in B(\Z)$.

\begin{maintheorem}[The relative loop mirror family]
\label{proj:prop-algebra}
For the normalized degeneration satisfying the additional
degeneration requirements above,
the algebras $\mathsf A$ and $\mathsf A_0$ are finitely
generated over $\C$, $Y$ is nonempty, and
\[
 Y=\operatorname{Proj}_h(\mathsf A)
       \longrightarrow\Spec(\mathsf A_0)
\]
is projective. Define
\[
 d=\max_{\sigma\in B}\dim\sigma,\qquad
 d_0=\max_{\sigma\in B}
            \dim(\sigma\cap\{h=0\}).
\]
Then $\dim\mathsf A=d$ and $\dim\mathsf A_0=d_0$, and
log smoothness over the base curve implies $d_0\le n$.
Consequently the single additional condition
\begin{equation}\label{proj:eq-dimension-test}
 d=\dim B=n+1
\end{equation}
implies $\dim Y=n$.
If moreover $\operatorname{div}_{\overline V}(\Omega_V)=-E$ and $E$
has maximal boundary, then $S=\A^1$, $d=n+1$ and $d_0=n$.
In this case $Y\to\Spec\mathsf A_0$ is a projective birational
morphism of normal integral $n$-folds, $\mathsf A$ is a normal domain,
and $\Gamma(Y,\mathcal O_Y)=\mathsf A_0$.
\end{maintheorem}

The normalized degeneration data and additional degeneration
requirements are specified in Definitions~\ref{proj:def-degeneration} and
\ref{proj:def-additional-degeneration-requirements}. The complex
$B$, height $h$, and sector conditions are
defined in Section~\ref{proj:sec-loop-proj}; the theta basis is
Proposition~\ref{proj:lem-contact-basis}, and the relative loop mirror family is
Definition~\ref{proj:def-mirror}.

Give $\mathsf A$ its contact filtration
\[
 F_m\mathsf A=\operatorname{span}_\C
       \{\vartheta_p:w(v(p))\le m\}\quad(m\ge0).
\]
Write $F_m\mathsf A_0=F_m\mathsf A\cap\mathsf A_0$.
For an indeterminate $u$, define the contact Rees algebra and its
height-zero part by
\[
 \mathcal Q=\bigoplus_{m\ge0}(F_m\mathsf A)u^m\subset\mathsf A[u],
 \qquad \deg_hu=0,\qquad
 \mathcal Q_0=\bigoplus_{m\ge0}(F_m\mathsf A_0)u^m.
\]

\begin{maintheorem}[The formal contact family]
\label{proj:prop-rees}
The height-graded algebra $\mathcal Q$ is finitely generated.
The scheme
\[
 \mathfrak Y=\operatorname{Proj}_h(\mathcal Q)
       \longrightarrow\Spec(\mathcal Q_0)
\]
is projective, and its composite morphism to $\Spec\C[u]$
is flat.  Its fibers satisfy
\[
 \mathfrak Y|_{u\ne0}\cong Y\times\Gm,
 \qquad
 \mathfrak Y|_{u=0}
       \cong\operatorname{Proj}_h(\gr_F\mathsf A).
\]
If $\mathsf A$ is a normal domain, then $\mathcal Q$ and $\mathcal Q_0$
are normal domains and $\mathfrak Y$ is normal and integral.
Under the ambient volume and maximal-boundary hypotheses of
Theorem~\ref{proj:prop-algebra}, $\mathfrak Y\to\Spec\mathcal Q_0$ is
also birational.
\end{maintheorem}

Here $\Gm=\Spec\C[u,u^{-1}]$ and
$\gr_F\mathsf A=\bigoplus_{m\ge0}F_m\mathsf A/F_{m-1}\mathsf A$,
with $F_{-1}\mathsf A=0$.
The contact filtration and its associated graded algebra are
specified in Proposition~\ref{proj:lem-contact-basis}.
Section~\ref{proj:sec-formal-families} constructs the Rees family
and its completion $\widehat{\mathfrak Y}$ along $u=0$ as the
inverse limit of its infinitesimal thickenings on structure sheaves.
Thus formal Proj is not defined by applying ordinary Proj to an
ungraded completed ring. The boundary-contact refinement is
constructed in Section~\ref{proj:subsec-multirees}.

The full comparison uses a common coefficient monoid in the
ambient numerical class lattice. Put
$\Lambda=N_1(\overline V)_{\Z}/\mathrm{tors}$ and
$\Lambda_\R=\Lambda\otimes_\Z\R$, and choose a
rational polyhedral cone $\sigma\subset\Lambda_\R$ containing
the closed effective cone and satisfying
$L\cdot\beta>0$ for $0\ne\beta\in\sigma$.
In the following theorem, $Q=\sigma\cap\Lambda$; it contains all
absolute effective classes, not only vertical classes. The relative
Gross--Siebert algebra uses the numerical class of a map after
composition with $\mathcal Y\hookrightarrow\overline V$.

\begin{maintheorem}[Comparison with the Gross--Siebert relative mirror family]
\label{proj:thm-ambient-comparison}
Retain the relative data above and assume, in addition,
\begin{equation}\label{proj:eq-ambient-hypotheses}
 \operatorname{div}_{\overline V}(\Omega_V)=-E,
 \qquad E\text{ has maximal boundary}.
\end{equation}
The radical of the full ambient arc trace is then zero by
Theorem~\ref{beta:thm-coefficient-comparison}.
For the common ambient coefficient monoid $Q$, the relative
punctured-map product has polynomial coefficients and gives the normal domain
\[
 R_{\mathrm{rel},Q}^{\mathrm{GS}}
    =\bigoplus_{p\in B(\Z)}
                    \C[Q]\vartheta_p^{\mathrm{GS}}.
\]
Its height Proj is projective and birational over the spectrum of
its height-zero subalgebra. The comparisons with loop fusion are as follows.
\begin{enumerate}[(i)]
\item For the augmentation
$\operatorname{aug}:\C[Q]\to\C$, $q^\beta\mapsto1$,
the basis map is a height-graded algebra isomorphism
\begin{equation}\label{proj:eq-ambient-augmentation}
 R_{\mathrm{rel},Q}^{\mathrm{GS}}
       \otimes_{\C[Q],\operatorname{aug}}\C
       \xrightarrow{\ \sim\ }\mathsf A,
 \qquad \vartheta_p^{\mathrm{GS}}\longmapsto\vartheta_p.
\end{equation}
Consequently its height Proj, including its morphism to the
spectrum of its height-zero algebra, is $Y_g^{\mathrm{loop}}$.
\item The homomorphism
\[
 \varphi_L:\C[Q]\longrightarrow\C[u],
 \qquad q^\beta\longmapsto u^{L\cdot\beta},
\]
gives a height-graded algebra isomorphism
\begin{equation}\label{proj:eq-ambient-rees}
 R_{\mathrm{rel},Q}^{\mathrm{GS}}
       \otimes_{\C[Q],\varphi_L}\C[u]
       \xrightarrow{\ \sim\ }\mathcal Q,
 \qquad
 \vartheta_p^{\mathrm{GS}}
       \longmapsto u^{w(v(p))}\vartheta_p.
\end{equation}
It identifies the base-changed relative Gross--Siebert height
Proj family with the loop contact Rees family $\mathfrak Y$
of Theorem~\ref{proj:prop-rees}, including their
height-zero bases.
\item The map $\varphi_L$ is continuous from the monomial-adic
coefficient topology to the $u$-adic topology. The isomorphism
in \eqref{proj:eq-ambient-rees} therefore identifies the
corresponding completed base change of the Gross--Siebert
formal Proj family with $\widehat{\mathfrak Y}$.
\end{enumerate}
\end{maintheorem}

The additional hypotheses are conditions on the full compactification
and its full absolute loop mirror. Maximal boundary of $E$ means
that $n+1$ distinct components meet. The common class convention
and relative punctured-map algebra are specified in
Section~\ref{proj:subsec-ambient-comparison}; the monomial-adic
topology is defined by the ideal
$(q^\beta:\beta\in Q\setminus\{0\})\subset\C[Q]$.
Theorem~\ref{proj:thm-ambient-comparison} compares the complete
contact families after the stated coefficient substitution; it
does not retain independent parameters for curve classes of the
same $L$-degree. Corollary~\ref{proj:cor-boundary-comparison}
gives the boundary-intersection version. Without the additional
ambient hypotheses, the common closed coefficient fibre is
identified in Proposition~\ref{proj:prop-classical-comparison}.
Thus the comparison requires no independent smoothness
hypothesis on the ambient mirror.

As an example, for the degeneration of the complement of a smooth plane cubic,
the relative loop algebra has four vertical theta generators and
one horizontal theta generator in its contact Rees presentation.
The two relations are calculated by collisions. The full presentation
and its comparison with the specialized Gross--Siebert family are
given in Theorem~\ref{thm:cubic-projective-comparison}.

\par\medskip\noindent\textbf{Organization.}
Section~\ref{sec:precise-statements} records notation. Section~\ref{sec:loop-inputs} proves normality and
the polyvector results. Sections~\ref{sec:logarithmic-invariants}--\ref{beta:subsec-refined-traces}
identify collision traces with logarithmic descendants.
Section~\ref{beta:subsec-reconstruction} proves nondegeneracy and
reconstructs the absolute product. Section~\ref{sec:absolute-consequences}
treats the surface, coefficient-family, and analytic disk comparisons.
Sections~\ref{proj:sec-loop-proj}--\ref{proj:sec-comparison} construct
and compare the relative mirrors. Sections~\ref{mir:sec-cubic-limit}
and~\ref{nash:examples} give the cubic and Nash-ideal examples.
%Recovery from primitive moments, tropical reciprocity, and Hodge theory of the coefficient fibres are treated separately in \cite{LoopMirrorData}.

\begingroup
% amsart writes starred subsection headings to the Contents.
\renewcommand{\addcontentsline}[3]{}
\subsection*{AI use}  AI was an essential collaborator in the development of the project on {\it Loops and mirrors}, which was conceived, guided, and curated by N. Budur. This paper is part of this project, however its AI-generated content has not yet been verified.

\subsection*{Acknowledgements} This work was supported by the grants: KU Leuven  Methusalem
METH/21/03, FWO  G0B3123N, FWO G021127N. LLMs available with a ChatGPT Pro subscription were used.
\endgroup

\section{Notation}
\label{sec:precise-statements}

In the absolute arguments write
\[R_X=LH^0_\Omega(X;\bQ), \quad R=R_X\otimes_{\bQ}\C=\C[\check X],\quad\text{
and }L^k=LH^k_\Omega(X;\C).\]
We use \[U=\check X_{\mathrm{reg}}\] for the regular locus and
\[S=R^{\mathrm{GS},1}_{M,D}\otimes_{\bQ}\C\] for the augmentation of
the Gross--Siebert algebra. The abbreviation \(R_Q=\bQ[Q]\)
is used for the curve-class coefficient ring.
Write \[I_\epsilon=\{a\in R_X:\epsilon(ab)=0	\text{ for every }b\in R_X\}\]
for the trace radical. Cohomology over \(\C\) here means scalar
extension from \(\bQ\). In relative statements
the letter \(S\) in the degeneration data instead denotes the base curve.

\section{Loop fusion, normality, and reflexive polyvectors}
\label{sec:loop-inputs}

\subsection{The compactifying pair and contact labels}
In Sections~\ref{sec:loop-inputs}--\ref{beta:subsec-reconstruction},
$M$ is a smooth projective connected complex variety
of dimension $n$, $D=\bigcup_{i=1}^rD_i$ is a reduced
simple-normal-crossings divisor, and
\[
 X=M\setminus D,\qquad
 \operatorname{div}_M(\Omega)=-D,
 \qquad A=\sum_{i=1}^r k_iD_i\text{ is ample},
 \quad k_i\in\Z_{>0}.
\]
Thus $\Omega$ is a nowhere-vanishing section of $K_M(D)$, and
its restriction to $X$ is a volume form. The existence of $A$
is the positivity assumption; its choice is a polarization.
In particular $X$ is affine. We assume maximal boundary: some
intersection of $n$ distinct components of $D$ is nonempty.

For $I\subseteq\{1,\ldots,r\}$ put
\[
 D_I^\circ=\Bigl(\bigcap_{i\in I}D_i\Bigr)
             \setminus\bigcup_{j\notin I}D_j,
 \qquad D_\varnothing^\circ=X.
\]
For $\vct\in\N^r$ put $I(\vct)=\{i:v_i>0\}$ and
$w_A(\vct)=\sum_i k_iv_i$. The contact-label set is
\[
 \Lambda_D=\{0\}\sqcup
 \{(\vct,C):\vct\in\N^r\setminus\{0\},\quad
        C\in\pi_0(D_{I(\vct)}^\circ)\}.
\]
Only nonempty strata contribute. Put $w_A(\vct,C)=w_A(\vct)$
and $w_A(0)=0$. Equivalently, these are the integral points
of the boundary cone complex: attach the cone
$\R_{\ge0}^{I}$ to each connected boundary stratum and glue
its faces using specialization of strata. We retain the
component $C$ when several strata have the same contact vector.

\subsection{Loop complexes, fundamental classes, and fusion}
For a complex algebra $R$ set
\[
 \mathscr LX(R)=X(R((z))),\qquad
 \mathcal L^+X(R)=X(R[[z]]).
\]
If $F/\C$ is a field, a loop $\gamma\in X(F((z)))$ extends
uniquely to $\bar\gamma:\operatorname{Spec}F[[z]]\to M$
by properness. Its contact vector is
$\vct(\gamma)=(\operatorname{ord}_z\bar\gamma^*D_i)_i$.
For $p=(\vct,C)$, let $\mathcal C_p$ denote the locus of
loops with this vector and center in $C$, and put
$\mathcal C_0=\mathcal L^+X$. Choose $r_0>0$ such that
$r_0A$ is very ample, let $s_0$ be its canonical section, and
complete $s_0$ to a basis $s_0,s_1,\ldots,s_N$ of its sections.
Then $g_j=s_j/s_0$ generate $\mathcal O(X)$. For $P\ge0$
define the pole stage by
\[
 (F_P\mathscr LX)(R)=
 \{\gamma\in X(R((z))):
        z^{r_0P}\gamma^*g_j\in R[[z]]\text{ for all }j\}.
\]
Substituting Laurent series in a presentation of $\mathcal O(X)$
and equating their coefficients represents this functor by an
affine Laurent coefficient scheme. On field-valued loops the
condition is $w_A(\vct(\gamma))\le P$. Its contact
decomposition is
\[
 (F_P\mathscr LX)(F)
  =\mathcal C_0(F)\sqcup
       \coprod_{\substack{p\in\Lambda_D\setminus\{0\}\\
                          w_A(p)\le P}}\mathcal C_p(F).
\]
The scheme structures and pole inclusions are those of
\cite[Definitions~3.1 and~3.6 and Proposition~3.8]{LoopsMirrors}.

A nice chart of a pole stage is a finitely presented \'etale map
$U\to F_P\mathscr LX$ together with
$U\cong Y\times\A^J$, where $Y$ is a finite-type scheme,
$J$ is finite or countable, and
$\A^J=\operatorname{Spec}\C[u_j:j\in J]$.
The finite factor is $Y$. Its
volume index $\delta_Y$, determined by $\Omega$, prescribes
the finite-factor complex $\omega_Y[-2\delta_Y]$, where
$\omega_Y$ is the Betti dualizing complex. Pullback to nice
charts and coherent \'etale descent give the normalized
dualizing complex $\omega_{P,\Omega}$. Define
\[
 B_P=R\Gamma((F_P\mathscr LX)^{\mathrm{an}},\omega_{P,\Omega}),
 \qquad B=\operatorname*{hocolim}_{P\ge0}B_P,
 \qquad LH^*_{\Omega}(X)=H^*(B).
\]
The topology is that of \cite[Convention~3.2]{LoopsMirrors}.
For the coherent descent and the resulting pole-stage and loop complexes,
see \cite[Proposition~3.17 and Definitions~3.18, 4.1 and~4.3]{LoopsMirrors}.
We use the resulting finite-factor cycle formulas.

By \cite[Theorems~1.1 and~1.6]{LoopsMirrors}, the degree-zero algebra $R_X=LH^0_\Omega(X)$ has an associative
commutative fusion product and a canonical basis
\[
 R_X=\bigoplus_{p\in\Lambda_D}\bQ\vartheta_p,
 \qquad 1=\vartheta_0,
 \qquad F_PR_X=\operatorname{span}\{\vartheta_p:w_A(p)\le P\}.
\]
The class $\vartheta_p$ is represented, on each compatible
finite factor, by the normalized fundamental class of the reduced
closure of the finite-factor locus representing the inverse
image of $\mathcal C_p$, with its irreducible components each
counted once \cite[\S15.2]{LoopsMirrors}. On a constant volume-index level
$\delta$, these components have dimension $\delta$ by
\cite[Proposition~15.4]{LoopsMirrors}. Oriented smooth pullbacks and
pushforwards along closed pole inclusions preserve the fundamental
classes by \cite[Lemma~15.3]{LoopsMirrors}. The arc trace of
\cite[Definition~18.1]{LoopsMirrors} and its two-input and three-input forms are
\[
 \epsilon\Bigl(\sum_p a_p\vartheta_p\Bigr)=a_0,
 \qquad T_2(a,b)=\epsilon(ab),\qquad T_3(a,b,c)=\epsilon(abc).
\]
\subsection{Collision families and finite-factor specialization}
Retain $r_0$ and the affine generators $g_j$ chosen above.
For $I=\{1,\ldots,k\}$, a configuration $a=(a_i)_{i\in I}\in R^I$,
and pole bounds $\mathbf P=(P_i)_{i\in I}$, put
\[
 D_a(z)=\prod_i(z-a_i),\quad
 \mathcal O_a=R[[q_0]][z]/(D_a(z)-q_0),\quad
 \mathcal K_a=\mathcal O_a[q_0^{-1}].
\]
The pole-bounded collision family $\mathcal Z_{I,\mathbf P}\to\A^I$
assigns to $R$ the configurations $a$ and maps
$\gamma:\operatorname{Spec}\mathcal K_a\to X$ satisfying
\[
 \prod_i(z-a_i)^{r_0P_i}\gamma^*g_j\in\mathcal O_a
 \quad\text{for every }j.
\]
Its coefficient-scheme interpretation, contact bounds, and
factorization are recalled from \cite[Definitions~6.2 and~6.4 and Lemma~6.5]{LoopsMirrors}.
Over the locus where all $a_i-a_j$ are invertible, the formal
source splits into disks with parameters $z-a_i$, giving
\[
 \mathcal Z_{I,\mathbf P}|_{\mathrm{Conf}_I}
       \cong\Bigl(\prod_i F_{P_i}\mathscr LX\Bigr)
                    \times\mathrm{Conf}_I.
\]
On the total diagonal $a_i=b$ the source parameter is $z-b$
and the fiber is $F_{\sum_iP_i}\mathscr LX$.

The relative finite-factor theorem and its compatibility with
pole inclusions and collision diagonals provide nice charts
$\mathcal U\cong Y\times\A^J$ over the configuration base.
Here $Y$ is finite type over that base and the relative volume
index $\delta_{Y/T}$ is locally constant. Any specified finite
list of coefficient functions can be retained on $Y$ by
adjoining finitely many affine coordinates; a common refinement
compares two choices by their compatible smooth finite-factor
maps. The constructions descend coherently on overlaps.
To retain a function $h$ means to write $h=h_Y\circ
\operatorname{pr}_Y$ for a regular function $h_Y$ on $Y$;
to retain a closed condition means that its ideal is pulled
back from an ideal on $Y$.
We use \cite[Theorem~7.1 and Propositions~7.9, 8.2 and~8.4]{LoopsMirrors} for these results.

On a one-parameter slice $s\mapsto(sc_j)_j$, retain the exact
input and output contact loci on a finite factor $Y$. At a fixed
relative volume-index level, let $W$ be the reduced horizontal
closure of the separated input locus, $Z\subset Y_0$ a component
representing the output label, and $W^\nu\to W$ the normalization.
The input classes are fundamental classes with coefficient one.
The coefficient of $[Z]$ in their specialization is
\begin{equation}\label{normal:eq-residue}
  \sum_{y\in W^\nu,\ y\mapsto\eta_Z}
       [\kappa(y):\kappa(\eta_Z)]\,\ord_y(s).
\end{equation}
Indeed, the separated locus has relative dimension $\dim Z$ by
equidimensionality of the contact factors. On each horizontal
component through $\eta_Z$ the points $y$ thus have discrete
valuation rings. If $s=v\pi^e$ in such a ring, with $v$ a unit,
the normalized de Rham boundary gives
$\operatorname{Res}_y(ds/s)=e$. Finite trace gives the residue
degree in \eqref{normal:eq-residue}
\cite[Theorem~4.1 and formula~(3.3)]{DeRhamLH}
\cite[Tag~02MJ]{Stacks}. This computation is compatible with the
smooth comparisons of finite factors by
\cite[Lemmas~5.3, 5.10 and Proposition~10.5]{LoopsMirrors}.
On the binary slice $(0,s)$ and the ternary slice used below, it computes
fusion and iterated fusion by
\cite[Lemmas~11.2--11.3 and Corollary~11.4]{LoopsMirrors}.

After extension to an algebraically closed residue field $K$,
a point of the normalization over $\eta_Z$ determines a
\emph{collision branch}. Completing its trait and choosing a
uniformizer gives $s=\tau^e$. A lift to a nice chart, obtained by
fixing the affine-factor coordinates, gives a \emph{wedge}
\begin{equation}\label{normal:eq-wedge}
 \gamma:\Spec K[[\tau,z]][D_{\tau^e}(z)^{-1}]\longrightarrow X,
 \qquad D_s(z)=\prod_j(z-sc_j).
\end{equation}
Here the completed marked-source ring identifies with $K[[\tau,z]]$
by monic division and $\tau$-adic completeness. The generic inputs
have the prescribed contacts; properness of $M$ extends the special
loop uniquely to the outer disk $\Spec K[[z]]\to M$. Conversely a
wedge in the bounded collision family through a geometric generic
output lifts through its chosen \'etale chart over the complete
trait. Its generic point in the separated exact-input locus puts
$\eta_Z$ in $W$. Thus an output has positive coefficient precisely
when such a wedge exists. This criterion applies also to boundary
outputs. For the arc label the coefficient is the arc trace of the product.

\subsection{Normality of the affine mirror}
\label{normal:subsec-proof}

By \cite[Lemma~16.6 and Theorem~16.7]{LoopsMirrors}, successive blowups
of closed boundary strata give a simplicial dual complex with connected
nonempty boundary intersections. The open pair $(X,\Omega)$ and its
unfiltered fusion algebra are preserved. In this subsection $(M,D)$
denotes the refined pair and $A$ an ample divisor with positive
coefficients on its boundary. Choose $r_0$ and the generators $g_j$
from this polarization as above. The central fibre of $\Spec\mathcal R_A$
is the spectrum of the Stanley--Reisner ring of the dual complex. A ridge $\rho$ is a
codimension-one face of the cone complex; its two adjacent maximal
cones correspond to the two boundary points $x_+,x_-$ on
$C=C_\rho=\bigcap_{i\in J}D_i$. Here $J$ indexes the rays of $\rho$.
Write $D_+,D_-$ for the additional divisors through $x_+,x_-$,
respectively. By adjunction $K_C+x_++x_-\sim0$, so $C\simeq\Pj^1$.
Write $C^\circ=C\setminus\{x_+,x_-\}$. For $n=1$ the empty set $J$
gives $C=M$.

\begin{proposition}[Fusion across a ridge]\label{normal:prop-fusion}
Put $d=A\cdot C$. For $N\gg0$ define
\[
 p_+=N\mathbf 1_J+e_+,\qquad p_-=N\mathbf 1_J+e_-,
 \qquad b_i=(p_+)_i+(p_-)_i-D_i\cdot C .
\]
Here $\mathbf 1_J=\sum_{i\in J}e_i$ in the boundary lattice; vectors
specify their labels on the refined pair. The label $b$ has
$b_i=2N-D_i\cdot C>0$ on $J$ and zero elsewhere. One has
\begin{equation}\label{normal:eq-fusion}
  \vartheta_{p_+}\vartheta_{p_-}
 \equiv c\,\vartheta_b\pmod{F^A_{w_A(b)-1}R},
 \qquad c\in\Z_{>0},
\end{equation}
where $w_A(b)=w_A(p_+)+w_A(p_-)-d$ and $F^A_{-1}R=0$.
\end{proposition}

\begin{proof}
\emph{Step 1. Bound the contact loss.}
For $i\in J$ choose $a_i>0$ such that $a_iA\pm D_i$ are nef, and
take $N>a_i d$ for every $i\in J$.
Suppose an output label $r$ occurs with
\[
 \delta=w_A(p_+)+w_A(p_-)-w_A(r)\le d.
\]
Choose a contributing wedge over $K[[\tau]]$ by \eqref{normal:eq-residue}--\eqref{normal:eq-wedge}. Resolve its map to $M$ by point blowups of
$\Spec K[[\tau,z]]$, separating the marked sections $H_+,H_-$ and
the strict transform $O$ of $\tau=0$. We use their strict transforms
throughout. The sections meet the exceptional divisor transversely
in its smooth locus, away from $O$. Denote the resulting morphism by $f$.

Root the dual tree of $O$ and the exceptional curves $E_v$ at $O$.
Write $m_v=\operatorname{ord}_{E_v}(\tau)$,
$g_i(v)=\operatorname{ord}_{E_v}(f^*D_i)$ and
$\beta_v=f_*[E_v]$, with $m_O=1$, $g_i(O)=0$.
For an exceptional vertex $v$, let $v^-$ be its parent and $T_v$
the subtree consisting of $v$ and its descendants. Then, for every $i$,
\begin{equation}\label{normal:eq-subtree-balance}
 m_{v^-}g_i(v)-m_vg_i(v^-)
   =\sum_{H_\epsilon\text{ meeting }T_v}(p_\epsilon)_i
     -D_i\cdot\sum_{w\in T_v}m_w\beta_w .
\end{equation}
Indeed, the only horizontal terms of $f^*D_i$ are
$(p_+)_iH_++(p_-)_iH_-$. Intersect $f^*D_i$ and
$\operatorname{div}(\tau)$ with $E_w$, multiply the first equality
by $m_w$ and the second by $g_i(w)$, and subtract. A section meets
a component of multiplicity one since its intersection multiplicity
with $\operatorname{div}(\tau)$ is one. Summing over $T_v$ therefore
cancels the internal edges and gives \eqref{normal:eq-subtree-balance}.
At the unique neighbour of $O$ the left side is $r_i$, by restriction
of $f^*D_i$ to $O$. Thus the effective curve cycle
$\beta=\sum_w m_w\beta_w$ satisfies
\[
 D_i\cdot\beta=(p_+)_i+(p_-)_i-r_i,\qquad A\cdot\beta=\delta.
\]

If $T_v$ contains a mark, then for $i\in J$ the first sum in
\eqref{normal:eq-subtree-balance} is at least $N$, whereas
\[
 \left|D_i\cdot\sum_{w\in T_v}m_w\beta_w\right|
 \le a_i A\cdot\sum_{w\in T_v}m_w\beta_w\le a_i d.
\]
Hence $g_i(v)/m_v>g_i(v^-)/m_{v^-}$. Starting at $O$, it follows
that every exceptional component on either path to a mark maps
into $\bigcap_{i\in J}D_i$. Their union is connected. The marked sections map to $x_+$ and
$x_-$ respectively, since their generic points have these fixed
zero-dimensional centres. Thus the image of the path joining the
marks lies in $C$ and contains both ends. Since $x_+\ne x_-$,
some component maps onto $C$. Consequently $\beta-[C]$ is
effective. Ampleness and $A\cdot\beta\le A\cdot C$ give
$\beta=[C]$ as cycles and $\delta=d$.
The componentwise degree formula now gives $r=b$. Thus $b$ is the
only possible output of loss at most $d$.

\emph{Step 2. Realize the output $b$.}
Let $K/\C$ be algebraically closed and fix
$\gamma\in\mathcal C_b(K)$ with center $x\in C^\circ$.
Write $\bar\gamma:\Spec K[[z]]\to M$ for its extension.
Blow up the origin of $T=\Spec K[[s,z]]$, obtaining
$\pi:B\to T$ with exceptional line $E$. Denote the strict
transforms of $s=0$, $z=0$ and $z=s$ by $O,H_+,H_-$,
respectively. They meet $E$ at three distinct points, and
$B_0=V(s)=O\cup E$. Define $f_0:B_0\to M_K$ by
$\bar\gamma$ on $O$ and by the unique isomorphism $E\to C_K$
taking $E\cap H_\pm$ to $C\cap D_\pm$ and $E\cap O$ to $x$.

On $B$ prescribe effective Cartier divisors
\[
 L_i=b_iE+(p_+)_i H_++(p_-)_i H_- .
\]
For $i\in J$ one has $\deg_E L_i=2N-b_i=D_i\cdot C$.
Consequently $f_0^*\mathcal O(D_i)|_E\simeq\mathcal O(L_i)|_E$.
Their canonical sections both restrict to zero on $E$, since
$b_i>0$. On $O$ the two sections have divisor $b_i[O\cap E]$,
giving an isomorphism with sections there. Scale the isomorphism
on $E$ to agree at the node. For $D_\pm$ the two sections cut out
the same simple point on $E$ and are units on $O$. For the remaining
$D_i$ both sections are units throughout $B_0$. Thus on $B_0$ we
have identified all the pullback line bundles with sections.

To lift these identifications, let $\mathcal A=[\A^1/\Gm]$, the
stack of line bundles with section. The $D_i$ define a smooth map
$M_K\to\mathcal A^r_K$ with relative tangent bundle
$T_{M_K}(-\log D)$. Indeed, after choosing local equations and
frames, the divisors through a given point are coordinate
hyperplanes, and the remaining sections are units. The $L_i$
define a map $B\to\mathcal A^r_K$, and the preceding
identifications give a section on $B_0$ of the smooth morphism
$B\times_{\mathcal A^r_K}M_K\to B$. On $C_K$ one has the
exact sequence
\[
 0\longrightarrow\mathcal O_{C_K}^{\,n-1}
 \longrightarrow T_{M_K}(-\log D)|_{C_K}
 \longrightarrow T_{C_K}(-x_+-x_-)
 \longrightarrow0 .
\]
The logarithmic normal directions along the $D_i$, $i\in J$,
trivialize the kernel. The quotient is $\mathcal O_{\Pj^1_K}$,
and $H^1(\Pj^1_K,\mathcal O)=0$ splits the extension.
Put $V=f_0^*T_{M_K}(-\log D)$. Then $V|_E$ is trivial and $O$ is
affine. In the normalization sequence for $O\cup E$, evaluation
of $H^0(E,V|_E)$ onto the fiber at the node is surjective, so
$H^1(B_0,V)=0$. Put $B_k=V_B(s^{k+1})$. For $k\ge0$ the
ideal of $B_k$ in $B_{k+1}$ is isomorphic to $\mathcal O_{B_0}$. The local lifts of a section across
this square-zero thickening form a torsor under $V$. Induction
therefore gives compatible lifts to every $B_k$.

The ring $K[[s,z]]$ is $s$-adically complete and $B$ is projective
over $T$. Grothendieck existence \cite[Tag~088C]{Stacks}, applied
to the compatible pullbacks of $\mathcal O(1)$ and its coordinate
sections for a projective embedding of $M_K$, algebraizes the maps to
$f:B\to M_K$. Full faithfulness also algebraizes the
isomorphisms with sections, so $f^*D_i=L_i$ for every $i$.

Put $P_\pm=w_A(p_\pm)$ and $q_0=z(z-s)$. Off $q_0=0$ the blowup
is an isomorphism and $f$ takes values in $X$. For each affine
generator $g_j$ of Section~\ref{sec:loop-inputs},
\[
 z^{r_0P_+}(z-s)^{r_0P_-}f^*g_j
\]
is regular on $B$. The marked factors clear the horizontal poles, and
their order on $E$ is $r_0(P_++P_-)$, whereas the pole order there
is at most $r_0w_A(b)$. Thus the numerator belongs to $K[[s,z]]$
by $\pi_*\mathcal O_B=\mathcal O_T$. Weierstrass division
gives the marked-source identification
$K[[s,z]]\simeq K[[s]][[q_0]][z]/(z(z-s)-q_0)$, also proved in
\eqref{beta:eq-complete-marked-source}. This gives a wedge in the bounded
binary collision family. Its generic inputs have contacts $p_+,p_-$
by the equalities $f^*D_i=L_i$, and its output is $\gamma$.

Taking $\gamma$ through a geometric generic point of a finite-factor
output component of label $b$, the criterion following
\eqref{normal:eq-wedge} gives $c>0$. Together with Step~1 this
proves \eqref{normal:eq-fusion}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{normal:thm}]
At the generic point of the ridge write
$K_\rho=\C(z_i:i\in J)$ for its residue field. In $\mathcal R_A$
put $T_p=t^{w_A(p)}\vartheta_p$ and $Z_i=T_{e_i}$. The residues
of the $Z_i$, $i\in J$, are algebraically independent and generate
$K_\rho$, so $z_i\mapsto Z_i$ embeds $K_\rho$ in the local ring. Put
\[
 Z^N=\prod_{i\in J} Z_i^N,\qquad U=T_{p_+}/Z^N,\qquad V=T_{p_-}/Z^N.
\]
The symbols of $U,V$ are the two transverse parameters of the
Stanley--Reisner node. By Proposition~\ref{normal:prop-fusion},
\[
 UV=t^d B,\qquad
 B\bmod t=c\prod_{i\in J} z_i^{-D_i\cdot C}\in K_\rho^\times .
\]
In particular $B$ is a unit. With $V'=V/B$, the elements $t,U,V'$
generate the maximal ideal of the completed ridge ring. They induce a
surjection from $K_\rho[[t,u,v]]/(uv-t^d)$. Its source is a
two-dimensional domain and its target has dimension two since $t$ is
regular with one-dimensional closed fibre. Hence it is an isomorphism.
This proves \eqref{normal:eq-ridge}. The hypersurface is normal by
Serre's criterion, since it is Cohen--Macaulay and regular off its closed point.

By \cite[\S16]{LoopsMirrors}, $\check X$ is connected, reduced,
Gorenstein and semi-log-canonical, of pure dimension $n$, with trivial
dualizing sheaf. Suppose that its singular locus contains a divisor
$Z$. The closure of $Z\times\Gm$ in $\Spec\mathcal R_A$ meets the
central fibre, since the positive Rees grading contracts it to the
vertex. Each component of that intersection has dimension $n-1$ by
the principal ideal theorem. The nonsmooth locus of the flat Rees
morphism is closed, so the intersection lies in the singular locus
of the central fibre. Its codimension-one components are the ridge
closures. Hence the generic point of some ridge specializes from
the generic point of $Z\times\Gm$. Its Rees local ring is normal
by \eqref{normal:eq-ridge} and faithful flatness of completion.
Localizing at the horizontal height-one prime would give a regular
local ring there, contradicting singularity of the ambient space
$\check X\times\Gm$ at the generic point of $Z\times\Gm$.
Thus $R$ satisfies $R_1$. It satisfies $S_2$ by Gorensteinness,
so it is normal. Connectedness gives integrality, and semi-log-canonicity
gives log canonicity.
\end{proof}

\begin{lemma}[Normality of a contact Rees algebra]\label{normal:lem-rees}
Let $S$ be a normal domain with an exhaustive multiplicative
nonnegative filtration $F$, with $1\in F_0S$. If $\gr_F S$ is
reduced, then $\mathscr S=\bigoplus_{m\ge0}F_mS\,t^m$ is a normal
domain.
\end{lemma}
\begin{proof}
After inverting $t$ the algebra is $S[t,t^{-1}]$, a normal domain.
An element $x$ of the fraction field integral over $\mathscr S$
therefore lies in $S[t,t^{-1}]$. Take the least $m\ge0$ with
$t^m x\in\mathscr S$. If $m>0$, a
monic equation for $x$ gives $(t^m x)^e=0$ modulo $t$ for some
$e>0$. Reducedness of $\mathscr S/t\mathscr S$ contradicts minimality.
\end{proof}

In particular, for every positive ample boundary polarization the
absolute contact Rees family has normal total space, as does the
absolute compactification $\operatorname{Proj}\mathcal R_A$ graded by
contact weight, as in \cite[Construction~1.24]{GSIntrinsic}. Indeed, the contact face algebra embeds in the product
of the polynomial rings of the maximal cones \cite[\S16]{LoopsMirrors},
and degree-zero subrings of homogeneous localizations of a normal
domain are normal. The affine chart $D_+(t)$ of this compactification
is $\check X$.

\subsection{Reflexive polyvectors and the smoothness criterion}
\label{pv:subsec-proof}

\begin{proof}[Proof of Theorem~\ref{pv:thm}]
\emph{The symbol and the volume class.} Write $U=\check X_{\rm reg}$.
Put $K=\operatorname{Frac}R$. For $a\in L^k$ the iterated bracket
\[
 \sigma_k(a)(f_1,\ldots,f_k)=
 (-1)^{k(k-1)/2}\{\cdots\{\{a,f_1\},f_2\},\ldots,f_k\},
 \qquad f_i\in R,
\]
with $\sigma_0=\mathrm{id}$, is an alternating multiderivation.
Indeed $L^{<0}=0$, so $\{R,R\}=0$, and the Gerstenhaber identities
give alternation, the Leibniz rule, compatibility with products and
brackets, and localization as in \cite[Lemma~17.1]{LoopsMirrors}.
This gives a map to $\Hom_R(\bigwedge^k\Omega^1_{R/\C},R)$.
The proof of \cite[Lemma~17.2]{LoopsMirrors} gives finiteness of
$L$ over $R$ and of its contact Rees module over $\mathcal R_A$.

Use the refined polarization of Theorem~\ref{normal:thm}.
The Rees scheme $Y_A=\Spec\mathcal R_A$ is normal by
Lemma~\ref{normal:lem-rees}. The relative smooth locus
$V$ of $Y_A\to\A^1$ contains every codimension-one point.
Away from $t=0$ this follows from $Y_A|_{\Gm}=\check X\times\Gm$
and regularity in codimension one of $\check X$. Over $0$ such a
point is generic in the reduced face ring, hence smooth in the
fibre, and the Rees morphism is flat. At the generic point of
a maximal face the Rees local ring is therefore a DVR with
uniformizer $t$. The localized first page and degeneration of
\cite[Lemmas~17.4--17.5]{LoopsMirrors} give an exterior algebra
on $n$ generators there. Comparing its dimensions with the ranks
of the $t$-torsion-free Rees modules over this DVR as in
\cite[Lemma~17.6]{LoopsMirrors} yields
$\dim_K(L^k\otimes_R K)=\binom nk$, with value zero outside
$0\le k\le n$.

Write $u_\Omega\in F_0L^n$ for the arc image of $[\Omega]$.
As in the proof of \cite[Lemma~17.7]{LoopsMirrors}, the relative
iterated bracket of $u_\Omega$ has
weight zero. Relative to the inverse of a weight-zero generator of
$\omega_{Y_A/\A^1}$ from \cite[Proposition~16.8(i)]{LoopsMirrors}, its coefficient
extends over $Y_A$ by normality and thus belongs to
$(\mathcal R_A)_0=\C$. It is nonzero since at a maximal
face the restriction of $[\Omega]$ to the normal torus is its
nonzero iterated residue times the angular volume class. The
brackets of that class with the $n$ torus coordinates evaluate to
a nonzero multiple of their product. Restricting to
$V\cap\{t=1\}=U$ shows that $\sigma_n(u_\Omega)$ is nowhere vanishing
there. Its dual volume form $\eta$ is uniquely determined by
$\eta(\sigma_n(u_\Omega))=1$. Also $\Delta u_\Omega=0$, since rotation on the
weight-zero contact summand is zero and $F_{-1}L=0$.

\emph{Comparison on the regular locus.}
Fix a nonempty principal open $D(g)\subset U$ and set $S=R_g$.
Contraction with $\sigma_n(u_\Omega)$ identifies
$\bigwedge^{n-1}\Omega^1_{S/\C}$ with $\operatorname{Der}_{\C}(S)$.
Contractions by exact differentials lift to successive brackets
of $u_\Omega$ with their functions. Thus $\sigma_1$ is surjective over
$S$, and exterior products give surjectivity in every degree.
The localized kernel $N$ is finite and has rank zero by the
generic rank formula, so $\operatorname{Ann}_S(N)\ne0$.
Every derivation $D$ of $S$ lifts to $b\in L^1_g$.
For $f\in\operatorname{Ann}_S(N)$ and $a\in N$, bracket
compatibility gives $\{b,a\}\in N$ and hence
$D(f)a=\{b,fa\}-f\{b,a\}=0$. The annihilator is a differential
ideal of the smooth connected algebra $S$. By
\cite[Lemma~17.8]{LoopsMirrors} it equals $S$, proving injectivity.

The BV operator localizes by its second-order product rule. Under
the isomorphism over $S$, its difference from divergence for $\eta$
is a degree $-1$ derivation of the exterior algebra, since both
operators induce the Schouten bracket. This derivation vanishes on
$S$ and hence is contraction with a one-form. Both operators kill
$\sigma_n(u_\Omega)=\eta^{-1}$, so that one-form vanishes. The comparison
therefore respects the BV operators on $U$.

\emph{Extension and the top degree.}
The dual of the finite module $\bigwedge^k\Omega^1_{R/\C}$ is
reflexive over the normal domain $R$. Restriction to $U$ identifies
this dual with $\Gamma(U,\bigwedge^k T_U)$ and $(L^k)^{**}$ with
$\Gamma(U,\widetilde{L^k}|_U)$, by \cite[Tag~0EBJ]{Stacks}.
Taking sections of the comparison on $U$ proves the asserted
isomorphism, including its BV structure. The original map is
the canonical map to the double dual under this identification.
Its kernel is the $R$-torsion of $L^k$, and its cokernel is
supported on $\check X\setminus U$. In degree $n$ the target is
$R\eta^{-1}$ and $f\eta^{-1}\mapsto fu_\Omega$ splits the map.

\emph{Smoothness.}
When $\check X$ is smooth, \cite[Theorem~1.8]{LoopsMirrors} gives
generation by $L^1$, which in turn writes $u_\Omega$ as a sum of products
of $n$ degree-one classes. Conversely, suppose such an expression
for $u_\Omega$ exists. Applying $\sigma_n$ and evaluating against $\eta$
expresses $1$ as an $R$-linear combination of determinants of
$n$ vector fields from $\sigma_1(L^1)$. These determinants are
functions on $U$ and hence on $\check X$. At any point one of
them is a unit in the local ring. On the open set where it is
invertible, the corresponding vector fields form a basis on the
regular locus. For any derivation, Cramer's rule expresses its
coefficients in that basis as quotients of the same regular
determinants by the chosen unit. Thus the fields freely generate
the tangent sheaf on this open set. It follows that
$T_{\check X}$ is locally free. Theorem~\ref{normal:thm} gives
log canonicity, so \cite[Theorem~1.1]{Druel} implies smoothness.
\end{proof}

\begin{proposition}[The radical of the arc trace]\label{pv:prop-trace}
Extend $\epsilon$ to $R$ and let $J$ be the radical ideal defining
$\check X_{\rm sing}$, with $J=R$ for a smooth mirror. The two-input
trace is nondegenerate precisely when $\epsilon(J^m)\ne0$ for every
$m\ge1$. If the singular locus is finite and $n\ge1$, nondegeneracy
is equivalent to infinite rank of the pairing.
\end{proposition}

\begin{proof}
For $n=0$ the mirror is a point and the criterion follows from
$\epsilon(1)=1$. Suppose $n\ge1$, and let $I=\{f\in R:\epsilon(fR)=0\}$.
Testing a finite sum against $R_X$ after choosing $\bQ$-linearly
independent complex coefficients gives $I=I_\epsilon\otimes_{\bQ}\C$. For $a\in L^1$ the derivation $D=\sigma_1(a)$
preserves $I$. Indeed, \cite[Proposition~18.5]{LoopsMirrors} gives
$\epsilon(\Delta L^1)=0$, so for $f\in I$ and $g\in R$,
\[
 0=\epsilon(\Delta(afg))
   =\epsilon\big(D(f)g+fD(g)+(\Delta a)fg\big)
   =\epsilon(D(f)g).
\]
On a nonempty principal open $D(b)\subset\check X_{\rm reg}$ these
derivations span all derivations over $R_b$ by Theorem~\ref{pv:thm}(i).
If $I\ne0$, then $I_b\ne0$ since $R$ is a domain.
Differential simplicity \cite[Lemma~17.8]{LoopsMirrors} gives $I_b=R_b$.
Thus $V(I)\subseteq V(J)$, and Noetherianity gives $J^m\subset I$
for some $m$. Conversely, $\epsilon(J^m)=0$ implies $J^m\subset I$
because $J^m$ is an ideal, and $J^m\ne0$ since the regular locus is
dense. This proves the criterion. If $V(J)$ is finite, a nonzero $I$
therefore gives a finite-dimensional quotient $R/I$. Its dimension
equals the rank of the pairing, while $R$ has infinite dimension over
$\C$ for $n\ge1$.
\end{proof}

\subsection{The Nash ideal and its symplectic counterpart}
\label{nash:subsec}

\begin{proof}[Proof of Corollary~\ref{nash:cor}]
Write $U=Y_{\rm reg}$. The volume form $\eta$ of Theorem~\ref{pv:thm}
trivializes $\omega_Y$ on all of $Y$. Indeed, normality and
invertibility of $\omega_Y$ extend both $\eta$ and its inverse
across $Y\setminus U$. By Theorem~\ref{pv:thm}(ii),
\[
 \sigma_n(L^n)=R\eta^{-1},\qquad \sigma_n(u_\Omega)=\eta^{-1}.
\]
Up to the sign $(-1)^{n(n-1)/2}$, the bracket in
\eqref{nash:eq-ideal} evaluates $\sigma_n(a)$ on
$df_1\wedge\cdots\wedge df_n$. Over $U$, evaluation at
$\sigma_n(u_\Omega)$ sends a top form $\alpha$ to $\alpha/\eta$.
Both sides extend uniquely as functions on $Y$. Consequently
\[
 I\eta=\operatorname{im}\bigl(
 \textstyle\bigwedge_R^n\Omega^1_{R/\C}
 \longrightarrow\Gamma(Y,\omega_Y)\bigr).
\]
This proves the ideal formula. If $R=\C[g_1,\ldots,g_N]$, the wedges
$dg_{i_1}\wedge\cdots\wedge dg_{i_n}$ generate the source. Their
values for $a=u_\Omega$ therefore generate $I$.

In the Pl\"ucker embedding the Nash blow-up is the closure of the
section over $U$ given by its top cotangent line. In the generators
just chosen, the homogeneous coordinates of this section are the
values of the preceding wedges divided by $\eta$. The closure of
their graph is $\operatorname{Proj}_R\bigoplus_{j\ge0} I^j t^j$,
which proves the blow-up assertion
\cite[\S\S2.2--2.3]{deFernexDocampo}.

Locally present a complete intersection $Y$ by a regular sequence
$F_1,\ldots,F_c$ in a smooth $(n+c)$-fold with \'etale coordinates
$x_1,\ldots,x_{n+c}$. In the residue trivialization of $\omega_Y$,
the coefficient of $dx_{i_1}\wedge\cdots\wedge dx_{i_n}$ is the
coefficient of $dx_1\wedge\cdots\wedge dx_{n+c}$ in
\[
 dF_1\wedge\cdots\wedge dF_c\wedge
 dx_{i_1}\wedge\cdots\wedge dx_{i_n}.
\]
These coefficients are the signed complementary $c$-rowed minors of
the Jacobian matrix. They generate
$\operatorname{Fitt}^R_n(\Omega^1_{R/\C})$ by the conormal
presentation. Changing the trivialization multiplies them by a unit.
\end{proof}

\begin{corollary}[Floer bracket formula]\label{nash:cor-sh}
Under the hypotheses of Theorem~\ref{pv:thm}, put
$S=SH^0_\Omega(X;\C)$ and $Y_S=\Spec S$. Use the
marker-rotation BV operator and the pair-of-pants product.
The brackets \eqref{nash:eq-ideal}, taken in $SH^*$
with all inputs of the indicated degrees, generate
$\mathfrak n_{1,Y_S}$ in $S$. One may use just the
small-Hamiltonian class of $\Omega$ and $n$-tuples from a
finite set of algebra generators of $S$. For a locally
complete intersection $Y_S$ this ideal is the Jacobian
ideal.
\end{corollary}
\begin{proof}
The filtered BV comparison of \cite[Theorem~1.1]{LF}
identifies spectra in degree zero and preserves the iterated
brackets. At weight zero it takes $u_\Omega$ to the
small-Hamiltonian class of $\Omega$ by the ordinary PSS
identification in \cite[Section~8]{LF}. The assertion follows
from Corollary~\ref{nash:cor}.
\end{proof}

The surface comparison in Theorem~\ref{surf:thm-loop-floer} identifies
the degree-zero ring and the products on reflexive hulls. Its
statement gives no comparison of the brackets on ordinary $SH^*$.
A related Floer computation is available for relative symplectic
cohomology of domains in Maslov-zero Lagrangian torus fibrations in
real dimension four. Under the hypotheses of
\cite[Theorems~1.1--1.2]{GromanReconstruction}, iterated Floer
brackets identify top-degree classes with analytic bivectors on
the regular mirror locus and their reflexive extension. Degree-one
classes can have a finite-length cokernel at singularities. The
top-degree identification gives the corresponding local evaluation
formula in that setting. Corollary~\ref{nash:cor-sh} concerns the
global algebra of ordinary symplectic cohomology in arbitrary
dimension.

\subsection{Global curves from collisions with arc output}
\label{beta:subsec-global-curve-geometry}

Fix $k\in\{2,3\}$ and nonzero input labels $p_1,\ldots,p_k$.
The source of the collision family is the formal neighborhood
of the marked points on the affine $z$-line, with these marked
divisors removed when defining maps to $X$. Choose distinct
constants $c_1=0,c_2=1,c_3$ (omit $c_3$ if $k=2$), and move
the marked points according to
\[
 z=sc_i,\qquad s\in\A^1.
\]
For $s\ne0$ the formal neighborhoods separate; at $s=0$ all
markings meet at $z=0$. The input pole bounds are measured in
$z-sc_i$, and the output pole bound in $z$.

For the curve-class traces we take the output in the arc component.
The outer disk of \eqref{normal:eq-wedge} then maps to $X$.
Write $\alpha:\Spec K[[z]]\to X$ for this arc and $x=\alpha(0)$.
The parameter $\tau$ belongs to the branch and $z$ to its source.
Put $T=\Spec K[[\tau,z]]$.

Viewing $\gamma$ as a rational map $T\dashrightarrow M$,
resolve its indeterminacy together with the marked divisors.
The model which separates the markings is
\[
 B_e=\operatorname{Bl}_{(\tau^e,z)}T,
 \qquad z=\tau^ew\ \text{ on one chart},\qquad
 zv=\tau^e\ \text{ on the other},\qquad v=w^{-1}.
\]
Its exceptional line is $\Pj^1_K$: the input sections meet it
at $w=c_i$, and it meets the outer disk at $w=\infty$.
Further resolution and semistable reduction may insert more
rational components. Restriction of the resolved target map to
the resulting proper exceptional tree, followed by stabilization,
gives a genus-zero stable map with input contacts $p_i$ and
output marking mapped to $x$. This restriction is the source of
the \emph{global curve}: each exceptional component is proper,
although the original two-variable map was formal.

For a generic output and marked configuration,
Theorem~\ref{beta:thm-generic-log-maps} makes this stable map a
map from a smooth marked $\Pj^1$. The normal-form proof in
Lemma~\ref{beta:lem-collision-normal-form} establishes this
construction and its converse. If a boundary modification
$\pi:(M',D')\to(M,D)$ was used to make the input labels
divisorial and the extracted map is $f:C\to M'$, the class to
retain is
\[
 \beta=\pi_*f_*[C]\in N_1(M)_\Z/\mathrm{tors}.
\]
Before the smooth-source conclusion, $[C]$ denotes the sum of
the fundamental cycles of all irreducible components of the
stabilized nodal source. In particular one does not discard a
nonconstant exceptional component. Proposition~\ref{beta:prop-class-preservation}
will prove that the resulting class is intrinsic to the collision
branch. No extension of $\gamma$ to a map from
$\Pj^1_{K[[\tau]]}$ is asserted or required.

\section{Curve-class coefficients and logarithmic invariants}
\label{sec:logarithmic-invariants}
\subsection{Logarithmic and punctured maps}
\begin{definition}[Stable logarithmic maps]
\label{beta:def-stable-log-map}
A log structure on a scheme $T$ is a sheaf $\mathcal M_T$ of
commutative monoids on its \'etale site, with a homomorphism
$\alpha_T:\mathcal M_T\to(\mathcal O_T,\cdot)$ inducing
$\alpha_T^{-1}(\mathcal O_T^\times)\cong\mathcal O_T^\times$.
Write $\overline{\mathcal M}_T=\mathcal M_T/\mathcal O_T^\times$.
The target, base, and unpunctured curve have fine saturated log
structures: \'etale locally they admit
charts by finitely generated monoids $P$ embedded in their
group completions $P^{\mathrm{gp}}$
such that $ma\in P$, $a\in P^{\mathrm{gp}}$, $m>0$, implies $a\in P$.
Here a chart $\chi:P\to\mathcal O_T$ means that $\mathcal M_T$
is the sheaf associated to the pushout
$P\oplus_{\chi^{-1}(\mathcal O_T^\times)}\mathcal O_T^\times$.
For $j:X\hookrightarrow M$, the target carries the divisorial log
structure
\[
 \mathcal M_{(M,D)}=\mathcal O_M\cap j_*\mathcal O_X^\times.
\]

A genus-zero \emph{stable logarithmic map} over
$(T,\mathcal M_T)$ consists of a proper flat family of connected
nodal genus-zero curves $\pi:C\to T$, disjoint markings
$x_1,\ldots,x_d,x_{\mathrm{out}}$ in its smooth locus, a log
structure $\mathcal M_C$, and a log morphism
\[
 f:(C,\mathcal M_C)\longrightarrow(M,\mathcal M_{(M,D)}).
\]
A log morphism consists of the underlying map $f$ and a monoid
homomorphism $f^\flat:f^{-1}\mathcal M_{(M,D)}\to\mathcal M_C$
compatible with the structure maps to the rings of functions.
The morphism $\pi$ likewise carries a compatible map of log
structures. The logarithmic curve $C/T$ has the following \'etale-local charts,
where $P\to\mathcal O_T$ is a base chart:
\[
 P\longrightarrow P,
 \qquad P\longrightarrow P\oplus\mathbb N,
 \qquad P\longrightarrow P\oplus_{\mathbb N}\mathbb N^2.
\]
They describe unmarked smooth points, markings, and nodes,
respectively. At a marking the extra generator is a local equation
of the section; at a node the pushout uses
$1\mapsto\ell\in P$ and $1\mapsto(1,1)$, and the curve equation
is $uv=\alpha_T(\ell)$. Stability means that every component
contracted by the underlying map has at least three markings or
nodes. These are the definitions of
\cite[Theorem~1.1 and Definitions~1.3 and~1.6]{GSLogGW}.

At a marking, the contact homomorphism is
\[
 \overline{\mathcal M}_{(M,D),f(x_j)}
 \longrightarrow\overline{\mathcal M}_{C,x_j}
 \cong\overline{\mathcal M}_{T,\pi(x_j)}\oplus\mathbb N
 \longrightarrow\mathbb N.
\]
Its values on the local boundary generators are the contact
orders. Together with the prescribed component of the boundary
stratum, these specify the label $p_j\in\Lambda_D$.
At a node $e$ of a geometric fiber $C_t$, order its two branches.
The generizations along these branches give homomorphisms
$\varphi_\pm:\overline{\mathcal M}_{(M,D),f(e)}^{\mathrm{gp}}
\to\overline{\mathcal M}_{T,t}^{\mathrm{gp}}$.
The signed node contact $u_e$ is characterized by
\[
 \varphi_+-\varphi_-=u_e\ell_e,
 \qquad
 u_e:\overline{\mathcal M}_{(M,D),f(e)}^{\mathrm{gp}}\to\mathbb Z,
\]
where $\ell_e$ is the node's smoothing element.

The map is \emph{basic} if, at every geometric point of $T$, its
diagram of characteristic monoids
\[
 \pi^{-1}\overline{\mathcal M}_T
 \longrightarrow\overline{\mathcal M}_C
 \longleftarrow f^{-1}\overline{\mathcal M}_{(M,D)}
\]
is initial among compatible such diagrams with the same underlying
marked map and the same contact homomorphisms at markings and
nodes; see \cite[Proposition~1.19 and Definition~1.20]{GSLogGW}.
Thus a basic diagram has a unique compatible homomorphism to
each such diagram. This is also called \emph{minimality};
see \cite[Definition~3.15 and Proposition~4.8]{AbramovichChenLogII}.
Every stable log map is obtained from a basic one by a unique
change of log structure on the same underlying base scheme,
up to unique isomorphism
\cite[Proposition~1.24]{GSLogGW}.
\end{definition}

\begin{definition}[Punctured logarithmic maps]
\label{def:companion-punctured-maps}
Let $\pi:(C,\mathcal M_C)\to(T,\mathcal M_T)$ be a marked
logarithmic curve as in Definition~\ref{beta:def-stable-log-map}.
Near a marking $x$, let $\mathcal P_x$ be its divisorial log
structure, so that
$\mathcal M_C=\pi^*\mathcal M_T
\oplus_{\mathcal O_C^\times}\mathcal P_x$.
A \emph{puncturing} replaces $\mathcal M_C$ by a fine log
structure satisfying
\[
 \mathcal M_C\subseteq\mathcal M_C^\circ
 \subseteq\pi^*\mathcal M_T
       \oplus_{\mathcal O_C^\times}\mathcal P_x^{\mathrm{gp}}.
\]
Its structure map extends that of $\mathcal M_C$ and, for a
local element $(m,p)\notin\mathcal M_C$, satisfies
\[
 \alpha^\circ(m,p)=\alpha_{\pi^*\mathcal M_T}(m)=0.
\]
Away from the markings nothing changes; the underlying scheme
remains $C$. A punctured logarithmic map is a log morphism
$f:(C,\mathcal M_C^\circ)\to(M,\mathcal M_{(M,D)})$.
We require $\mathcal M_C^\circ$ to be generated by
$\mathcal M_C$ and $f^\flat(f^{-1}\mathcal M_{(M,D)})$,
ordinary stability, and the basicness condition on the base.
These are \cite[Definitions~2.1, 2.11, 2.14--2.15 and
Section~2.3]{ACGSPunctured}.

The contact at $x$ is the homomorphism
\[
 \overline{\mathcal M}_{(M,D),f(x)}
 \longrightarrow\overline{\mathcal M}_{C,x}^\circ
 \subseteq\overline{\mathcal M}_{T,\pi(x)}\oplus\Z
 \longrightarrow\Z.
\]
Its values on boundary generators may be negative; the output
contact $-r$ below is understood in this sense. A puncturing
need not be saturated, even though the base and the unpunctured
curve carry fine saturated log structures.
\end{definition}

\subsection{The Gross--Siebert algebra}
\label{beta:subsec-gs-specialization}
Retain the contact-label set $\Lambda_D$ and its weight
from Section~\ref{sec:loop-inputs}. For $p=(\vct,C)\ne0$ and for the
zero label, respectively,
\[
 w_A(p)=\sum_{i=1}^r k_i v_i,\qquad w_A(0)=0.
\]
The label $p=(\vct,C)$ specifies the vector $\vct$ in the cone
associated with $C\in\pi_0(D_{I(\vct)}^\circ)$; $0$ labels the
arc component. These labels index both the loop classes
$\vartheta_p$ and the Gross--Siebert theta functions
$\vartheta_p^{\mathrm{GS}}$. There are finitely many labels of
any bounded weight, since $k_i>0$ and each boundary stratum has
finitely many connected components.

Let $\Lambda=N_1(M)_{\Z}/\mathrm{tors}$ be the lattice of numerical
curve classes, and put $\deg_A(\beta)=A\cdot\beta$. Write $\overline{\mathrm{NE}}(M)\subset N_1(M)_{\R}
=\Lambda_{\R}$ for the closure of the convex cone generated
by the numerical classes of effective curves on $M$.
Choose a rational polyhedral cone $\sigma\subset\Lambda_{\R}$ such that
\[
 \overline{\mathrm{NE}}(M)\subset\sigma,
 \qquad \deg_A(\beta)>0\quad(0\ne\beta\in\sigma).\]
Put $Q:=\sigma\cap\Lambda$, viewed as an additive monoid.
It contains all effective numerical curve classes and indexes
the curve monomials $q^\beta$ in the coefficient ring $R_Q:=\bQ[Q]$,
with $q^\beta q^\gamma=q^{\beta+\gamma}$.
Such a cone $\sigma$ exists: the section
$\overline{\mathrm{NE}}(M)\cap\{\deg_A=1\}$ is compact by
ampleness, and is contained in a rational polytope in that
hyperplane. The cone over this polytope has the required properties.
The monoid $Q$ is finitely generated and satisfies
\[
 m\beta\in Q,\quad \beta\in\Lambda,\quad m\in\Z_{>0}
       \ \Longrightarrow\ \beta\in Q,
 \qquad Q\cap(-Q)=\{0\};
\]
these are saturation and sharpness, respectively.

For $p,q,r\in\Lambda_D$ and $\beta\in Q$, let $\mathcal M_\beta(p,q,-r)$ denote
the moduli stack of basic stable genus-zero punctured
logarithmic maps
\[
 f:(C;x_1,x_2,x_{\mathrm{out}})\longrightarrow(M,D),
 \qquad f_*[C]=\beta,
\]
with contact orders $p,q,-r$ at the three labelled points.
The negative output contact is permitted by the punctured
logarithmic structure.
If $r=(\mathbf v,C_r)\ne0$, choose $z\in C_r$; if $r=0$,
choose $z\in X$. For $r\ne0$, the symbol $-r$ records the
negative output contact vector, not an element of $\Lambda_D$.
Following
\cite[Definition~3.11]{GSIntrinsic}, form
\[
 \mathcal M_\beta(p,q,-r;z)
 :=
 \mathcal M_\beta(p,q,-r)
 \times^{\mathrm{fs}}_{\mathscr P(M,r)}
 B\mathbb G_m^\dagger .
\]
Here $\times^{\mathrm{fs}}$ denotes the fiber product of fine
and saturated logarithmic stacks;
$\mathscr P(M,r)$ is the logarithmic evaluation stack for
the output puncture, defined in
\cite[Definition~3.1]{GSIntrinsic}.
The first arrow is output evaluation
\cite[Definition~3.6]{GSIntrinsic}.
The second is the logarithmic point constraint over $z$
constructed in \cite[Proposition~3.9]{GSIntrinsic}.
The notation $B\mathbb G_m^\dagger$ means the classifying stack
$B\mathbb G_m$ with the log structure restricted from the
divisorial log structure on $[\A^1/\mathbb G_m]$.
Since $K_M(D)\cong\mathcal O_M$, this constrained stack is
proper and carries a zero-dimensional virtual fundamental
class \cite[Proposition~3.20 and Lemma~3.21]{GSIntrinsic}.
The coefficient is
\[
 N_{p,q}^{r,\beta}
 :=
 \deg\bigl[\mathcal M_\beta(p,q,-r;z)\bigr]^{\mathrm{vir}}
 \in\bQ,
\]
as in \cite[Definition~3.22]{GSIntrinsic}. Its independence of
$z$ and of the chosen logarithmic point constraint is
\cite[Remark~3.10 and Theorem~7.11]{GSIntrinsic}.
The Gross--Siebert multiplication rule is
\begin{equation}\label{beta:eq-gs-product}
 \vartheta_p^{\mathrm{GS}}\vartheta_q^{\mathrm{GS}}
 =\sum_{r\in \Lambda_D}\sum_{\beta\in Q}
       N_{p,q}^{r,\beta}q^\beta\vartheta_r^{\mathrm{GS}}.
\end{equation}
We distinguish the symbols $\vartheta_p^{\mathrm{GS}}$ in this externally constructed
algebra from the fundamental loop classes $\vartheta_p$ until the
comparison has been proved.

\begin{theorem}[Gross--Siebert,
{\cite[Theorem~1.15 and Remark~1.26]{GSIntrinsic}}]
\label{beta:thm-gs-polynomial}
For fixed $p,q\in\Lambda_D$, the sum
\eqref{beta:eq-gs-product} is finite. It defines a commutative,
associative $R_Q$-algebra
\[
 R^{\mathrm{GS}}_{M,D}
   =\bigoplus_{p\in\Lambda_D}R_Q\vartheta_p^{\mathrm{GS}},
 \qquad 1=\vartheta_0^{\mathrm{GS}}.
\]
\end{theorem}

\begin{remark}\label{beta:rmkBbb}
We record a finiteness estimate used below. Balancing
\cite[Proposition~1.16]{GSIntrinsic}, applied to $A$, gives
\begin{equation}\label{beta:eq-gs-degree-balance}
 N_{p,q}^{r,\beta}\ne0
 \quad\Longrightarrow\quad
 \deg_A(\beta)+w_A(r)=w_A(p)+w_A(q).
\end{equation}
For $C\ge0$, the set $\sigma\cap\{0\le\deg_A\le C\}$
is compact, so its intersection with $\Lambda$ is finite.
Taking $C=w_A(p)+w_A(q)$ bounds both $\beta\in Q$ and
$r\in\Lambda_D$. The divisor $A$ bounds the sums; it does
not enter the definition of $N_{p,q}^{r,\beta}$.
\end{remark}

Define the specialization homomorphism and the specialized algebra by
\begin{equation}\label{beta:eq-gs-specialization}
 \operatorname{aug}:R_Q\longrightarrow\bQ,
 \qquad q^\beta\longmapsto1,
 \qquad
 R^{\mathrm{GS},1}_{M,D}
   =R^{\mathrm{GS}}_{M,D}\otimes_{R_Q,\operatorname{aug}}\bQ.
\end{equation}
This is a base change of a polynomial multiplication law. In
particular it does not require evaluation of a completed series at
$q^\beta=1$. The specialized algebra still has the basis
$\{\vartheta_p^{\mathrm{GS}}\}$, and its arc coefficient is
\[
 \epsilon_{\mathrm{GS},1}\Bigl(\sum_p b_p\vartheta_p^{\mathrm{GS}}\Bigr)=b_0.
\]

For the unspecialized algebra use instead the $R_Q$-linear map
\[
 \epsilon_{\mathrm{GS}}:R^{\mathrm{GS}}_{M,D}\longrightarrow R_Q,
 \qquad \epsilon_{\mathrm{GS}}
       \Bigl(\sum_p a_p\vartheta_p^{\mathrm{GS}}\Bigr)=a_0.
\]
Thus $\epsilon_{\mathrm{GS},1}$ is its specialization under
$\operatorname{aug}$.

\subsection{Logarithmic descendants with fixed curve class}\label{beta:subsec-low-trace-comparison}

We recall the logarithmic descendants defined in
\cite[\S9, before Remark~9.1]{GSIntrinsic}.

Fix $d\ge2$, labels $p_j=(\vct_j,C_j)\in\Lambda_D\setminus\{0\}$,
a class $\beta\in Q$, and a general point $x\in X$.
Consider the proper moduli stack
\[
 \overline{\mathcal M}^{\log}_{0,d+1}
       ((M,D),\beta;p_1,\ldots,p_d,0)_x.
\]
Its objects are the basic maps of
Definition~\ref{beta:def-stable-log-map}, with curve class $\beta$
and contact labels $(p_1,\ldots,p_d,0)$. The compactified contact
condition includes specialization to deeper boundary strata;
it is not the open incidence condition
$f(x_j)\in C_j$ on the ordinary stable-map space.
The subscript $x$ denotes the fiber of
$\operatorname{ev}_{\mathrm{out}}([f])=f(x_{\mathrm{out}})$ at
$x$, with its point-constrained virtual class.
Let $\psi_{\mathrm{out}}$ be the first Chern class of the cotangent
line of the source curve at that marking, using the stable-map
cotangent line. Define
\begin{equation}\label{beta:eq-log-descendant}
 L_\beta(p_1,\ldots,p_d):=
 \int_{[\overline{\mathcal M}^{\log}_{0,d+1}
       ((M,D),\beta;p_1,\ldots,p_d,0)_x]^{\mathrm{vir}}}
       \psi_{\mathrm{out}}^{d-2}.
\end{equation}
The point-constrained
virtual class is the one of \cite[Proposition~3.20]{GSIntrinsic}.

Equivalently, the integral is taken on the unconstrained moduli
stack with the insertion $\operatorname{ev}_{\mathrm{out}}^*[x]$;
this is the form used in \cite[Proposition~4.6]{JohnstonPeriod}.
The logarithmic virtual dimension before the point constraint is
$n-3+(d+1)+c_1(T_M(-\log D))\cdot\beta=n+d-2$.
Since $K_M+D=0$, the constraint leaves dimension $d-2$, explaining
the exponent. An empty moduli stack contributes zero. We use the
standard virtual fundamental class, so the definition does not
assume that the moduli stack is smooth or that a count is transverse.

Since the output contact is zero, logarithmic balancing gives
\[
 L_\beta(p_1,\ldots,p_d)\ne0
 \quad\Longrightarrow\quad
 \deg_A(\beta)=\sum_{j=1}^d w_A(p_j).
\]
Thus Remark~\ref{beta:rmkBbb} ensures that only finitely many
$\beta\in Q$ contribute to
$\sum_{\beta\in Q}L_\beta(p_1,\ldots,p_d)$.

\begin{theorem}[Coefficientwise Frobenius identity]
\label{beta:thm-frobenius}
For $d\ge2$, nonzero labels $p_1,\ldots,p_d$, and $\beta\in Q$,
\[
 [q^\beta\vartheta_0^{\mathrm{GS}}]
 (\vartheta_{p_1}^{\mathrm{GS}}\cdots\vartheta_{p_d}^{\mathrm{GS}})
       =L_\beta(p_1,\ldots,p_d).
\]
Here the bracket extracts the coefficient of the displayed
curve monomial and theta basis vector. Equivalently,
\[
 \epsilon_{\mathrm{GS}}
 (\vartheta_{p_1}^{\mathrm{GS}}\cdots\vartheta_{p_d}^{\mathrm{GS}})
       =\sum_{\beta\in Q}L_\beta(p_1,\ldots,p_d)q^\beta
       \quad\text{in }R_Q.
\]
\end{theorem}
\begin{proof}
For $d=2,3$ this is \cite[Theorem~9.4]{GSIntrinsic}.
For arbitrary $d$ it is the weak Frobenius structure theorem of
Johnston \cite[Proposition~4.6]{JohnstonPeriod}, following
\cite{JohnstonRoot}. Both statements retain the curve monomial.
If curve classes in these references are finer than numerical
classes, sum their identities over the classes with numerical
image $\beta$. Boundedness of stable maps of fixed ample degree
makes this a finite sum. Finiteness over $Q$ follows from
the degree estimate above.
\end{proof}

\subsection{Generic fixed-source logarithmic maps}
\label{beta:subsec-fixed-source-maps}

Fix $k\in\{2,3\}$ and
$\mathbf p=(p_1,\ldots,p_k)\in(\Lambda_D\setminus\{0\})^k$.
Write $\mathcal M_{0,k+1}$ for the moduli scheme of smooth genus-zero
curves with $k+1$ distinct labeled markings, and
$\overline{\mathcal M}_{0,k+1}$ for its compactification by stable
nodal marked curves. Stabilization contracts each rational
component having fewer than three markings or nodes.
A \emph{fixed source}
is a point
$c=[(\Pj^1;c_1,\ldots,c_k,\infty)]\in\mathcal M_{0,k+1}$.

\emph{Divisorial labels and the modified target.}
Here a \emph{logarithmic modification} of the SNC pair is a
proper birational morphism
\[
 \pi:(M',D')\longrightarrow(M,D),\qquad
 D'=(\pi^{-1}D)_{\mathrm{red}},\qquad \pi|_X=\mathrm{id}_X,
\]
which, in the local toric charts of the SNC boundary, is induced
by a subdivision of the boundary cones. We choose projective
subdivisions, refined to regular ones: every cone of a regular
subdivision is generated by part of a basis of its integral
lattice. Thus $M'$ is smooth and $D'$ is SNC. Such modifications
can be obtained by blowups of smooth closed boundary strata and
further toric subdivisions. A nonzero label $p$
is \emph{divisorial on $(M',D')$} if
\[
 p=\ell e_E,\qquad \ell\in\Z_{>0},
\]
where $E$ is an irreducible component of $D'$ and $e_E$ is the
primitive integral generator of its boundary ray. Equivalently,
the valuation represented by $p$ is $\ell\operatorname{ord}_E$.
Subdivide along the finitely many rays $\R_{\ge0}p_i$, then take
a projective regular refinement. This makes
$p_i=\ell_i e_{E_i}$ for components $E_i\subset D'$;
only the selected labels are required to be divisorial.
This is the modification used in \cite[\S5, before Theorem~5.1
and after Lemma~5.7]{JohnstonComparison}; see also
\cite[Definition~1.1]{KeelYu}.

Fix such a $\pi$, followed by the refinement of
\cite[Lemma~16.6]{LoopsMirrors}. Choose an ample divisor
$A'=\sum_\alpha k'_\alpha D'_\alpha$ with $k'_\alpha>0$.
Define the set of possible numerical curve classes by
\[
 \Gamma=\left\{\beta'\in N_1(M')_{\Z}/\mathrm{tors}:
 \begin{array}{l}
 \beta'\text{ is effective},\\[-2pt]
 D'_\alpha\cdot\beta'
   =\displaystyle\sum_{i:E_i=D'_\alpha}\ell_i
   \text{ for every }\alpha
 \end{array}\right\}.
\]
Logarithmic balancing imposes the displayed equalities. They fix
$A'\cdot\beta'=\sum_i k'_{E_i}\ell_i$; bounded ample degree gives
finiteness of $\Gamma$ as in Remark~\ref{beta:rmkBbb}. Here $k'_{E_i}$ denotes the
coefficient of $E_i$ in $A'$.

\emph{The moduli spaces and their transverse locus.}
For $\beta'\in\Gamma$, put
\[
 \overline{\mathcal M}^{\log}_{\beta'}
 :=\overline{\mathcal M}^{\log}_{0,k+1}
       ((M',D'),\beta';p_1,\ldots,p_k,0).
\]
The maps
$\operatorname{ev}_{\mathrm{out}}([f])=f(x_{\mathrm{out}})$
and $\operatorname{st}([f])=[C^{\mathrm{st}};x_1,\ldots,x_k,
x_{\mathrm{out}}]$ record the output and the stabilization of
the marked source, respectively. Restricting their product gives
\[
 T:=X\times\mathcal M_{0,k+1},\qquad
 \mathcal M^{\log}_{\beta'}
 :=(\operatorname{ev}_{\mathrm{out}},\operatorname{st})^{-1}(T),
 \qquad E_{\beta'}:\mathcal M^{\log}_{\beta'}\longrightarrow T.
\]
In the ordinary stable-map stack of class $\beta'$ with $k+1$
markings and $(\operatorname{ev}_{\mathrm{out}},\operatorname{st})$
in $T$, let $\mathcal M^{\mathrm{tr}}_{\beta'}$ denote the locus
satisfying
\[
 f^{-1}(D')=\sum_{i=1}^k\ell_i x_i
 \quad\text{as effective Cartier divisors},\qquad
 f(x_i)\in E_i^\circ
 :=E_i\setminus\bigcup_{D'_\alpha\ne E_i}D'_\alpha.
\]
Thus no irreducible component of the source lies in $D'$, and
there are no unmarked boundary intersections. By
\cite[Lemma~5.2]{JohnstonComparison}, these maps have unique
basic logarithmic enhancements, identifying
$\mathcal M^{\mathrm{tr}}_{\beta'}$ with an open substack of
$\mathcal M^{\log}_{\beta'}$.
Finally, $T_{M'}(-\log D')$ denotes the locally free sheaf of
derivations preserving the ideal of every $D'_\alpha$.

\begin{theorem}[Generic fixed-source maps; Keel--Yu and Johnston]
\label{beta:thm-generic-log-maps}
In the preceding setup there is a dense open $V\subset T$
with the following properties.
\begin{enumerate}[(i)]
\item For every $\beta'\in\Gamma$,
\[
 E_{\beta'}^{-1}(V)\subset\mathcal M^{\mathrm{tr}}_{\beta'},
 \qquad E_{\beta'}^{-1}(V)\longrightarrow V
       \text{ is representable and finite \'etale}.
\]
Every represented map has smooth source $C\cong\Pj^1$ and
$f^*T_{M'}(-\log D')\cong\mathcal O_{\Pj^1}^{\oplus n}$.
\item For $(x,c)\in V(\C)$, let
$\mathcal H_{x,c}:=\coprod_{\beta'\in\Gamma}
E_{\beta'}^{-1}(x,c)$. Then
\begin{equation}\label{beta:eq-log-naive-count}
 L_\beta(p_1,\ldots,p_k)
   =\sum_{\substack{\beta'\in\Gamma\\\pi_*\beta'=\beta}}
                  \#E_{\beta'}^{-1}(x,c)(\C),\qquad \beta\in Q.
\end{equation}
The right side counts labeled maps to $(M',D')$ whose curve
classes push forward to the specified $\beta$ on $M$, each once.
All these identities hold on the same open set $V$.
\end{enumerate}
\end{theorem}

\begin{proof}[Verification of hypotheses and deduction]
The refinement preserves $X$, maximal boundary, and
$K_{M'}+D'=\pi^*(K_M+D)\sim0$. Moreover $\pi^*A$ is nef
and has positive coefficient on every boundary component.
The pair $(M',D')$ is a projective log Calabi--Yau minimal model
with connected nonempty boundary intersections. Thus
\cite[Proposition~1.6]{GSCanonical}, applied to its identity
resolution, verifies the assumptions of
\cite[Theorem~1.1]{JohnstonComparison}. The pullback of $\Omega$ has a simple pole along every component
of $D'$, so all the selected boundary rays lie in the
Kontsevich--Soibelman skeleton required there.

Fix $\beta'\in\Gamma$. We first justify the assertion about
\emph{all} logarithmic maps over an open set, which is stronger
than the numerical identity alone. In
\cite[Lemma~5.8 and the proof of Theorem~1.1, Steps~1 and~5]
{JohnstonComparison}, the generic source condition is precisely
$\operatorname{st}([f])=c$ for general
$c\in\mathcal M_{0,k+1}$. Lemma~5.8 applies to every such
map over the generic output point. It excludes boundary-contained
components on the smallest connected subgraph of the source
dual graph containing all marked legs. Step~1 excludes a
boundary-contained component off that subgraph: its first
attachment to a component not contained in the boundary would
give the unmarked boundary tree prohibited there. Thus no source
component maps into $D'$. In the charts of
Definition~\ref{beta:def-stable-log-map}, a boundary generator
then has zero characteristic image at an unmarked smooth point.
At a node its two generizations are zero, so its characteristic
image is again zero. Hence no unmarked point maps to $D'$.
At $x_i$ its characteristic image has base part zero and marking
part $\ell_i e_{E_i}$, giving
\[
 f(x_i)\in E_i^\circ,\qquad
 f^{-1}(D')=\sum_i\ell_i x_i.
\]
The geometric generic fiber of $E_{\beta'}$ therefore lies in
$\mathcal M^{\mathrm{tr}}_{\beta'}$.

Set
$Z_{\beta'}:=\mathcal M^{\log}_{\beta'}
\setminus\mathcal M^{\mathrm{tr}}_{\beta'}$ with its reduced
closed substack structure. The properness and boundedness theorem for basic stable
logarithmic maps \cite[Theorems~0.2, 3.9 and Corollary~4.2]{GSLogGW}
makes $E_{\beta'}$ proper. Hence
\[
 V^{\mathrm{tr}}_{\beta'}
 :=T\setminus E_{\beta'}(Z_{\beta'})
\]
is dense open, and the \emph{whole} inverse image of this open
is transverse. Keel--Yu's generic finite-\'etaleness result
\cite[\S3, result~3.13, Notation~3.3 and Lemma~3.6]{KeelYu},
quoted as \cite[Theorem~5.1]{JohnstonComparison}, supplies a
further dense open $V^{\mathrm{et}}_{\beta'}$ on which the source
is stable as a marked curve and its logarithmic tangent pullback
is trivial. Its stabilized source belongs to
$\mathcal M_{0,k+1}$, so the source itself is smooth. Taking
\[
 V=\bigcap_{\beta'\in\Gamma}
       \bigl(V^{\mathrm{tr}}_{\beta'}
                    \cap V^{\mathrm{et}}_{\beta'}\bigr)
\]
proves (i). Empty moduli spaces impose no restriction on $V$.

For (ii), Johnston's enumerativity theorem
\cite[Theorem~1.1]{JohnstonComparison} identifies each descendant
on $(M',D')$ with the degree of the finite \'etale map in (i).
The exponent $k-2$ fixes the source: on a general output fiber,
Step~2 of its proof gives
\[
 \psi_{\mathrm{out}}=\operatorname{st}^*\bar\psi_{\mathrm{out}},
 \qquad
 \bar\psi_{\mathrm{out}}^{\,k-2}=[c]
 \quad\text{in }A^{k-2}(\overline{\mathcal M}_{0,k+1}).
\]
Here $\bar\psi_{\mathrm{out}}$ is the cotangent-line class on
the moduli space of stable marked curves; the second identity
uses $\overline{\mathcal M}_{0,3}=\mathrm{pt}$ and
$\overline{\mathcal M}_{0,4}\cong\Pj^1$.
Each fiber point has multiplicity one: with source and output
fixed its deformation and obstruction groups are
\[
 H^i\bigl(\Pj^1,f^*T_{M'}(-\log D')(-\infty)\bigr)
 =H^i(\Pj^1,\mathcal O(-1)^{\oplus n})=0,
 \qquad i=0,1.
\]
Finally, writing $L^{(M',D')}_{\beta'}$ for the descendants of
the modified pair, logarithmic modification invariance
\cite[Lemma~5.7]{JohnstonComparison} gives
\[
 L_\beta(p_1,\ldots,p_k)
 =\sum_{\pi_*\beta'=\beta}
       L^{(M',D')}_{\beta'}(p_1,\ldots,p_k).
\]
Balancing restricts all nonzero summands to the finite set
$\Gamma$. Applying the fixed-class count to each summand proves
\eqref{beta:eq-log-naive-count}.
\end{proof}

For the local calculation we work on the chosen modified pair
$(M',D')$, with its ample divisor $A'$, and keep the map
$\pi:M'\to M$ explicit. Pole stages and collision families in
that calculation are those of the polarization $(M',D',A')$.
The unfiltered loop theta classes and fusion algebra are identified
with the original ones by
\cite[Proposition~11.8 and Lemma~19.6]{LoopsMirrors}. The numerical classes are
always pushed to the original $M$ by $\pi_*$.

Choose distinct real numbers
\[
 c_1=0<c_2=1<\cdots<c_k
\]
whose marked source is general for
Theorem~\ref{beta:thm-generic-log-maps}, and put
$V_0=\{x\in X:(x,c)\in V\}$. This is dense open; for $k=3$
the remaining cross-ratio can be chosen outside a finite set.
The base change of the finite disjoint union in that theorem is
a finite \'etale scheme
\[
 U_{\beta'}:=E_{\beta'}^{-1}(V_0\times\{c\}),\qquad
 \operatorname{ev}:U:=\coprod_{\beta'\in\Gamma}U_{\beta'}
                         \longrightarrow V_0.
\]
The three labeled markings $c_1=0,c_2=1,\infty$ rigidify the
smooth source, so the universal curve and map are
\begin{equation}\label{beta:eq-fixed-source-universal-map}
 F:U\times\Pj^1_w\longrightarrow M',\qquad
 F(u,\infty)=\operatorname{ev}(u).
\end{equation}
For an algebraically closed extension $K/\C$ and $x\in V_0(K)$,
put $U_x:=U\times_{V_0}\Spec K$. Put $U_{\beta',x}:=U_{\beta'}\times_{V_0}\Spec K$.
The decomposition $U_x=\coprod_{\beta'}U_{\beta',x}$ is
open and closed and retains the curve class of every map.

\begin{lemma}[The logarithmic differential of the universal map]
\label{beta:lem-fixed-source-log-differential}
The differential of $F$ in the $U$ directions is an isomorphism
\begin{equation}\label{beta:eq-fixed-source-log-differential}
 d_UF:\operatorname{pr}_U^*T_U
       \xrightarrow{\ \sim\ }F^*T_{M'}(-\log D').
\end{equation}
\end{lemma}
\begin{proof}
Locally near $U\times\{c_i\}$, if $x$ is an equation for its
boundary component, the fixed contact condition reads
$F^*x=(w-c_i)^{\ell_i}a$, with $a$ invertible. For a vector
field $\xi$ on $U$,
\[
 \xi(F^*x)=(w-c_i)^{\ell_i}\xi(a)
          =F^*x\,\frac{\xi(a)}a.
\]
Thus $d_UF$ takes values in $F^*T_{M'}(-\log D')$; away from the
marked divisors this is the ordinary differential. On
$\{u\}\times\Pj^1$, both bundles in
\eqref{beta:eq-fixed-source-log-differential} are trivial of
rank $n$, by Theorem~\ref{beta:thm-generic-log-maps}. Their
bundle map is therefore a constant matrix. At $w=\infty$ it
is $d\operatorname{ev}_u$, which is invertible because
$\operatorname{ev}$ is \'etale. The determinant is nonzero at
every geometric point, so $d_UF$ is an isomorphism.
\end{proof}

\section{Collision branches and global maps}
\label{sec:collision-branches}
\subsection{Finite-factor collision branches and their normal forms}
\label{beta:subsec-collision-normal-forms}

Put $I=\{1,\ldots,k\}$, $P_i=w_{A'}(p_i)$ and choose the affine generators $g_j$ from a
very ample multiple $r_0A'$, $r_0\in\Z_{>0}$, as in
\cite[Lemma~6.5]{LoopsMirrors}.  Write
\[
 m_i=r_0P_i,\qquad b=\sum_i m_i,\qquad
 G_s(z)=\prod_i(z-sc_i)^{m_i}.
\]
\emph{The input locus and its finite-factor closure.}
Apply \cite[Theorem~7.1 and Proposition~7.9]{LoopsMirrors} to the pullback
\[
 \iota_{\mathbf c}:\A^1_s\longrightarrow\A^k,\quad s\longmapsto(sc_i)_i,\qquad
 S=\A^1_s\times_{\A^k}\mathcal Z_{I,\mathbf P}.
\]
Choose a nice chart $h:\mathcal U=Y\times\A^J\to S$ and compatible
presentations retaining $s$, the input exact-contact loci, their
reduced horizontal closures, and the output arc component. Here
horizontal means the closure of the locus over $s\ne0$; components
supported in $s=0$ are excluded. Retain also the output center and
the finitely many numerator coefficient functions used below.
All these requirements are finite: the contact conditions are
finite jet conditions at the chosen pole bounds, and the allowed
refinements retain any finite list of coefficient functions.

Let $\mathcal C_i\subset F_{P_i}\mathscr LX$ denote the
exact-contact component labeled by $p_i$. The separated-source
factorization identifies the input locus with
\[
 \mathcal C^\circ:=
   \bigl(\prod_{i=1}^k\mathcal C_i\bigr)\times\Gm
   \subset S|_{\Gm},\qquad \Gm=\Spec\C[s,s^{-1}].
\]
The retained presentation supplies a reduced locally closed locus
$V^\circ\subset Y_{s\ne0}$ such that
\[
 \operatorname{pr}_Y^{-1}(V^\circ)
 =(\mathcal U\times_S\mathcal C^\circ)_{\mathrm{red}}.
\]
Put
\[
 W=\overline{V^\circ}^{\,\mathrm{red}}\subset Y,
 \qquad Z\subset Y_0
\]
where $Z$ is the irreducible component representing the output
arc component, and denote its generic point by $\eta_Z$.
If $\eta_Z\notin W$, put $\mathcal B_Z=\varnothing$.
The converse in Lemma~\ref{beta:lem-collision-normal-form} below
will imply $U_x=\varnothing$ in this case. In the local-ring
construction assume $\eta_Z\in W$.
Restrict the presentation to the open-and-closed level
$\delta_{Y/\A^1_s}=\delta$ containing $\eta_Z$.
The dimension calculation preceding \eqref{normal:eq-residue}
gives $\dim Z=\delta$ and $\dim W_\alpha=\delta+1$ for every
component $W_\alpha$ through $\eta_Z$.
Choose a geometric point over $\eta_Z$ and put
\[
 C=\widehat{\mathcal O^{\mathrm{sh}}_{W,\eta_Z}},\qquad
 \mathcal B_Z=\operatorname{Min}(C).
\]
Finite-type local rings over $\C$ are excellent. Strict
henselization and completion preserve the dimension and reducedness
here; see \cite[Tags 0C3V and 0C1R]{Stacks}. Consequently
$C$ is a reduced excellent one-dimensional local ring. Horizontality implies that $s$ belongs to none of
its minimal primes and that $C/(s)$ is Artinian. For
$\mathfrak p\in\mathcal B_Z$, the normalization
$C^\nu_{\mathfrak p}$ of $C/\mathfrak p$ is a complete DVR.
Define its collision multiplicity by
\[
 e_{\mathfrak p}:=
 \operatorname{ord}_{C^\nu_{\mathfrak p}}(s)\in\Z_{>0}.
\]
These are geometric branches: passing to the strict henselization
separates the residue-field factors that otherwise multiply the
orders $e_{\mathfrak p}$ in the specialization coefficient.

Fix once for all branches an algebraically closed extension $K$ of the geometric
residue field and generic values in $K$ for the omitted affine
coordinates. They determine one geometric point $\xi\in \mathcal U(K)$
over $\eta_Z$, hence one generic output arc $\alpha:\Spec K[[z]]\to X$
with center $x=\alpha(0)\in V_0(K)$. For every
normalized branch use this same $K$, this same $\xi$, and these
same constant affine-tail values to lift the branch to $\mathcal U$.
After choosing a uniformizer and extracting a root of a unit,
each lift has
\[
 s=\tau^e,\qquad e\ge1.
\]
Thus comparisons between branches below have the same entire
special arc and the same residue embeddings, not only the same
center in $X$. A subsequent finite ramified base change used to
resolve the source may increase this test exponent; its actual
branch multiplicity $e_{\mathfrak p}$ will be recovered in
Lemma~\ref{beta:lem-collision-branches}.
Completion here is taken in the finite local ring $C$; the subsequent
source series are still full formal series. In particular, we do
not replace a family of arcs by a single jet cutoff. The coefficient
of $z^d$ in a numerator is nevertheless a finite coefficient
function: $c_1=0$ makes $D_s(z)=\prod_i(z-sc_i)$ divisible by $z$,
so only the first $d+1$ powers in its adic expansion can contribute.
Include these functions, for $0\le d\le b$, in the chosen
finite presentation before forming $C$.

\emph{The source algebra over a complete parameter ring.}
We will use the following elementary calculation, including with
$R=K[\lambda][[\tau]]$ and $s=\tau^e$. If $R$ is separated,
complete, and torsion-free for the $\tau$-adic topology, and
$s\in\tau R$, then substitution $q_0=D_s(z)$ induces
\begin{equation}\label{beta:eq-complete-marked-source}
 R[[q_0]][z]/(D_s(z)-q_0)\xrightarrow{\ \sim\ }R[[z]],
 \qquad D_s(z)=\prod_i(z-sc_i).
\end{equation}
Indeed, $c_1=0$ makes $D_s(z)$ divisible by $z$, so the
substitution is defined coefficientwise. Both sides are
$\tau$-adically complete, separated, and torsion-free; on the
left use the basis $1,z,\ldots,z^{k-1}$ over $R[[q_0]]$.
Modulo $\tau$ the map is the monic-division isomorphism
\[
 (R/\tau R)[[q_0]][z]/(z^k-q_0)
 \xrightarrow{\ \sim\ }(R/\tau R)[[z]].
\]
Successive lifting modulo $\tau^N$ proves surjectivity of
\eqref{beta:eq-complete-marked-source}; if an element lies in
its kernel, this reduction and cancellation of $\tau$ put it
in every $\tau^N$ times the source, proving injectivity.
Thus a series in $R[[z]]$ is an element of the actual completed
marked-source algebra, not only of an additional joint completion.
The same calculation applies with $R=K[[s]]$ and parameter $s$.

\begin{lemma}[Normal form along a collision branch]
\label{beta:lem-collision-normal-form}
Use the family $S\to\A^1_s$, the nice chart
$h:\mathcal U=Y\times\A^J\to S$, and the output point
$\xi\in\mathcal U(K)$ chosen above. Its image in $S(K)$ is
$\alpha:\Spec K[[z]]\to X$, and $x=\alpha(0)\in V_0(K)$.
Retain $p_i=\ell_i e_{E_i}$ from
Subsection~\ref{beta:subsec-fixed-source-maps}; the multiplicity
$\ell_i$ is a contact order, whereas $m_i=r_0w_{A'}(p_i)$ is the
pole bound used in $G_s(z)$. Then:
\begin{enumerate}[(i)]
\item Let $\mathfrak p\in\mathcal B_Z$ and lift its normalized
branch to $\mathcal U$ with special point $\xi$. After a finite
ramified extension, write its parameter as $\tau$ and
$s=\tau^e$. There are a uniquely determined $u\in U_x(K)$
and a morphism $a:\Spec K[[\tau,z]]\to U$, with $a(0,0)=u$,
such that
\begin{equation}\label{beta:eq-collision-normal-form}
 \gamma(\tau,z)=F\bigl(a(\tau,z),z/\tau^e\bigr).
\end{equation}
Here $\gamma$ is the induced map on the punctured marked source
$\Spec K[[\tau,z]][D_{\tau^e}(z)^{-1}]$, and $z/\tau^e$
denotes the point $[z:\tau^e]\in\Pj^1$. This point is defined
on that source because $c_1=0$ makes $z$ invertible there; at
$\tau=0$ it equals $\infty$. Moreover,
$a(0,z)=a_0(z)$, where
\[
 a_0:\Spec K[[z]]\longrightarrow U,
 \qquad \operatorname{ev}\circ a_0=\alpha,
 \qquad a_0(0)=u
\]
is the unique lift through the finite \'etale map
$\operatorname{ev}:U\to V_0$.
\item Conversely, for each $u\in U_x(K)$ this lift $a_0$ defines
\[
 \gamma_u(s,z)=F\bigl(a_0(z),z/s\bigr)\in S(K[[s]]).
\]
Here $z/s$ likewise denotes $[z:s]\in\Pj^1$. Its special
fiber is $\alpha$ and its generic fiber has the
prescribed exact-contact labels $p_i$. The lift of $\gamma_u$
through $h$ with special point $\xi$ projects to $W\subset Y$.
Its parameter is $s$, with no ramified change of coefficients.
\end{enumerate}
The exponent $e$ in (i) is the exponent of the chosen test family;
it need not equal the branch multiplicity $e_{\mathfrak p}$.
\end{lemma}

\begin{proof}
\emph{Step 1: the proper exceptional curve.}
Put $R=K[[\tau]]$ and $T=\Spec R[[z]]$.
Equation~\eqref{beta:eq-complete-marked-source} identifies the
completed marked source with $R[[z]]$. The pole conditions give
\[
 g_j(\gamma)=\frac{N_j(\tau,z)}{G_{\tau^e}(z)},
 \qquad N_j\in R[[z]].
\]
Thus $\gamma$ is a morphism
$T\setminus V(D_{\tau^e})\to X\subset M'$, hence a rational map
$T\dashrightarrow M'$. Resolve this rational map and the union
of the special fiber with the marked divisors; resolution by
point blowups is available for this excellent regular surface
\cite[Tags 0C5H and 0BIC]{Stacks}. Refine the resolution so that
it dominates
\[
 \rho_e:B_e:=\operatorname{Bl}_{(\tau^e,z)}T\longrightarrow T.
\]
The two charts of $B_e$ have equations
\[
 z=\tau^e w,\qquad zv=\tau^e,
 \qquad v=w^{-1}\text{ on their overlap}.
\]
The exceptional line has coordinate $w$, markings $w=c_i$,
and attachment $w=\infty$ to the strict transform of the outer
disk $\tau=0$. The latter maps by $\alpha$ and its attachment
maps to $x\in X$.

The finitely many point blowups of the source extend to blowups
of $\Pj^1_R$ at points of its special fiber: inductively, each
center is a $K$-point in the formal neighborhood already retained.
Apply semistable reduction to this proper genus-zero source
model, after a finite ramified base change
\cite[Sections~55.14--55.18]{Stacks}, retaining the marked sections.
Concretely, normalize a sufficiently ramified base change and
resolve the resulting monomial surface charts, retaining the
marked sections. The resulting nodal model dominates the
base-changed source model and still carries the pulled-back
target map near its exceptional locus. Its exceptional part is
a proper tree of rational curves. We again denote the uniformizer
by $\tau$ and write $s=\tau^e$. The target map is used only on
the formal neighborhood of this tree. The source carries the divisorial logarithmic structures
of its special fiber and marked sections. Pullbacks of local
boundary equations are monomials times units, so the resolved
map is a logarithmic morphism. Restrict to the proper exceptional
tree, replace its attachment to the outer disk by an output
marking, and stabilize the resulting logarithmic map. Replace its log
structure by the basic one using
\cite[Proposition~1.24]{GSLogGW}. The output contact
is zero because its image is $x\in X$; the input contacts are
$p_i$. Its stabilized marked source is
$(\Pj^1;c_1,\ldots,c_k,\infty)$, since every extra exceptional
component contracts to $B_e$. This construction uses only the
proper exceptional curve; it does not assert that the original
formal map extends to a map from $\Pj^1_R$.

If $\beta'$ is the class of the extracted map on $M'$, logarithmic
balancing gives
\[
 D'_\alpha\cdot\beta'
 =\sum_{i:E_i=D'_\alpha}\ell_i\quad\text{for every }\alpha,
 \qquad A'\cdot\beta'=\sum_i w_{A'}(p_i).
\]
It is therefore one of the finitely many classes covered by
Theorem~\ref{beta:thm-generic-log-maps}. That theorem identifies
the stabilized map with a unique $F(u,-)$, $u\in U_x(K)$,
and makes its source a smooth marked projective line.
Consequently every exceptional component other than the
principal line is contracted by the target map: a nonconstant
component cannot be removed when stabilizing a stable map.
The resolved map descends to $B_e$. Indeed, its reduced graph
image over $B_e$ is proper with zero-dimensional fibers,
hence finite and birational; both displayed charts of $B_e$
are normal, so that image is $B_e$.

\emph{Step 2: inversion in the fixed-contact coordinates.}
Complete $B_e$ along its exceptional line and denote this formal
scheme by $\widehat B_e$. On this line the map is $F(u,w)$.
Away from the markings, the morphism
\[
 (F,w):U\times\Pj^1\longrightarrow M'\times\Pj^1
\]
is \'etale along $\{u\}\times(\Pj^1\setminus\{c_i\})$,
by Lemma~\ref{beta:lem-fixed-source-log-differential}. Its formal
inverse gives a unique parameter map to $U$ reducing to $u$.
At $w=c_i$, choose \'etale target coordinates
$x_1,\ldots,x_n$, $n=\dim X$, such that the only boundary
component through $F(u,c_i)$ is $E_i=\{x_1=0\}$. On a
neighborhood of $(u,c_i)$ write
\[
 x_1(F(v,w))=(w-c_i)^{\ell_i}\eta_i(v,w),
 \qquad \eta_i(v,w)\in\mathcal O^\times.
\]
The descended branch has the same divisor along that section,
so $x_1(\gamma)/(w-c_i)^{\ell_i}$ is a unit there. There are
no additional horizontal boundary divisors because the original
map takes values in $X$ off the markings; there are no vertical
boundary components because neither the exceptional line nor
the outer disk maps into $D'$.
The morphism given by
\[
 (v,w)\longmapsto
 \bigl(\eta_i(v,w),x_2(F(v,w)),\ldots,x_n(F(v,w)),w\bigr)
\]
is \'etale along $(u,c_i)$: its Jacobian in the $v$ directions
is obtained from the logarithmic differential of $F$ by
multiplying its first row by the unit $\eta_i$.
Its formal inverse applied to
\[
 \bigl(x_1(\gamma)/(w-c_i)^{\ell_i},x_2(\gamma),\ldots,
 x_n(\gamma),w\bigr)
\]
gives the required parameter near the marking. Uniqueness of
these inverses makes them agree on overlaps, including the
chart at $w=\infty$.

Shrink $U$ to an affine neighborhood of $u$. The resulting
formal morphism $\widehat B_e\to U$ descends to $T$ because
\[
 (\rho_e)_*\mathcal O_{B_e}=\mathcal O_T,
 \qquad
 \Gamma(\widehat B_e,\mathcal O_{\widehat B_e})=K[[\tau,z]].
\]
The first equality follows from proper birationality over the
normal scheme $T$; the second follows by completing along
$(\tau,z)$ and applying the theorem on formal functions
\cite[Tags 0AY8 and 02OC]{Stacks}. This gives $a$ and
\eqref{beta:eq-collision-normal-form}. Reduction on the outer
disk gives $\operatorname{ev}(a(0,z))=\alpha(z)$ and
$a(0,0)=u$. Formal \'etaleness of $\operatorname{ev}$ gives
the asserted uniqueness of $a_0$.

\emph{Step 3: the converse in the actual coefficient schemes.}
For $u\in U_x(K)$, lift $\alpha$ uniquely to $a_0$ and shrink
to an affine neighborhood of $u$. Each $g_j\circ F$ has poles
bounded by $\sum_i m_i\{c_i\}$ and is regular at infinity.
Multiplication by $\prod_i(w-c_i)^{m_i}$ therefore gives a
section of $\mathcal O_{\Pj^1}(b)$, whose basis
$1,w,\ldots,w^b$ supplies regular coefficient functions $P_{jd}$
on this neighborhood, with
\[
 g_j(F(v,w))=
 \frac{\sum_{d=0}^{b}P_{jd}(v)w^d}
      {\prod_i(w-c_i)^{m_i}}.
\]
For a morphism $a:\Spec K[[s,z]]\to U$ whose restriction at
$s=0$ is $a_0$, substitution
gives
\begin{equation}\label{beta:eq-collision-normal-form-coordinates}
 g_j\bigl(F(a(s,z),z/s)\bigr)=
 \frac{\sum_{d=0}^{b}P_{jd}(a(s,z))z^d s^{b-d}}
      {G_s(z)}.
\end{equation}
Take $a(s,z)=a_0(z)$. By
\eqref{beta:eq-complete-marked-source} for $R=K[[s]]$, its
numerator belongs to
\[
 \mathcal O_s=R[[q_0]][z]/(D_s(z)-q_0).
\]
The denominator is invertible in
$\mathcal K_s=\mathcal O_s[D_s^{-1}]$. The identities of
$X$ hold because they hold for $F$, and the factor
$(w-c_i)^{\ell_i}$ times a unit gives exactly contact $p_i$.
Setting $s=0$ in the punctured source gives
$g_j(\operatorname{ev}(a_0(z)))=g_j(\alpha(z))$.
These equations therefore define $\gamma_u\in S(K[[s]])$
with the claimed generic and special fibers.

The \'etale morphism $h:\mathcal U\to S$ lifts this family
uniquely with special point $\xi$: lift modulo each $s^N$
by formal \'etaleness and use finite presentation over the
complete ring $K[[s]]$. Its projection to $Y$ has generic point
in $V^\circ$. Every equation of $W$ vanishes after inverting
$s$, hence already over the $s$-torsion-free ring $K[[s]]$.
Thus the projection factors through $W$. In particular,
$U_x\ne\varnothing$ implies $\eta_Z\in W$.
\end{proof}

\subsection{Branch multiplicities and preservation of the curve class}
\label{beta:subsec-collision-multiplicities}

\begin{lemma}[Branches and multiplicities of the fixed-source collision]
\label{beta:lem-collision-branches}
In the setup of Subsection~\ref{beta:subsec-collision-normal-forms},
extraction of the marked curve induces a bijection
\[
 \mathcal B_Z\xrightarrow{\ \sim\ }U_x(K),
 \qquad\mathfrak p\longmapsto f_{\mathfrak p},
\]
and $e_{\mathfrak p}=1$ for every $\mathfrak p\in\mathcal B_Z$.
Consequently the coefficient of $[Z]$ in specialization of the
input fundamental cycle is $\#U_x(K)$. The normalized coefficient
is unchanged by compatible finite presentations and their smooth
comparisons.
\end{lemma}
\begin{proof}
\emph{Step 1: interpolation in the same local ring.}
If $\mathcal B_Z=\varnothing$, the converse in
Lemma~\ref{beta:lem-collision-normal-form} gives $U_x=\varnothing$,
so all assertions hold. Otherwise fix $\mathfrak p\in\mathcal B_Z$
and apply that lemma to a lifted branch. Write its normal form as
$F(a(\tau,z),z/\tau^e)$, with extracted map $f=F(u,-)$ and
$a_0(z)=a(0,z)$. We calculate $e_{\mathfrak p}$ in $C$, without
identifying it with the possibly ramified test exponent $e$.
Choose an \'etale coordinate map $q:U\to\A^n$ near $u$, and set
\[
 q(a_\lambda)=q(a_0)+\lambda\bigl(q(a)-q(a_0)\bigr).
\]
Formal \'etaleness uniquely defines $a_\lambda$ over
$K[\lambda][[z]][[\tau]]$, with reduction $a_0(z)$ modulo $\tau$.
Insert it in \eqref{beta:eq-collision-normal-form-coordinates} with
$s=\tau^e$. Equation~\eqref{beta:eq-complete-marked-source}, for
$R=K[\lambda][[\tau]]$, shows that every resulting numerator
belongs to $\mathcal O_R$; inversion of $G_{\tau^e}$ gives
an element of $\mathcal O_R[D_{\tau^e}^{-1}]$ with the stated
pole bounds. The result is therefore an $R$-point of $S$,
with constant special arc $\alpha$, and,
over $\tau\ne0$, has exactly the prescribed input contacts.
This last assertion follows from the same unit factorizations at
$w=c_i$ used above: their reductions are the nonzero units of $f$.

Lift this family through $\mathcal U\to S$ with its prescribed constant
special lift. Formal \'etaleness \cite[Tag 04FD]{Stacks} gives compatible
unique lifts modulo every $\tau^N$. Projection to the same finite factor $Y$
then gives
\[
 C\longrightarrow K[\lambda][[\tau]],\qquad s\longmapsto\tau^e.
\]
Indeed, the special map to $Y$ is independent of $\lambda$ and
has image $\eta_Z$. Thus a function $g\notin\mathfrak m_{\eta_Z}$
has image
\[
 g(\eta_Z)+\tau r(\lambda,\tau),\qquad g(\eta_Z)\in K^\times,
\]
which is invertible in $K[\lambda][[\tau]]$. The map therefore
factors through $\mathcal O_{Y,\eta_Z}$. As in
Lemma~\ref{beta:lem-collision-normal-form}(ii), its generic
contact conditions and $\tau$-torsion-freeness make every equation
of $W$ vanish. The fixed geometric special point lifts the map
through $\mathcal O^{\mathrm{sh}}_{W,\eta_Z}$: each defining
\'etale neighborhood lifts uniquely modulo $\tau^N$ and then over
the complete ring. Finally, the maximal ideal maps into $(\tau)$,
so the map extends to its completion $C$. Evaluation at
$\lambda=0,1$ recovers the two endpoint homomorphisms.

Since $K[\lambda][[\tau]]$ is a domain, the kernel is prime.
It does not contain $s$, hence is a minimal prime of the
one-dimensional local ring $C$. Both endpoint kernels contain it
and also avoid $s$, so all three kernels are this same minimal
prime $\mathfrak p$. Therefore the original branch and
$F(a_0(z),z/\tau^e)$ lie on the same geometric branch.

\emph{Step 2: the collision parameter has order one.}
The endpoint $F(a_0(z),z/\tau^e)$ is the pullback of
$F(a_0(z),z/s)$ over $K[[s]]$. Its lift through $\mathcal U$ also descends
to $K[[s]]$, by uniqueness with the specified special lift. This
is a statement about all the retained finite-factor coordinates;
we do not require the omitted affine coordinates to stay constant
during interpolation. We have an injection
$C/\mathfrak p\hookrightarrow K[[s]]$. If $B$ is its normalization
and $\pi_B$ a uniformizer, integrality and normality of $K[[s]]$
extend the injection to $B$. Valuations now give
\[
 1=\operatorname{ord}_{K[[s]]}(s)
   =\operatorname{ord}_B(s)\,
                       \operatorname{ord}_{K[[s]]}(\pi_B).
\]
Both factors on the right are positive integers. Hence
$\operatorname{ord}_B(s)=1$.

\emph{Step 3: the branch bijection.}
The same interpolation proves that any two branches extracting
the same $f$ coincide: they both contain the unique unramified
family determined by $u$ and $\alpha$. Conversely the extracted
map is intrinsic to a branch. If $N_{jd}=[z^d]N_j$, formula
\eqref{beta:eq-collision-normal-form-coordinates} gives
\[
 \frac{N_{jd}}{s^{b-d}}
 =\sum_{\ell\le d}s^{d-\ell}
       [z^{d-\ell}]P_{j\ell}(a(\tau,z)),\qquad 0\le d\le b.
\]
These elements are integral on the normalized branch, and their
residues are $P_{jd}(u)$. Accordingly
\[
 g_j(f(w))=
 \frac{\sum_{d=0}^b\overline{N_{jd}/s^{b-d}}\,w^d}
      {\prod_i(w-c_i)^{m_i}}.
\]
The retained coefficient functions determine these residues
independently of the uniformizer. The affine generators determine
$f$ on the complement of the markings, and separatedness determines
its extension to $\Pj^1$. Distinct maps therefore give distinct
branches. Conversely each $u\in U_x(K)$ yields the unramified family
above, proving surjectivity of this indexing as well as uniqueness.

\emph{Step 4: specialization and comparison.}
Formula~\eqref{normal:eq-residue}, with residue degrees accounted
for by geometric branches, gives the specialization coefficient
$\sum_{\mathfrak p\in\mathcal B_Z}e_{\mathfrak p}=\#U_x(K)$
by the preceding steps. Its compatibility with smooth comparison
gives the same coefficient on each retained presentation.
\end{proof}

\begin{proposition}[The curve class of a collision branch]
\label{beta:prop-class-preservation}
Fix nonzero input labels $p_1,\ldots,p_k$, $k\in\{2,3\}$,
a general marked source $(\mathbb P^1;c_1,\ldots,c_k,\infty)$,
and a geometric generic output arc $\alpha$ as above.
Let $\pi:(M',D')\to(M,D)$ make the input labels divisorial,
and let $\mathcal B_Z$ be the geometric branches in a compatible
finite presentation of the horizontal input-contact closure at
the output arc component. For $\mathfrak p\in\mathcal B_Z$,
let $f_{\mathfrak p}:\mathbb P^1_K\to M'_K$ be the map in its
normal form. Then
\[
 \beta(\mathfrak p):=\pi_* (f_{\mathfrak p})_*[\mathbb P^1_K]
       \in N_1(M)_{\mathbb Z}/\mathrm{tors}
\]
is independent of the uniformizer, ramified test parameter,
source resolution, and compatible finite presentation.
It is unchanged after further logarithmic modification of the
target, provided that the curve class is pushed to $M$.
In particular it belongs to the coefficient monoid $Q$ and satisfies
\[
 A\cdot\beta(\mathfrak p)=\sum_i w_A(p_i).
\]
More precisely, for each $\beta\in Q$, the bijection of Lemma~\ref{beta:lem-collision-branches}
restricts to a bijection
\[
 \{\mathfrak p\in\mathcal B_Z:\beta(\mathfrak p)=\beta\}
 \xrightarrow{\sim}
 \coprod_{\pi_*\beta'=\beta}U_{\beta',x}(K).
\]
\end{proposition}
\begin{proof}
Write $g_j(\gamma)=N_j(s,z)/G_s(z)$ and
$N_{jd}=[z^d]N_j$, and retain all $N_{jd}$ with $0\le d\le b$
in the finite presentation. Lemma~\ref{beta:lem-collision-normal-form} and Step~3 of the
proof of Lemma~\ref{beta:lem-collision-branches} give
\[
 \operatorname{ord}_{\mathfrak p}(N_{jd})
       \ge (b-d)\operatorname{ord}_{\mathfrak p}(s),
 \qquad
 g_j(f_{\mathfrak p}(w))=
 \frac{\sum_{d=0}^{b}
       \overline{N_{jd}/s^{b-d}}\,w^d}
      {\prod_i(w-c_i)^{m_i}}.
\]
The bars denote residues in the normalization of the branch.
They are residues of specified rational functions, so they do
not depend on a uniformizer. A ramified extension of the branch
valuation ring preserves these residues. Every extraction by
source resolution has this same normal form and hence this same
map on the complement of the markings. Separatedness of $M'$
then identifies its extension across the markings.

For a compatible smooth finite-factor comparison, the functions
$s$ and $N_{jd}$ pull back to the functions with the same names.
Choose a common algebraically closed coefficient field and the
same lifted output arc on both presentations.
Lemma~\ref{beta:lem-collision-branches} identifies both sets of
branches with the same $U_x(K)$. The displayed residues show
that the comparison respects these identifications, since $s$
and every retained $N_{jd}$ pull back unchanged. The orders of
$s$ agree and are one by that lemma.
This proves class preservation on each branch, not merely
preservation of the sum of its specialization multiplicities.
\'Etale changes of nice chart and comparisons through common
refinements give the same conclusion.

For a further modification $\rho:(M'',D'')\to(M',D')$,
the extracted maps to $M'$ agree with the compositions of the
maps extracted on $M''$: both agree away from the markings,
where the target modifications are the identity on $X$.
Thus their proper pushforward cycles agree. Any two target
modifications have a common refinement, which proves the stated
independence after pushforward to $M$. Effective pushforward
places the class in $Q$. The degree identity follows from
logarithmic balancing and the projection formula. Finally,
the branch-to-map bijection preserves the map itself; restricting
it to the open-and-closed fixed-class pieces $U_{\beta'}$
gives the displayed classwise bijection.
\end{proof}

\section{Curve-class collision traces}
\label{beta:subsec-refined-traces}

\begin{definition}[Refined two-input and three-input traces]
\label{beta:def-refined-traces}
Let
\[
 \mathcal R^{\mathrm{loop}}_{M,D,Q}
       :=\bigoplus_{p\in\Lambda_D}R_Q\Theta_p
\]
be a free module, with no multiplication yet imposed, and put
$\widetilde\epsilon(\sum_p a_p\Theta_p)=a_0$.
For $k=2,3$ and nonzero labels $p_1,\ldots,p_k$, choose the
generic configuration, output arc, and finite presentation above.
Define
\begin{equation}\label{beta:eq-branch-traces}
 \widetilde T_k(\Theta_{p_1},\ldots,\Theta_{p_k})
 :=\sum_{\mathfrak p\in\mathcal B_Z}
                    e_{\mathfrak p}q^{\beta(\mathfrak p)}\in R_Q.
\end{equation}
For zero labels impose
\[
 \widetilde T_2(\Theta_0,\Theta_p)
 =\widetilde T_2(\Theta_p,\Theta_0)
 =\begin{cases}1&p=0,\\0&p\ne0,\end{cases}
 \qquad
 \widetilde T_3(\Theta_0,\Theta_p,\Theta_q)
 =\widetilde T_2(\Theta_p,\Theta_q),
\]
with the same rule in either other position. Extend the forms
$R_Q$-multilinearly. Theorem~\ref{beta:thm-classwise-comparison}
proves independence of
all the choices and consistency with permutations of the inputs.
\end{definition}

\begin{proof}[Proof of Theorem~\ref{beta:thm-classwise-comparison}]
For each $\beta\in Q$, Proposition~\ref{beta:prop-class-preservation}
and Lemma~\ref{beta:lem-collision-branches} give
\[
 \begin{aligned}
 [q^\beta]\widetilde T_k(\Theta_{p_1},\ldots,\Theta_{p_k})
 &=\sum_{\substack{\mathfrak p\in\mathcal B_Z\\
                         \beta(\mathfrak p)=\beta}}e_{\mathfrak p}\\
 &=\sum_{\substack{\beta'\in\Gamma\\\pi_*\beta'=\beta}}
                      \#U_{\beta',x}(K)\\
 &=L_\beta(p_1,\ldots,p_k).
 \end{aligned}
\]
The last equality is Theorem~\ref{beta:thm-generic-log-maps};
degrees of finite \'etale schemes are unchanged by extension
to the common algebraically closed field $K$.
Theorem~\ref{beta:thm-frobenius} gives the second equality in
\eqref{beta:eq-classwise-traces}. Balancing bounds the curve
classes by $A\cdot\beta=\sum_i w_A(p_i)$, so these coefficient
identities are identities in the monoid ring $R_Q$.
Symmetry and independence of the generic choices follow also
from the logarithmic invariants in this formula. Preservation
of each class under the geometric comparisons, rather than only
of the unweighted sum, was proved in
Proposition~\ref{beta:prop-class-preservation}.

For \eqref{beta:eq-augmented-traces}, the simultaneous collapse
$z=sc_i$ along the positive real ray computes the iterated
fusion product. For the slice $(0,s)$ this is
\cite[Lemma~11.2]{LoopsMirrors}, and for three inputs it follows from
\cite[Lemma~11.3 and Corollary~11.4]{LoopsMirrors}.
The inputs are their normalized fundamental classes.
\cite[Remark~18.2]{LoopsMirrors} identifies the trace
of the resulting product with the coefficient of $[Z]$ in the
finite-factor specialization. Step~4 of the proof of
Lemma~\ref{beta:lem-collision-branches} computes this coefficient
as $\sum_{\mathfrak p}e_{\mathfrak p}$, which is the augmentation
of \eqref{beta:eq-branch-traces}. The finite sums and the
classwise comparison remain valid after changing the polarization,
by \cite[Theorem~1.6 and Proposition~11.8]{LoopsMirrors} and the
independence of the logarithmic invariants from the chosen ample
degree bound. If an input label is zero, remove that input;
the conventions of Definition~\ref{beta:def-refined-traces}
and the unit on both sides give all remaining cases.

Transport the augmented Gross--Siebert multiplication to $R_X$ by the
theta basis and denote it by $\star$. The two-input identity makes
$T_2(a,b)=\epsilon(ab)=\epsilon(a\star b)$ invariant under both
products. Its radical $I_\epsilon$ is consequently an ideal for each.
The three-input identity gives $T_2(ab-a\star b,c)=0$ for every
$c\in R_X$, proving equality of the quotient products. Since
$\epsilon(I_\epsilon)=0$, products of any number of inputs have the
same arc coefficient. Applying the augmentation to
Theorem~\ref{beta:thm-frobenius} now gives \eqref{beta:eq-all-aug-traces}.
\end{proof}

\section{Reconstruction of the absolute mirror algebra}
\label{beta:subsec-reconstruction}

\subsection{The trace and canonical singularities}
\label{trace:subsec}

There is a way to test nondegeneracy on the Gross--Siebert
side before identifying the two products. For this test use a
projective boundary refinement as in
\cite[Lemma~16.6]{LoopsMirrors}, so that all nonempty intersections
of boundary components are connected. In this subsection write
$(M,D)$ for the refined pair and put
\[
 B=R_{M,D}^{\mathrm{GS},1}\otimes_{\bQ}\C,\qquad
 Y=\Spec B,\qquad e=\epsilon_{\mathrm{GS},1}\otimes 1,\qquad
 J=\{f\in B:e(fB)=0\}.
\]
Thus $Y$ is the fibre with all curve monomials equal to one, not a
generic fibre. We assume $n\ge2$.

\begin{theorem}[Canonical singularities and the trace]
\label{trace:criterion}
Under the absolute hypotheses, $Y$ is integral, normal, Gorenstein
and log canonical. Moreover,
\[
 I_\epsilon=0
 \quad\Longleftrightarrow\quad J=0
 \quad\Longleftrightarrow\quad Y\text{ is canonical}.
\]
For every log canonical centre $Z$ of $Y$, its defining ideal
$I(Z)$ is contained in $J$. In particular, if there are such
centres, they have a common point.
\end{theorem}

\begin{corollary}\label{trace:isolated}
If $Y$ is klt outside a finite set, in particular if it has
only isolated singularities, it is canonical.
Theorem~\ref{beta:thm-coefficient-comparison} then applies, also to
the original pair before refinement.
\end{corollary}

The first equivalence in Theorem~\ref{trace:criterion} follows
from Theorem~\ref{beta:thm-classwise-comparison}: the two-input
matrices agree, including after refinement and augmentation.
Scalar extension causes no difficulty even for the infinite
matrix. A relation with finite support over $\C$ splits into
rational relations by taking a $\bQ$-basis of the span of its
coefficients. The same argument applies before refinement since
the loop trace is intrinsic. For a Gorenstein variety, canonical
and klt are equivalent. We prove the remaining assertions below.

\begin{lemma}[A chamber residue]\label{trace:period}
The variety $Y$ has the singularity properties in the first
sentence of Theorem~\ref{trace:criterion}. There are a generator
$\eta$ of its dualizing sheaf and an embedding
\[
 \iota:\C(Y)\hookrightarrow
 L=\C((x_1))\cdots((x_n))((s))
\]
with the following properties. Differentiate in the $x_i$ only,
holding $s$ fixed. The image of $\eta$ as a rational differential
form is $\bigwedge_i d\log x_i$. Write $\mathop{\rm Res}\alpha$
for the simultaneous constant coefficient, including $s^0$, of
the image of a rational $n$-form $\alpha$ in this frame. Then
\[
 \mathop{\rm Res}(b\eta)=e(b)\quad(b\in B),\qquad
 \mathop{\rm Res}(d\gamma)=0
 \quad(\gamma\in\Omega^{n-1}_{\C(Y)/\C}).
\]
\end{lemma}

\begin{proof}
\emph{The algebraic family.}
Choose an ample $A=\sum_i k_iD_i$ with all $k_i$ positive
integers. Write $\theta_p=\vartheta_p^{\mathrm{GS}}$ in $B$ and
$F_mB=\langle\theta_p:w_A(p)\le m\rangle$. By
\eqref{beta:eq-gs-degree-balance}, the base change
$q^\beta\mapsto s^{A\cdot\beta}$ is the Rees algebra
\[
 S=\bigoplus_{m\ge0}F_mB\,s^m\subset B[s],
 \qquad \widehat\theta_p=s^{w_A(p)}\theta_p .
\]
In particular $S$ is free over $\C[s]$ on the
$\widehat\theta_p$. This construction uses the Gross--Siebert
product only.

\emph{The charts to each order.}
Put $S_k=S/(s^{k+1})$ and $C_k=\C[s]/(s^{k+1})$.
We spell out the wall-structure input, with numbering as in
\cite{GHSperiod,GSCanonical}. The identity resolution of our
smooth projective log Calabi--Yau pair meets the hypotheses of
\cite[Proposition~1.6]{GSCanonical}: there is a zero-dimensional
stratum and the intersections are connected. All components are
good. Modulo the monomial ideal of classes of $A$-degree $>k$,
whose complement is finite and whose radical is the positive
monomial ideal, use the canonical consistent wall structure
of \cite[Theorems~5.1, 5.2 and 6.1]{GSCanonical}.
More precisely, we use the \emph{absolute affine} construction.
Before changing the coefficient ring,
\cite[Propositions~2.16, 2.19 and Theorems~3.19, 3.24]{GHSperiod}
give a flat open scheme, the theta basis of its global functions,
and their broken-line multiplication. The restrictions of the
basis elements to chambers and slabs are those of
\cite[Theorem~5.1]{GSCanonical}; the two localizations of each
slab send its restriction to the prescribed adjacent functions.
The equality of structure constants in
\cite[(6.1)--(6.2) and Theorem~6.1]{GSCanonical} identifies
that very multiplication with the absolute punctured product,
including $r=0$; zero inputs use the unit convention. Therefore
the assignment from the punctured algebra to each of the
chart rings is a ring homomorphism, and the crossing and
localization diagrams commute. Tensor \emph{these maps} with
$C_k$. This does not assume formation of global sections
commutes with nonflat base change and does not use a compact
mirror gluing theorem.

The closed fibre is the face ring: on a maximal cone the reduction
of $\widehat\theta_p$ is the monomial of exponent $p$ if $p$
belongs to that cone and is zero otherwise. Indeed the wall
functions reduce to one and crossing a ridge into a different
cone with nonzero transverse exponent costs positive curve
degree. These monomial restrictions give precisely the
Stanley--Reisner presentation since the intersections are
connected. Thus \cite[Theorem~16.7 and Proposition~16.8]{LoopsMirrors}
apply to this filtration: $F_0B=\C$, every step is finite
dimensional, and the face ring is reduced, pure of dimension $n$,
graded Gorenstein of shift zero and semi-log-canonical.
In particular $S$ is finitely generated and Gorenstein, with a
weight-zero generator $\omega$ of $\omega_{S/\C[s]}$; $Y$ is
connected, reduced, pure of dimension $n$, Gorenstein and
semi-log-canonical.

For a chamber inside a maximal cone the chart is
$C_k[x_1^{\pm1},\ldots,x_n^{\pm1}]$. Along a ridge $\rho$ the
chart for a slab is
\begin{equation}\label{trace:node}
 C_k[\Lambda_\rho][Z_+,Z_-]/
     (Z_+Z_--s^d f_\rho),\qquad
 d=A\cdot C_\rho>0 .
\end{equation}
Here $\Lambda_\rho$ is the tangent lattice, $C_\rho$ the
corresponding complete stratum curve and $f_\rho$ a unit in the
tangential Laurent ring, reducing to one. The kink is
$[C_\rho]$; see \cite[Remark~3.4, Construction~3.16 and
\S5.1, (5.1)--(5.2)]{GSCanonical}. The two localizations at
$Z_\pm$ are the two adjacent chamber charts. These are actual
opens in $\Spec S_k$: invert $\widehat\theta_p$ with $p$ the
sum of the primitive rays of the maximal cone, respectively
the ridge. Modulo $s$ the resulting restriction is precisely
the corresponding torus, respectively the node times the
ridge torus, since a ridge has exactly two adjacent maximal
cones. The restriction is an isomorphism to each order by
filtering by powers of $s$: both sides are flat over $C_k$
(the slab has the usual basis of unmixed powers of $Z_\pm$
over the Laurent ring). Under these isomorphisms the overlap
maps are the same ones: on crossing a wall or localizing a
slab the images of every $\widehat\theta_p$ agree by the
commuting diagrams just described. Two different ridges can
overlap only on maximal tori, as is already seen on the closed
fibre. Charts for the same ridge agree via the joint maps, or
by testing equalities on the two adjacent tori, which are
jointly schematically dense to every order. Thus these are opens
of one algebra with its prescribed multiplication. Their union
omits only a closed subset of codimension at least two.

\emph{Normality.}
The relative nonsmooth locus of $\Spec S/\A^1$ is cut out by
the $n$-th Fitting ideal of relative differentials. At a generic
ridge, modulo $s^{d+1}$, the ideal contains $Z_+,Z_-$ by
\eqref{trace:node}, hence contains $s^d$. Consequently the
untruncated ideal contains $s^d$ locally there, by cancelling a
unit $1-sh$. No horizontal component of that locus meets the
generic ridge, or a maximal torus. If $\operatorname{Sing}Y$
contained a divisor, its product with $\Gm$ would have closure
of dimension $n$ in $\Spec S$, contained in this locus. The
closure meets $s=0$ by contraction to the vertex, in dimension
$n-1$ by the principal ideal theorem. This is impossible by the
chart calculation. Thus $Y$ is regular in codimension one and
is normal by Cohen--Macaulayness, hence integral by connectedness.
Normal semi-log-canonical means log canonical.
Lemma~\ref{normal:lem-rees} also gives normality of $S$.

\emph{The volume to all orders.}
Orient the maximal cones coherently by the iterated residues
of the original logarithmic volume form. Indeed $C_\rho$ has
two marked endpoints and is $\Pj^1$ by adjunction; the two
residues of the induced logarithmic one-form are opposite.
The facet adjacency graph is connected by
\cite[Theorem~16.7]{LoopsMirrors}, so one common normalization
suffices. In the corresponding oriented bases the chamber
generators $\bigwedge_i d\log x_i$ agree across a wall:
the change $x^m\mapsto x^m f^{\langle \nu,m\rangle}$ has
logarithmic determinant one since the exponents of $f$ are
tangent to the wall. On a slab the tangential volume wedged
with $d\log Z_+$ and with $-d\log Z_-$ gives the restrictions
of a single relative hypersurface residue generator of
\eqref{trace:node}. Agreement on both tori determines the
generator on the slab: restriction to the two localizations
is jointly injective modulo $s$ and hence by flatness to each
order. Thus the charts glue the indicated volume also in the
presence of subdivisions and joints.

This generator has weight zero. Indeed the boundary grading of
\cite[Construction~3.16]{GSCanonical} and
\cite[Theorem~4.17]{GHSperiod}, paired with the $k_i$, gives
weight $A\cdot\beta$ to $q^\beta$ and $w_A(p)$ to the theta
lift. The action scales the chamber coordinates by characters,
so fixes their relative logarithmic differentials.
Compare the glued generator with the base change of $\omega$.
Their ratio extends across the omitted set on \emph{every}
$\Spec S_k$: $s$ is regular on the Gorenstein ring $S$, so
$S_k$ is Cohen--Macaulay even for the nonreduced thickenings,
and the omitted set still has codimension at least two.
Indeed if $I$ cuts out the omitted set, every localization
along $V(I)$ has depth at least two. Equivalently $I$
contains a regular sequence of length two (choose successive
elements by avoiding associated primes). For every $r\ge1$
their $r$-th powers give such a sequence in $I^r$, whence
$\operatorname{Ext}^j_{S_k}(S_k/I^r,S_k)=0$ for $j=0,1$.
Taking the direct limit gives $H^0_I(S_k)=H^1_I(S_k)=0$;
the localization sequence gives unique extension of functions.
The ratio is therefore a global function of weight zero.
But the degree-zero part of $S_k$ equals that of $S$, namely $\C$,
since the ideal $(s^{k+1})$ has strictly positive degree.
Reduction to the closed fibre gives the same scalar at every
order. Rescale $\omega$ once to obtain the displayed chamber
volume exactly. On $s\ne0$, weight zero identifies $\omega$
with the pullback of a generator $\eta$ on $Y$.

\emph{The actual residue.}
Choose an endpoint in the interior of a fixed maximal cone,
general simultaneously for the countably many orders and labels.
In the fixed lattice coordinates the chamber restrictions at
this endpoint are compatible under truncation. Equivalently
use the decorated broken-line sums of
\cite[Definition~3.21, Lemma~3.22 and Theorem~4.5]{GSCanonical}:
decreasing $k$ discards the higher-degree contributions.
Each sum is finite at a given order. For $p\ne0$ the final
monomial of every contributing broken line has nonzero lattice
exponent, since its negative is the velocity on the final
nonconstant segment \cite[Definition~3.3]{GHSperiod}.
Consequently the $x$-constant coefficient of
$\widehat\theta_p$ vanishes \emph{to all orders}, not just on
the closed fibre. For $p=0$ the expansion is $1$.

The chamber maps give an inclusion
$S\hookrightarrow\C[x_1^{\pm1},\ldots,x_n^{\pm1}][[s]]$.
Indeed, after the maximal-cone localization above they are
isomorphisms to each order, and the intersection of the powers
of $(s)$ in that localization is zero, since it is a Noetherian
domain and $s$ is not a unit. Invert $s$ and send
$\theta_p$ to $s^{-w_A(p)}$ times the expansion of its lift.
Passing to the fraction field gives $\iota$; no formal series
is evaluated at $s=1$. The preceding volume calculation holds
for termwise differentiation in $x$: on the relative smooth
torus open the dualizing generator is a top differential, and
its expressions modulo $s^{k+1}$ give exactly the coefficients
of the formal differential. This proves the claimed formula for
$\eta$ on inverting $s$. For every $b\in B$ the theta sum is
finite, so the shifts into negative $s$-powers are bounded and
the constant term is read at finite order. This proves
$\mathop{\rm Res}(b\eta)=e(b)$. Finally each Euler derivative
$x_i\partial_{x_i}$ has zero simultaneous constant term on $L$.
Writing a rational $(n-1)$-form in the logarithmic frame gives
$\mathop{\rm Res}(d\gamma)=0$.
\end{proof}

\begin{proposition}[The canonical case]\label{trace:forward}
If $Y$ is canonical, for each nonzero $f\in B$ there is $g\in B$
with $e(fg)=1$.
\end{proposition}

\begin{proof}
Set $T=\operatorname{Sing}Y\cup V(f)$ with its reduced structure.
Take a projective log resolution $\pi:W\to Y$, isomorphic off $T$,
with $E=(\pi^{-1}T)_{\rm red}$ a simple normal crossings divisor.
Since $Y$ is canonical, $\pi^*\eta$ is a regular $n$-form on $W$.
Its class restricts to zero on $E$: in the alternating de Rham
complex of the smooth intersections the pullback is termwise
zero by dimension. This description follows from the
Mayer--Vietoris resolution by completed de Rham complexes
\cite[II, Proposition~4.1 and its proof]{HartPeriod},
using the ordinary de Rham complexes on smooth intersections.

Proper excision gives an exact sequence
\[
 H^n_{\rm dR}(Y)\longrightarrow
 H^n_{\rm dR}(W)\oplus H^n_{\rm dR}(T)
 \longrightarrow H^n_{\rm dR}(E).
\]
Here \cite[II, Theorem~4.4 and following remark]{HartPeriod}
applies: choose the resolution by smooth blowups over $T$ and
perform the same blowups in a smooth ambient affine space
$\A^N$ containing $Y$. Thus $([\pi^*\eta],0)$ lifts to a class
$\alpha$ on $Y$.

We explain why $\alpha$ can be represented on the smooth locus
by a form divisible by $f$. In the affine embedding take a
closed ambient $n$-form on the formal completion along $Y$
representing $\alpha$ \cite[II, \S1]{HartPeriod}. Global
sections compute hypercohomology since the completed terms
are coherent on an affine formal scheme. On completion along
$T$ this form is the differential of a global formal
$(n-1)$-form. For any $m$, approximate the primitive by a
polynomial form modulo $I_{T/\A^N}^{m+1}$ and subtract its
differential from the representative on the completion along
$Y$. Differentiation costs at most one power. Hence, after
tensoring the ambient forms with $\mathcal O_Y$, every
coefficient is in $I(T)^m$. Choose $m$ with $I(T)^m\subset(f)$,
possible since $V(f)\subset T$. If $T$ is empty then $f$ is
already a unit.

Factor $f$ out of these coefficients and restrict the remaining
form to $Y_{\rm reg}$. Its quotient by $\eta$ is regular there,
so extends by normality to $g\in B$. On $Y\setminus T$ we now
have $[fg\eta]=[\eta]$. On a smooth affine dense open this says
that their difference is exact, hence is exact rationally.
Lemma~\ref{trace:period} gives $e(fg)=e(1)=1$.
\end{proof}

\begin{lemma}[Lower weights]\label{trace:lower}
Let $W$ be any smooth projective model of $\C(Y)$ and let
$V=W\setminus H$ for a simple normal crossings divisor $H$.
If a regular $n$-form $\alpha$ on $V$ represents a class in
$W_{2n-1}H^n(V,\C)$, then $\mathop{\rm Res}\alpha=0$.
\end{lemma}

\begin{proof}
All varieties and cohomology groups here are over $\C$;
$L$ is used only to evaluate rational forms.
By \cite[\S3.2, in particular Theorem~3.2.5]{DelignePeriod},
the class lifts to hypercohomology of
$W^{\log}_{n-1}\Omega_W^\bullet(\log H)$, the subcomplex
allowing at most $n-1$ logarithmic factors. This is the
degree-$n$ shift of the logarithmic weight filtration.

Use on $L$ the full iterated valuation, in lexicographic order
starting with $s$, then $x_n,\ldots,x_1$. Its restriction by
$\iota$ has a centre on $W$ by properness. Restrict the lifted
class to an affine neighbourhood of this centre where the
branches of $H$ have local equations. The filtered terms are
quasi-coherent; hence the restriction is represented by a
single $n$-form in $W^{\log}_{n-1}$. On passing to a smooth
affine dense open of $V$ its difference from $\alpha$ is
exact, so it suffices to compute its rational residue.

In the local expression each summand has regular coefficient
and at least one ordinary differential of a regular function.
Values of regular functions at the centre are nonnegative.
Euler differentiation in any $x_i$ does not lower value, and
kills the leading constant when the value is zero. Thus an
ordinary differential of a regular function has entries of
strictly positive value or zero entries in the logarithmic
frame. Logarithmic differentials have entries of nonnegative
value, by dividing each Euler derivative by the original
function. A sum of nonnegative value vectors with one strictly
positive is strictly positive in lexicographic order, even if
some later coordinates are negative. Hence no summand has a
simultaneous constant coefficient. Exact differences are
annihilated by Lemma~\ref{trace:period}.
\end{proof}

\begin{lemma}[The boundary at infinity]\label{trace:infinity}
Put $\overline Y=\operatorname{Proj}S$ with the contact grading
and $H_\infty=(s=0)_{\rm red}$ on $\overline Y$.
This is a normal projective compactification of $Y$, and
\[
 \operatorname{div}_{\overline Y}(\eta)=-H_\infty,\qquad
 (\overline Y,H_\infty)\ \text{is log canonical}.
\]
The boundary has at least two irreducible components.
\end{lemma}

\begin{proof}
Normality follows from that of $S$, and $D_+(s)=Y$.
The reduced central face scheme has one affine $n$-space per
maximal cone. Its Proj has one component per maximal cone,
with at least two by the ridge description.
On $P=\Spec S$ write $P_0=(s=0)$. The form
$\omega\wedge ds/s$ is a weight-zero logarithmic generator
with divisor $-P_0$. The pair $(P,P_0)$ is log canonical:
off $P_0$ this follows from $Y\times\Gm$; along $P_0$ apply
inversion of adjunction \cite[Theorem]{KawakitaPeriod}.
Indeed $P$ is normal Gorenstein, $P_0$ reduced Cartier, and
on its normalization the different is the reduced conductor
by adjunction at the generic ordinary double crossings
(the ambient local ring there need not be regular).
This is a disjoint union of coordinate boundary pairs.

For clarity, descent to the weighted Proj can be checked on
charts. For homogeneous $h$ of degree $a>0$, set $U=(h=1)$
in $P$. The cover of $h\ne0$ adjoining $\lambda^a=h$ is
\'etale and identifies with $U\times\Gm$ by scaling.
The map $U\to D_+(h)$ is the finite $\mu_a$-quotient,
\'etale off $s=0$ since $s$ has weight one. On the cover
the logarithmic generator is, up to sign, the pullback of
$\eta$ wedged with $d\log\lambda$: on $s\ne0$ use
$s=\lambda s|_U$ and wedge the top form on $U$ with
$d\log(s|_U)$. Thus the pullback of $\eta$ to $U$ has
simple poles exactly on the reduced preimage of $H_\infty$
and no other zeros or poles. The codimension-one ramification
formula gives the claimed divisor downstairs. The quotient
is crepant with these reduced boundaries. Log canonicity
descends: for an extension of a divisorial valuation the
upstairs log discrepancy is the downstairs log discrepancy
times its ramification index, by the same formula on the
normalization of a model carrying the divisor.
\end{proof}

\begin{proposition}[The non-klt case]\label{trace:backward}
If $Z\subset Y$ is a log canonical centre, then $I(Z)\subset J$.
\end{proposition}

\begin{proof}
Choose a projective log resolution $W$ of
$(\overline Y,H_\infty)$ carrying a prime $E$ of discrepancy
$-1$ with centre $\overline Z$. Let $H$ be the strict transform
of $H_\infty$ together with all exceptional primes except $E$;
set $V=W\setminus H$. A global logarithmic $n$-form on $(W,H)$
divided by $\eta$ is regular in codimension one on $\overline Y$
by Lemma~\ref{trace:infinity}, hence constant by normality and
properness. But $\eta$ has a pole on $E$, which is not removed.
Thus there is no nonzero such logarithmic form. By
\cite[\S3.2]{DelignePeriod}, $F^nH^n(V,\C)=0$, so that
$\gr^W_{2n}H^n(V,\C)=0$ by strictness and type $(n,n)$;
there are no higher weights.

For $f\in I(Z)$ and $g\in B$, the form $fg\eta$ is regular
on $V$: the pole on $E$ is cancelled by $f$. By
Lemmas~\ref{trace:lower} and~\ref{trace:period} this gives
$e(fg)=0$. This proves the assertion. Since $e(1)=1$, the
proper ideal $J$ lies in a maximal ideal, giving a common point
of all the centres. A non-klt log canonical $Y$ has a proper
log canonical centre, with nonzero defining ideal. This and
Proposition~\ref{trace:forward} finish
Theorem~\ref{trace:criterion}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{trace:isolated}]
If the interior non-klt locus were finite and nonempty,
$\operatorname{Nklt}(\overline Y,H_\infty)$ would be
disconnected. Lemma~\ref{trace:infinity} gives a projective
log canonical pair with log canonical divisor linearly trivial.
By \cite[Theorem~1.1]{FSperiod}, over a point and with zero
moduli part, a crepant dlt model would be plt. Its round-down
contains at least two strict transforms of boundary components
and at least one divisor over an interior non-klt point, since
its image is the non-klt locus. These components are disjoint
by plt. Applying the same connectedness theorem to this model
gives exactly two connected components, a contradiction.
\end{proof}

\begin{proposition}[A positive moment at the least covering degree]
\label{trace:minimal}
Under the hypotheses of Theorem~\ref{trace:criterion}, take $A$
very ample with strictly positive boundary coefficients, and
let $\delta$ be the least $A$-degree of a covering family of
nonconstant rational curves in $M$. There are $d\ge2$ and
indices $i_1,\ldots,i_d$, allowing repetitions, such that
\[
 \sum_{j=1}^d k_{i_j}=\delta,\qquad
 e(\theta_{e_{i_1}}\cdots\theta_{e_{i_d}})>0 .
\]
In particular $Y$ has no zero-dimensional log canonical centre,
even on a positive-dimensional component of its non-klt locus.
\end{proposition}

\begin{proof}
Such families exist by the uniruledness criterion
\cite{MiyaokaMoriTrace}, since a general complete-intersection
curve cut out by $A$ has negative canonical degree
$-D\cdot A^{n-1}$. Work through a general point $x\in X$.
The schemes of parametrized maps of $A$-degree at most $\delta$
are of finite type. Thus no nonconstant map of smaller degree
passes through $x$, and every map of degree $\delta$ through
$x$ is free. Indeed, reparametrize to put the output at
$\infty$. If the nonfree locus dominated by evaluation there,
generic smoothness on a smooth stratum would give surjectivity
of $H^0(\Pj^1,f^*T_M)\to T_{M,x}$ for a nonfree $f$, impossible
by splitting on $\Pj^1$.

Every such nonconstant map meets $D$ in at least two distinct
source points by \cite[Lemma~18.3]{LoopsMirrors}. To recall why
a moving contact causes no exception, put the output and the
hypothetical sole contact at $0,\infty$ by reparametrization
and stratify by the contact orders with every $D_i$. If a stratum
dominates $X$, generic smoothness gives variations spanning
$T_{M,x}$. In a local boundary coordinate the pullback is
$z^m$ times a unit at the fixed contact, so the variations are
divisible by $z^m$. They are therefore global sections of
$f^*T_M(-\log D)$. This bundle has degree zero and is generated
at the output, hence is trivial. The nonzero logarithmic
differential from $T_{\Pj^1}(-\infty)=\mathcal O(1)$ gives a
contradiction.

Choose a degree-$\delta$ covering component. A general map $f$
in it is transverse to $D$ and avoids the multiple intersections:
evaluation on the free Hom locus times $\Pj^1$ is smooth, so
this follows by dimension and generic smoothness. Label all its
boundary preimages, recording $i_j$ at the $j$-th one. Put
$\beta=f_*[\Pj^1]$ and $d=D\cdot\beta$. The preceding paragraph
gives $d\ge2$, and the weighted sum is $\delta$.

We evaluate exactly the point-constrained basic stable-log-map
virtual class with the \emph{stable-map} cotangent line in
\eqref{beta:eq-log-descendant}, for inputs $e_{i_j}$ and zero
output contact. For every competing class $\gamma$ with these
contacts, balancing gives
$D_i\cdot\gamma=\#\{j:i_j=i\}$, hence $A\cdot\gamma=\delta$.
There are only finitely many by Remark~\ref{beta:rmkBbb},
also before numerical pushforward by boundedness of stable maps.
All general choices below are simultaneous.

Over $x$, every stable map in question has a nonconstant
component passing through $x$ (follow the output through any
contracted components). Its degree is already at least $\delta$,
so there is exactly one nonconstant component. Each contracted
tree attached to it carries at least two markings by stability.
It must therefore carry a boundary marking and cannot carry the
output. Every boundary preimage on the main component is a
marking or node by the logarithmic map condition. There are at
least two, in addition to the output, so the main component too
is stable as a marked curve. Thus on the whole output fibre
$\psi_{\rm out}=\operatorname{st}^*\bar\psi_{\rm out}$.
On $\overline{\mathcal M}_{0,d+1}$ one has
$\bar\psi_{\rm out}^{\,d-2}=[c]$ for any general smooth marked
source $c$: the degree is one by the genus-zero string equation
starting with $\overline{\mathcal M}_{0,3}$, and points are
rationally equivalent since this smooth proper space is rational.

Fixing $c$ now eliminates all contracted trees. The $d$
distinct inputs exhaust the degree $D\cdot\gamma=d$, so every
map is transverse with simple prescribed contacts. Such maps
have unique basic logarithmic enhancements, identifying the
open substacks scheme-theoretically
\cite[Lemma~5.2]{JohnstonComparison}. Automorphisms are trivial
since at least three source markings are fixed.
The fibre is proper, and finite: otherwise a complete parameter
curve $B'$ in it would give a nonconstant family
$B'\times\Pj^1\to M$ with fixed output, using the fixed labelled
source. The degree of $A$ on $B'\times\{t\}$ is independent of
$t$ and zero at the output, making the family constant.

Before imposing $(x,c)$, the transverse free locus is smooth
of dimension $n+d-2$: the free Hom space has dimension $n+d$,
choosing the output adds one, ordering the simple roots is
\'etale, and dividing by source automorphisms removes three.
This is the dimension of $X\times\mathcal M_{0,d+1}$.
The locus from the chosen covering component dominates this
target: it is nonempty over general $x$ and its fibres there
over smooth source values are finite as just proved. Generic
smoothness and properness thus give a nonempty finite \'etale
fibre for $\beta$ at general $(x,c)$, and finite \'etale or
empty fibres for all competitors. At each point the relative
deformations with fixed source and output are
$H^0(\Pj^1,f^*T_M(-\log D)(-x_{\rm out}))=0$.
The corresponding $H^1$ vanishes as well by Euler
characteristic zero. Thus the virtual point-and-source count
has multiplicity one at each point. No other virtual stratum
meets these constraints. Theorem~\ref{beta:thm-frobenius}
and augmentation give the asserted strict positivity.

If a point were a log canonical centre, then
Proposition~\ref{trace:backward} and $e(1)=1$ would make $e$
evaluation at that point. It kills every nonunit theta basis
element but not the displayed product, a contradiction.
This does not exclude positive-dimensional centres.
\end{proof}

\subsection{Linking residues and the support of the trace}
\label{trace:links}

In fact one can identify $J$, rather than just bound its support.
Two points are important. A test function may have poles of
arbitrary order at infinity. Also a minimal stratum on a dlt
model need not be generically finite over its image.

\begin{lemma}[Change of residue flag]\label{trace:flag}
Let $W$ be a smooth $m$-fold at a point $p$ with regular
parameters $z_1,\ldots,z_m$. Denote by $R_p$ the ordinary
simultaneous residue there, computed in this order, of a rational
top form with poles only along the coordinate divisors near $p$.
Suppose the function field embeds in an iterated Laurent field
over $\C$, the full lexicographic valuation has centre $p$, and
we differentiate in $m$ distinguished variables $x_i$, holding
any other variables fixed. Let $R_L$ take the simultaneous
constant coefficient, in \emph{all} variables, of the coefficient
of $\bigwedge_i d\log x_i$. Then
\[
 R_L(\alpha)=\det(A)\,R_p(\alpha),\qquad
 A_{ij}=\text{exponent of }x_i\text{ in the leading monomial of }z_j .
\]
In particular the factor is the signed lattice determinant,
not an assumption of unimodularity.
\end{lemma}

\begin{proof}
Every $z_j$ has strictly positive lexicographic value. Substitution
of their expansions in power series at $p$ is well defined.
Indeed, for the outermost variable all orders are nonnegative.
At fixed outer order only a bounded number of factors of positive
outer order can occur; expand the remaining zero-order terms in
the smaller iterated field, where their values are strictly
positive. Induction, or Taylor expansion in the positive
outer-order parts followed by this induction, shows that each
individual coefficient is a finite sum. These substitutions give
the prescribed expansion on the local ring: the parameters
are \'etale coordinates near $p$, and two lifts of this
\'etale chart to the valuation ring with the same parameters
and residue point coincide. In fact their equalizer is open
and contains the closed point of the local spectrum.

Expand $\alpha$ in $\bigwedge_j d\log z_j$ with exponents
bounded below in each coordinate. Every term with nonzero
exponent vector is exact, by integrating in a direction with
nonzero exponent; the resulting Euler derivatives have zero
simultaneous constant coefficient. This termwise computation is
legitimate by the substitution argument, also after a fixed
Laurent shift. For the zero exponent, each logarithmic derivative
has the corresponding leading exponent as constant term and
only strictly positive value terms in the remainder. This gives
$\det(A)$.
\end{proof}

We use standard dlt adjunction and the description of dlt
strata as lc centres
\cite[\S4, in particular Theorem~4.16]{KollarSingTrace}
\cite[\S3]{KollarLinks}.
Here and below a \emph{stratum} means a closed irreducible
stratum. We give details of the smoothness needed along a link;
working just at its two ends would not suffice.

\begin{lemma}[Full linking tori]\label{trace:linking}
Let $(W,E)$ be a $\bQ$-factorial dlt pair with reduced boundary,
and $\alpha$ a rational volume form with
$\operatorname{div}\alpha=-E$. Assume $W$ is proper over a
base $T$, and the fibre over a closed point $t$ is connected.
If $p$ is a zero-dimensional stratum over $t$ and $H$ a stratum
whose image contains $t$, there is a zero-dimensional stratum
$q\in H$ over $t$ such that
\[
 \frac{R_p(h\alpha)}{R_p(\alpha)}
   =\frac{R_q(h\alpha)}{R_q(\alpha)}
\]
for every rational function $h$ having poles only on $E$ in a
neighbourhood of the fibre. The residues are taken in the local
boundary coordinates.
\end{lemma}

\begin{proof}
The morphism is crepant since $K_W+E$ is trivial.
By \cite[Definition~9 and Theorem~10]{KollarLinks}, $p$ is
$\Pj^1$-linked over $t$ to a stratum in $H$. Since $p$ is a
point, all the endpoints are points, and each direct link is
a proper one-dimensional stratum over $t$ birational to a
standard $\Pj^1$-link over a point. It is therefore a smooth
$\Pj^1$; adjunction gives precisely its two endpoints in the
different.

\emph{Smoothness along the whole link.}
For a stratum $V$, write $E_V$ for its different. On the
generic simple normal crossings locus an iterated residue of
$\alpha$ is a rational volume form $\alpha_V$, up to ordering
sign. The adjunction isomorphism for sufficiently divisible
even powers identifies its power with a nowhere vanishing
generator of the corresponding log pluricanonical sheaf.
Consequently
$\operatorname{div}\alpha_V=-E_V$; in particular the different
is integral. It is reduced, and its components are exactly
the codimension-one smaller strata in $V$. They are locally
$\bQ$-Cartier: restriction of a remaining ambient component
to $V$ is the reduced union of the corresponding components
by generic simple crossings, and these are disjoint locally
for a fixed remaining component, by normality of the dlt
intersections. Equivalently, two such branches meeting would
give a smaller lc centre where, at its generic point, the
intersection would have two branches in a simple normal
crossings chart.

At a non-endpoint of the link ascend a flag of strata from
the curve to $W$, one codimension at a time. Suppose $V'$ is
a smooth boundary component of the preceding pair $(V,E_V)$
near the point. The pair $(V,V')$ is plt there, and the
different on $V'$ for \emph{this} pair is zero: in the full
different all codimension-one strata already occur with
coefficient one from the other components by simple crossings
at their generic points. To see that $V'$ is Cartier, work
strictly hensel locally and take the cyclic index cover for
$V'$ of its minimal local index. This normal connected cover
is finite, \'etale in codimension one, and makes the inverse
image of $V'$ Cartier. The pulled-back pair is plt by the
ramification formula for log discrepancies; its reduced
boundary is normal. The connected finite cover of a strictly
henselian local scheme is local, so the boundary upstairs is
a single normal divisor. Adjunction commutes with
this finite pullback: restricting the pulled-back log
pluricanonical generator by residue at the generic point
gives the pullback of its residue, as the map is unramified
there. The zero different downstairs and effectiveness of
the different upstairs thus force zero ramification in
codimension one on the boundary. By purity over the smooth
$V'$ \cite[Tag~0BMB]{Stacks}, the boundary cover is \'etale.
Its degree is the index, since the ambient map is \'etale
at the generic point of $V'$. Connectedness and strict
henselianity force degree one. Here the local index cover
is connected by minimality of the index: a proper power in
the function field of a local equation of the index multiple
would trivialize a smaller multiple.

Smoothness of the Cartier divisor $V'$ gives smoothness of $V$
at the point. The remaining boundary equations restrict to
the transverse equations on $V'$, so they and the equation of
$V'$ form part of a regular system of parameters. This proves
the induction. At the endpoints simple normal crossings hold
by the dlt condition itself.

\emph{Transport.}
Delete small disjoint coordinate discs at the two ends of the
link. Over the remaining compact annulus the common boundary
components have simultaneous small normal circle tubes. More
explicitly, use their defining sections with smooth Hermitian
metrics, and a smooth tubular retraction to the link. The
retraction together with the normal sections in local frames
has invertible differential along the zero section. Taking
sufficiently small fixed positive norms of all sections gives
a bundle of oriented real $(\dim W-1)$-tori over the annulus,
disjoint from $E$. Use product coordinates and constant frame
metrics at the two collars; these choices extend over the
annulus by choosing the tubular data and metrics relative to
the collars. Its oriented boundary consists of the two small
linking tori, with opposite boundary orientations. There are
no further polar components along the annulus. Stokes applied
to the closed holomorphic form $h\alpha$ on the complement
identifies the two integrals up to the ordering sign. Dividing
by $(2\pi\sqrt{-1})^{\dim W}$, they are the full Laurent
residues, even for higher-order poles. The same sign relates
the nonzero residues of $\alpha$. Taking ratios and following
the links proves the assertion.
\end{proof}

\begin{lemma}[Detection over an affine base]\label{trace:detector}
Let $\pi:G\to Z$ be a surjective projective morphism from a
smooth irreducible $g$-fold to an affine variety and let
$\xi$ be a regular $g$-form on $G$. For a linear functional
$\lambda:H^g_{\rm dR}(G)\to\C$ with $\lambda([\xi])\ne0$, the
pairing on $\mathcal O(Z)$
\[
 (a,b)\longmapsto\lambda([\pi^*(ab)\xi])
\]
is nondegenerate.
\end{lemma}

\begin{proof}
Embed $Z$ as a closed subvariety of $T=\A^l$ and also write
$\pi$ for the composite. Let $\mathscr D$ be the ring of
polynomial differential operators on $T$ in coordinates $y_i$,
and use right modules. Put
\[
 M=\Gamma(T,\mathcal H^0\pi_+\omega_G).
\]
Here $\omega_G$ underlies the constant Hodge module on $G$,
with its first filtration step in index $-g$.
We use Saito's projective direct-image theorem
\cite[Th\'eor\`eme~5.3.1]{SaitoTrace} and the decomposition
theorem \cite{BBDTrace}. The map is projective, the source is
smooth and the constant module is polarizable and pure.
Thus the filtered direct image is strict and decomposes by
strict support, with semisimple underlying regular holonomic
module. In particular $M$ is semisimple over $\mathscr D$
by affineness.

Here is the lowest step and its relation to ordinary forms.
The transfer complex computing the right direct image before
$R\pi_*$ has terms
\[
 \Omega_G^j\otimes_\C\C[\partial_1,\ldots,\partial_l]
 \quad\text{in degree }j-g,\qquad
 F_p=\Omega_G^j\otimes_\C\C[\partial]_{\le p+j}.
\]
It is the Spencer complex, with differential $d$ plus the
terms $-d(\pi^* y_i)\wedge(-)\partial_i$; the right $\partial_i$
act by increasing their exponents. In particular $F_{-g}$ has
just $\omega_G$ in degree zero, and $F_{-g-1}=0$. Strictness
therefore identifies $F_{-g}M$ with
$\Gamma(G,\omega_G)$ by the actual inclusion of top forms.
The coherent sheaf $\pi_*\omega_G$ is torsion-free on $Z$,
because $G$ is irreducible and dominates $Z$. In the filtered
strict-support decomposition all summands supported on proper
closed subsets of $Z$ therefore have zero $F_{-g}$.
Consequently $m=[\xi]\in M$ lies in the sum of the
strict-support-$Z$ summands.

For any polynomial $a$ nonzero on $Z$ one now has
$(ma)\mathscr D=m\mathscr D$. Indeed these submodules agree
after localization where $a\ne0$; their quotient is supported
on a proper subset of $Z$, whereas every nonzero simple
constituent of $m\mathscr D$ has support $Z$.
Setting all the formal $\partial_i$ equal to zero gives a
map of complexes of vector spaces from the transfer complex
to $\Omega_G^\bullet[g]$. On hypercohomology in degree zero
this gives a linear map $M\to H^g_{\rm dR}(G)$, using
affineness of $T$. It kills every $M\partial_i$ and sends
$mh$ to $[\pi^*h\,\xi]$ for every polynomial $h$: right
multiplication on the order-zero term is ordinary pullback.
If the asserted pairing killed $a$ against every polynomial,
the composite with $\lambda$ would vanish on
$(ma)\mathscr D$, by putting all derivatives to the right.
This contradicts its nonzero value on $m$. Polynomial
restrictions give all functions on $Z$.
\end{proof}

\begin{proposition}[The trace radical as an lc centre]
\label{trace:source}
If $Y$ is not klt, it has a unique minimal log canonical
centre $Z$ and $J=I(Z)$.
\end{proposition}

\begin{proof}
The common-point assertion of Theorem~\ref{trace:criterion},
finiteness and the intersection property of lc centres
\cite[Theorem~9.1]{FujinoTrace} give uniqueness. Take a
projective $\bQ$-factorial crepant dlt modification
$(W,E)\to(\overline Y,H_\infty)$ extracting only divisors of
discrepancy $-1$ \cite[Theorem~10.4]{FujinoTrace}. Thus
$\operatorname{div}_W\eta=-E$, and every $h\in B$ has poles
on $W$ only along $E$.

The chamber valuation of Lemma~\ref{trace:period} has centre
a zero-dimensional stratum $p$ on $W$. Indeed resolve the dlt
pair by a log resolution with all exceptional discrepancies
strictly greater than $-1$, isomorphic over the simple normal
crossings locus. Properness gives a centre on this resolution;
it is a closed point since the full valuation has residue field
$\C$. The pulled
back form has simple poles only on the strict transforms of
the floor, by integrality. At a centre on fewer than $n$ such
branches its simultaneous residue would be zero by the local
logarithmic differential calculation in
Lemma~\ref{trace:lower}. But $\mathop{\rm Res}\eta=1$.
Thus there are $n$ branches; their intersection is a point
off the exceptional divisors and maps to the simple normal
crossings stratum asserted (equivalently, intersections of
the $n$ corresponding floor components are dlt strata).
Lemma~\ref{trace:flag} now gives, for every $h\in B$,
\[
                 e(h)=R_p(h\eta)/R_p(\eta).
\]
The same nonzero determinant occurs in numerator and denominator.

Choose a stratum $H$ mapping onto $\overline Z$, minimal among
such strata. It exists since centres downstairs are images
of strata on the dlt model. Over $Y$, $H$ contains no smaller
stratum: its image would be a centre contained in $Z$.
By the integral adjunction in the proof of
Lemma~\ref{trace:linking}, the iterated residue $\xi_H$ of
$\eta$ on $H$ has divisor minus the reduced different.
Thus $H$ over $Y$ is klt with trivial Cartier canonical
divisor, hence canonical. Take a projective resolution of $H$
isomorphic on the simple normal crossings locus of the induced
pair. Its open part $G$ over $Z$ is smooth and projective over
$Z$; the pullback $\xi$ of $\xi_H$ is a regular top form on
$G$ by canonicity.

Apply Lemma~\ref{trace:linking} over a point to obtain
$q\in H$. At $q$ take first the residues along the components
cutting out $H$. Each meets the open part over $Y$, so $h$
has no pole along any of them. These are simple residues,
giving $(h|_Z)\xi_H$ with the function pulled back to $H$.
The remaining residue gives a functional $\lambda$ on
$H^{\dim G}_{\rm dR}(G)$: restrict to the function field and
take the iterated Laurent residue in the remaining coordinates
at $q$. It kills exact rational forms by Euler differentiation.
In particular $\lambda([\xi])\ne0$, and the full linking-torus
identity gives
\[
 e(h)=
 \frac{\lambda([\pi^*(h|_Z)\xi])}{\lambda([\xi])}
 \qquad(h\in B),\qquad \pi:G\to Z.
\]
By Lemma~\ref{trace:detector} the induced pairing on $Z$ is
nondegenerate. This proves $J=I(Z)$ without any assumption on
the dimension of the generic fibre of $G\to Z$.
\end{proof}

\subsection{The transverse trace}
\label{trace:transverse}

We compare two consequences of a hypothetical interior log
canonical centre. On a maximal face of its degeneration, taking
constant terms in the transverse variables would be multiplicative
to every prescribed finite order. A collision on the corresponding
boundary stratum contradicts this.

\begin{theorem}\label{trace:all}
Under the absolute hypotheses, the trace has zero radical.
In particular Theorem~\ref{beta:thm-coefficient-comparison} applies
without a further hypothesis on the two-input pairing.
\end{theorem}

We give the proof for $n\ge2$; in dimension one the pair is
$\Pj^1$ with two marked points, and the assertion is the
Laurent polynomial calculation. In dimension zero it is immediate.
As before work on the refinement with connected nonempty
intersections and with $A$ very ample. Suppose $Y$ is not klt,
and let $Z$ be as in Proposition~\ref{trace:source}. Write
$d=\dim Z$, so $1\le d<n$ by Proposition~\ref{trace:minimal}.
Retain the notation $P=\Spec S$, $P_0=(s=0)$, and set
\[
             C=\overline{Z\times\Gm}\ \subset P
\]
using the identification over $s\ne0$.

\begin{lemma}\label{trace:initial}
$C$ is an lc centre of $(P,P_0)$, and $C\cap P_0$ is
scheme-theoretically a reduced union of $d$-dimensional
coordinate strata of the face scheme. The same filtered
quotient is obtained by using the loop multiplication:
\[
  \mathcal O(C)=\bigoplus_{m\ge0}F_m(B/J)s^m .
\]
Here the filtration is the image of the span of the theta
vectors of weight at most $m$ on either side.
\end{lemma}

\begin{proof}
The equivariant closure is an lc centre by taking the closure
of a divisor computing the discrepancy over the open product.
Its algebra is the image of $S$ in $(B/J)[s,s^{-1}]$, by
Proposition~\ref{trace:source}. Theorem~\ref{beta:thm-classwise-comparison}
identifies the multiplications modulo the common trace radical
in the same theta basis; in particular this identification
preserves the indicated image filtrations exactly.

The intersection is nonempty by contraction to the vertex and
is pure of dimension $d$ by the principal ideal theorem. As a
set it is a union of lc centres, and $C\cup P_0$ is seminormal
by \cite[Theorem~9.1]{FujinoTrace}. This also proves that the
scheme intersection is reduced. In fact if its coordinate
ring contained a nonzero square-zero element, lift it to $a$
on $C$. The pair $(a,0)$ lies in the total quotient ring of
the union because no components are shared. Its square and
cube agree on the scheme intersection, so they are functions
on the union. Seminormality would make $(a,0)$ itself such
a function, a contradiction.

To check the coordinate assertion let $V$ be one of these
centres in a component $P_0^\sigma$ of $P_0$. On a crepant
dlt modification of $(P,P_0)$ take a stratum mapping to $V$,
minimal among the strata whose image contains its generic
point. The strict transform of $P_0^\sigma$ also has image
containing that point. By \cite[Theorem~10]{KollarLinks} there
is a linked stratum inside this strict transform with image
$V$: the morphism is proper birational to a normal base,
with connected fibres, and relatively log Calabi--Yau.
Adjunction to the strict transform is crepant over
$P_0^\sigma$ with its conductor boundary, by the residue
formula at the generic point and Cartier adjunction as in
Lemma~\ref{trace:infinity}. Thus $V$ is an lc centre of
$\A^n$ with its coordinate boundary, i.e.\ a coordinate
stratum.
\end{proof}

Choose a maximal face $\tau$ of this union and a maximal cone
$\sigma$ of the ambient cone complex containing it.
We also use $\tau$ for its set of $d$ rays. Denote the
$d$-dimensional torus of the face by $O_\tau$.
For any fixed $L\ge1$ use the chamber charts over $C_L$ from
Lemma~\ref{trace:period}. Choose a lattice vector $r$ in the
relative interior of $\tau$ general for this finite polyhedral
subdivision: a neighbourhood of its direction in $\tau$ lies
in one relative $d$-cell. Take a chamber of $\sigma$ whose
closure contains this neighbourhood. Write $x_1,\ldots,x_d$
for its coordinates in the directions of $\tau$, and
$z_1,\ldots,z_c$, $c=n-d$, for the remaining ones. In these
coordinates write $\operatorname{CT}_z$ for the coefficient
of the zero vector of transverse exponents only.

\begin{lemma}[Finite-order tangential coordinates]
\label{trace:tangent}
There are rational functions $a_1,\ldots,a_d$ regular and
invertible near $O_\tau$ on $P$ whose expansions in the chosen
chamber are $x_1,\ldots,x_d$ modulo $s^{L+1}$. On $O_\tau$
they are its ordinary torus coordinates. For any fixed finite
set of integral offsets and positive integers $l$, let
$p=lNr+v$ be a label with $v$ one of the offsets, written in
the boundary lattice. Then for all sufficiently large $N$,
\begin{equation}\label{trace:high}
 \operatorname{CT}_z\widehat\theta_p=
 \begin{cases}
  x^p,&p\in\tau,\\
  0,&p\notin\tau
 \end{cases}
 \quad\bmod s^{L+1}.
\end{equation}
\end{lemma}

\begin{proof}
Localize at the lift of the all-ones monomial of $\tau$.
On the reduced central fibre this open consists of orbits
of faces containing $\tau$, since the monomial is nonzero
exactly when every ray coordinate in $\tau$ is nonzero.
The nilpotent thickening does not change this underlying open.
In particular its orbits of codimension zero and one are
exactly the tori of \emph{all} maximal cones and ridges
containing $\tau$. For each such cone or ridge the subdivision
restricted to $\tau$ is the same. A small neighbourhood of $r$
in that cone or ridge meets only chambers or slabs whose
closures contain the chosen relative cell. Choose one of
these for each of the charts. Near the direction of
$r$ every wall contains the tangent space to $\tau$ in its
linear span. Thus its crossing fixes each of the $x_i$.
Within any one maximal cone the chambers incident to this
cell can be joined through such walls: take a short general
path in the cone near $r$, avoiding the codimension-two pieces.
For each chosen slab, both adjacent chamber closures contain
this same cell. The slab transition \cite[(5.2)]{GSCanonical}
fixes the sublattice generated by $\tau$, with no factor of
the slab function or a curve monomial, since both transverse
powers are zero. Thus transport from each chosen chamber to
each required adjacent slab fixes $x_i$. Distinct ridge
charts can meet only on maximal tori, on which the resulting
coordinates agree by this same chamber comparison.
Consequently $x_i$ and their inverses glue on the complement
of codimension at least two in the localized $L$-th thickening. By the same depth-two argument as in
Lemma~\ref{trace:period} they extend to that entire localization.
Lift the resulting elements to the localization of $S$;
after shrinking around $O_\tau$ they are units.

For \eqref{trace:high} retain the full boundary grading
\cite[Construction~3.16]{GSCanonical} before the substitution
of $s$-powers. A term of curve class $\beta$ with transverse
exponent zero has lattice exponent
\[
       m=p-(D_i\cdot\beta)_i,\qquad A\cdot\beta\le L,
\]
where chamber exponents are extended by zeros outside $\sigma$.
The subtracted vectors belong to a fixed finite set. Thus $m$
is supported on $\tau$ and, for $N$ sufficiently large, lies
in its relative interior in the chosen neighbourhood of the
direction of $r$. In particular $m$ lies in the closure of
the chosen chamber. If the endpoint is an interior point $u$,
the backward final segment $u+t m$, $t\ge0$, remains in this
chamber forever by convexity. It cannot reach a preceding wall
or slab. The only possible broken line is the original straight
one, of coefficient one, exponent $p=m$ and class zero.
Conversely this line exists when $p\in\tau$. Finiteness of
the offsets and of the truncated curve classes gives one
bound on $N$. The choice of $r$ is required only at this
single finite order.
\end{proof}

\begin{lemma}[Transverse evaluation]\label{trace:evaluation}
For general $y\in(\C^\times)^d$ let $o\in O_\tau$ be the point
with $a(o)=y$. The slice $C_y=C\cap\{a=y\}$ is smooth of
dimension one at $o$ with parameter $s$. For every $b\in S$,
\begin{equation}\label{trace:evaluation-eq}
 b|_{\widehat{(C_y,o)}}=
        (\operatorname{CT}_z b)(y,s)\pmod {s^{L+1}},
\end{equation}
where the right side is computed in the chamber of
Lemma~\ref{trace:tangent}. In particular this transverse
coefficient is multiplicative modulo $s^{L+1}$.
\end{lemma}

\begin{proof}
Use the open where $a$ is defined and invertible. Let $P_y$
denote the slice $a=y$, and $P_{0,y}$ its central divisor.
We may take $y$ general so $P_y$ is normal of dimension $c+1$
near $o$, $(P_y,P_{0,y})$ is lc, and the component of $C_y$
through $o$ is an lc centre there. Here are details of this
generic restriction. The map to the torus is dominant already
on $O_\tau$. Normality follows from geometric normality of
the generic fibre in characteristic zero and spreading out,
after generic flatness. Restrict a log resolution including
a divisor of discrepancy $-1$ over $C$. Generic smoothness
on its finitely many strata gives a resolution with the same
discrepancies by adjunction, discarding strata not dominating
the torus. The restricted divisor over $C$ still maps onto the general
slice of $C$ by properness, and its components are divisors
of the restricted resolution by generic smoothness. Thus the
component through $o$ is dominated by a discrepancy $-1$
divisor.
The slice of $C$ has dimension one there, and its intersection
with $s=0$ at $o$ is a reduced point by Lemma~\ref{trace:initial}:
the other maximal faces miss this torus. Its local maximal
ideal is therefore generated by $s$. This proves the claimed
regularity and identifies the completed local ring with $\C[[s]]$.

Choose the ordering so the volume
$\omega\wedge ds/s$ is written with $\bigwedge_i d\log a_i$
first. Its relative quotient restricted to $P_y$ is a rational
volume $\alpha_y$ of divisor $-P_{0,y}$ by adjunction.
Complete the chamber maps to all orders at a common general
endpoint as in Lemma~\ref{trace:period}, retaining the chosen
chart through order $L$. Solve $a_i=y_i$ formally there:
\[
 x_i=y_i+O(s^{L+1})\quad\text{in}\quad
      \C[z_1^{\pm1},\ldots,z_c^{\pm1}][[s]] .
\]
This follows recursively from the identity Jacobian at
$s=0$. Relative differentiation in this substitution gives
\[
 \alpha_y=(1+O(s^{L+1}))\,d\log z_1\wedge\cdots
                            \wedge d\log z_c\wedge ds/s
\]
by Lemma~\ref{trace:period} and the tangential logarithmic
Jacobian. If necessary adjust the common sign. No Jacobian
or tangential correction enters the prescribed range.

The function field of the component through $o$ now embeds
in $\C((z_1))\cdots((z_c))((s))$. Indeed each local denominator
at $o$ has reduction on the selected maximal component
regular and nonzero at $z=0$, so is invertible in this field
with $s$-order zero. The full valuation has centre $o$.
The images of $s$ and the $c$ theta lifts of the transverse
rays are algebraically independent by their reductions
$z_j$ for the latter modulo $s$. Since the local domain has
dimension $c+1$, this proves injectivity.

For a local function $b$ at $o$ let $R_m(b)$ be the simultaneous
residue of $s^{-m}b\alpha_y$ in this iterated field, with all
$c+1$ variables differentiated. Then $R_0(1)=1$.
On a projective crepant $\bQ$-factorial dlt modification of
the normal slice near $o$, the valuation therefore has centre
a zero-dimensional stratum $p$ exactly as in the proof of
Proposition~\ref{trace:source}. Properness over the local base
suffices to lift the centre. The pullback of $\alpha_y$ has
divisor minus the reduced dlt boundary and every component
of the divisor of $s$ belongs to that boundary.
Lemma~\ref{trace:flag} computes $R_m(b)$ at $p$ with the
same determinant factor for every $m$ and $b$.

Choose a stratum $H$ mapping onto the germ of $C_y$.
The fibre over $o$ is connected by normality and proper
birationality. Lemma~\ref{trace:linking} therefore transports
the normalized residues to a zero-dimensional stratum in $H$.
For $b$ vanishing on $C_y$ the transported residue is zero:
every divisor cutting out $H$ is horizontal for $s$, since
$H$ dominates $C_y$. Take simple residues along these
divisors first. The factor $s^{-m}$ has no pole in these
directions, while $b$ restricts to zero on $H$. This proves
$R_m(b)=0$ for the ideal of $C_y$, including for $m>0$.
All the functions in this calculation are regular near the
fibre apart from the specified vertical poles; one may shrink
the base for each local denominator.

For $0\le m\le L$, $R_m$ also vanishes on $(s^{m+1})$
in the local ring by the formal substitution. Thus it factors
through $\mathcal O_{C_y,o}/(s^{m+1})$. On polynomials in $s$
it extracts the $m$-th coefficient, by the volume formula
above. For a global $b$ it extracts exactly the same coefficient
of $(\operatorname{CT}_z b)(y,s)$, proving
\eqref{trace:evaluation-eq}.
\end{proof}

\begin{lemma}[A collision along a stratum]\label{trace:stratum}
Let $V=D_\tau$ be the closed stratum of the original
compactification corresponding to the face $\tau$, and
$\Delta$ its reduced boundary from the remaining $D_i$.
There are a curve class $\beta$ on $M$ of degree $L=A\cdot\beta>0$
and a list $j_1,\ldots,j_k$ outside $\tau$, $k\ge2$,
independent of $r$ and $N$, with the following property.
For every integral $r$ in the relative interior of $\tau$
and all sufficiently large $N$ put
\[
  p_a=Nr+e_{j_a},\qquad
  b_i=kNr_i-D_i\cdot\beta\ (i\in\tau),\qquad
  b_i=0\ (i\notin\tau).
\]
The product of the $k$ \emph{loop} theta classes
$\vartheta_{p_a}$ contains $\vartheta_b$ with positive
coefficient. Its loss of contact weight is $L$. Every
coefficient is nonnegative, and every output $q$ of loss
at most $L$ has the form $kNr+v$ for $v$ in a finite set
independent of $N$ and $r$.
\end{lemma}

\begin{proof}
\emph{The curve.}
By adjunction $K_V+\Delta\sim0$. As $\tau$ lies in a maximal
cone and has dimension $d<n$, $\Delta$ is nonempty. Use a
covering family of rational curves of least degree with respect
to $A|_V$. The argument in Proposition~\ref{trace:minimal}
through the finite-fibre calculation applies on $V$: it uses
only that $\Delta$ is nonempty to give negative canonical
degree on a general complete-intersection curve, and that
$A|_V$ is very ample to measure the degrees. In particular
one does not need $\Delta$ to support an ample divisor.
Here one can work just with the chosen curve class throughout;
there is no summation over other classes requiring the equality
of an ample degree with a weighted contact sum. For clarity,
the closure of this one family with all boundary roots marked
in the proper ordinary stable-map space has one nonconstant
component over a general output by minimality. It is not
contained in the boundary. All its boundary points are
markings or attachment points: the equality of the pullback
boundary with the sum of the marked sections holds in the
family away from the nodes and contracted components, by
specialization of the divisor of the boundary section on
the nonconstant component. The exclusion of one-contact maps
and the stability argument of Proposition~\ref{trace:minimal}
therefore again exclude ghosts over a smooth fixed source.
The same dimension and proper-fibre argument shows that
the output and source map is dominant and generically
\'etale.

Consequently, for fixed general distinct $c_1,\ldots,c_k\in\C$
and a geometric general $y\in V\setminus\Delta$, there is
a map $f:\Pj^1\to V$ taking $\infty$ to $y$ with all its
boundary preimages simple at the $c_a$ on the prescribed
components $D_{j_a}$. Its logarithmic tangent pullback is
trivial: fixing source and output gives no infinitesimal
deformations, so $H^0(f^*T_V(-\log\Delta)(-\infty))=0$,
and the degree is zero. Set $\beta=f_*[\Pj^1]$ in $M$.
The exact sequence
\[
 0\longrightarrow\mathcal O_V^{\,d}
 \longrightarrow T_M(-\log D)|_V
 \longrightarrow T_V(-\log\Delta)\longrightarrow0
\]
is the logarithmic normal sequence; the kernel has the
canonical normal Euler generators. Pullback to $\Pj^1$
splits by $H^1(\mathcal O_{\Pj^1})=0$.
In particular $f^*T_M(-\log D)$ is trivial.

\emph{The simultaneous collision computes the product.}
We give the argument in arbitrary arity, rather than invoking a
framed operation only stated for at most three inputs. For a
finite nonempty set $I$ with pole bounds $P_i$ write
$\mathcal E_I$ for the compact-support companion on the
configuration base $\C^I$ of
\cite[Definition~9.1 and Corollary~9.2]{LoopsMirrors}.
In what follows take ordinary derived sections; the shriek
direct image in the loop variables has already been taken.
By \cite[Definition~9.3 and Lemmas~9.4--9.5]{LoopsMirrors},
for a partition $I=\coprod_{j\in J} I_j$,
\[
 \Delta^*\mathcal E_I\simeq\mathcal E_J,\qquad
 \mathcal E_I|_{U}\simeq
       \left.\boxtimes_{j\in J}\mathcal E_{I_j}\right|_{U}.
\]
The diagonal repeats a coordinate on each block and adds
its bounds; $U$ is the open of separation \emph{between}
blocks. These identifications commute with each other and
with simultaneous affine changes of coordinate. In particular
the total-diagonal stalk is $B_{\sum_iP_i}^\vee$; the separated
stalk is $\bigotimes_i B_{P_i}^\vee$, in coordinates translated
to the markings with multiplier one.

For a round open disc $V$ of centre $a$ the map
\[
  R\Gamma(V^I,\mathcal E_I)\longrightarrow
                   (\mathcal E_I)_{a^I}
\]
is an equivalence. Indeed for any $0<b<1$ pull back along
$(t,w)\mapsto a+t(w-a)$ on $[b,1]\times V^I$. By affine
equivariance the pullback is equivalent to that by projection
to $V^I$. Restriction of its sections to either end is an
equivalence: projection is proper with contractible interval
fibres, so the unit is an equivalence by proper base change.
Pullback along the homotopy is thus an equivalence on
sections since its composition with evaluation at $1$ is
the identity. At $b$ this identifies restriction to the
smaller polydisc as an equivalence, using the homeomorphism
onto that polydisc. Taking the filtered colimit as $b$ tends
to zero computes the stalk, proving the claim. The same proof
applies on $\prod_j V_j^{I_j}$ for an exterior product, by
dilating each block about its own centre. The exterior-product
map on sections there is an equivalence since, after evaluation
at these centres, it is the stalkwise tensor identification.

Define $R_I(c)$ by inverting evaluation at $a^I$ and evaluating
at distinct $c_i\in V$. It is independent of $c$ in the
derived category by connectedness of the ordered configuration
space and the above trivialization on it. It is the
one-parameter restriction from the total collision along
$t\mapsto(a+t(c_i-a))_i$, $0\le t\le1$. Indeed the pullback
of sections to this interval commutes with both evaluations;
on the interval, evaluation at zero is again an equivalence
by the same dilation proof. On $(0,1]$ the complex is constant,
so restriction to $1$ is precisely the positive-collar arrow
given by the unit of restriction to $(0,1]$.

To compare with successive restrictions, take disjoint discs
$V_j\subset V$ of centres $b_j$ and points
$c^{(j)}=(c_i)_{i\in I_j}$ in them. Restrict first from
$V^I$ to $\prod_j V_j^{I_j}$. Evaluation there at the block
centres agrees with evaluation at $(b_j)_j$ after pulling
back by $\Delta:V^J\to V^I$. The latter pullback on sections
is an equivalence, by evaluation at the common centre and
$\Delta^*\mathcal E_I=\mathcal E_J$. Separation and the
exterior-product calculation identify subsequent evaluation
at $c$ with the tensor product of the evaluations within
blocks. Transitivity of restriction gives the equality
\[
          R_I(c)=
       \left(\bigotimes_{j\in J} R_{I_j}(c^{(j)})\right) R_J(b)
\]
with the summed pole bounds on $J$. Singletons give the
identity. For $|J|=2$ the dual of $R_J(b)$ is fusion by
\cite[Lemma~11.2]{LoopsMirrors}, taking the centre and one
other point on its positive real radius. Induction on
$|I|$ with two blocks proves the assertion. This argument
takes place before passage to the pole colimit.

Thus \eqref{normal:eq-residue}--\eqref{normal:eq-wedge}
apply to the product with the marked slice $z=uc_a$ in
arbitrary arity: in the one-parameter specialization the
separated input has the required dimension by additivity of
the relative indices, and the same normalization of the
horizontal fundamental cycle gives positive orders with their
residue degrees at the generic point of each output.
It suffices to realize a wedge through a geometric generic
point of the output.

\emph{The wedge.}
Take $N$ so $b_i>0$ on $\tau$, and a geometric generic arc
of contact $b$ with centre $y$ on the compactification, over an
algebraically closed field $K$. Its centre is general in
$V\setminus\Delta$, so use the map just obtained over $K$.
Blow up the origin of $\Spec K[[u,z]]$ with exceptional line
$E$; write $O,H_a$ for the strict transforms of $u=0$ and
$z=uc_a$. Glue the given arc on $O$ and $f$ on $E$ at
$\infty$. Prescribe
\[
              L_i=b_iE+\sum_a(p_a)_iH_a .
\]
For $i\in\tau$ both sections vanish on $E$ and
$\deg_E L_i=-b_i+\sum_a(p_a)_i=D_i\cdot\beta$; on $O$ the
divisors agree, and the isomorphism on $E$ can be scaled at
the node. For $i\notin\tau$ agreement follows from the simple
marked contacts and the unit on $O$. These are isomorphisms
of the pulled-back line bundles with sections on $O\cup E$.
As in Proposition~\ref{normal:prop-fusion}, lift them over
successive powers of $u$ using the smooth map
$M\to[\A^1/\Gm]^{\#\{D_i\}}$. The obstruction group is zero:
on $E$ the logarithmic tangent pullback is trivial, $O$ is
affine and evaluation of sections on $E$ surjects at the node.
Grothendieck existence and full faithfulness
\cite[Tag~088C]{Stacks} algebraize the projective target map
and the prescribed divisors. The same pole check as in
\eqref{normal:eq-wedge} uses the product of all the marked
factors: the horizontal poles are cleared and the total bound
on $E$ exceeds the output weight by $A\cdot\beta$.
Monic division by $\prod_a(z-uc_a)$ gives the marked-source
completion. This is the required wedge.

Finally one can also expand the product by a binary tree.
Every coefficient is nonnegative by
\eqref{normal:eq-residue}. At each binary vertex the balance
\eqref{normal:eq-subtree-balance} writes input minus output
vector as $(D_i\cdot\gamma)_i$ for an effective cycle, with
loss $A\cdot\gamma$. Summing gives the same assertion for the
whole tree. Hence for loss $\le L$ the offset is one of
$\sum_a e_{j_a}-(D_i\cdot\gamma)_i$ with $A\cdot\gamma\le L$,
a fixed finite list.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{trace:all}]
Choose $L$ and the extra rays by Lemma~\ref{trace:stratum}
first. At this order fix $r$ and the tangential coordinates
as in Lemma~\ref{trace:tangent}. Choose $N$ with
$kNr_i>D_i\cdot\beta$ on $\tau$ and large enough that for
every listed input or bounded-loss output $p=lNr+v$
($l=1$ or $k$) and every $\gamma\in Q$ with $A\cdot\gamma\le L$,
the vector
\[
 r+\frac{v-(D_i\cdot\gamma)_i}{lN},
 \quad\text{if supported on }\tau,
\]
is in the chosen relative cell near $r$. This is a finite
set of inequalities. Choose a general complex $y$ as in
Lemma~\ref{trace:evaluation}.

On the completed slice of $C$ each input $\widehat\theta_{p_a}$
vanishes modulo $s^{L+1}$ by \eqref{trace:high}. But by
Lemma~\ref{trace:initial} their product there can equally be
computed as
\[
        \sum_q n_q s^{\lambda_q}\widehat\theta_q,\qquad
 \lambda_q=\sum_a w_A(p_a)-w_A(q),
\]
where $n_q$ are the loop coefficients. Terms of loss $>L$
do not contribute. Each other term restricts modulo $s^{L+1}$
to $n_qs^{\lambda_q}y^q$ for $q\in\tau$, or to zero otherwise,
by \eqref{trace:high} and \eqref{trace:evaluation-eq}.
The coefficient of $s^L$ is therefore a Laurent polynomial
with nonnegative coefficients containing the term $n_by^b$
with $n_b>0$. It is nonzero for general $y$. This contradicts
the vanishing of the product. Thus $Y$ is klt, and
Theorem~\ref{trace:criterion} proves the assertion.
\end{proof}

\subsection{The product with curve-class coefficients}

Retain the free module, coefficient functional, and forms of
Definition~\ref{beta:def-refined-traces}.
Its specialization has the canonical vector-space identification
\begin{equation}\label{beta:eq-module-specialization}
 \mathcal R^{\mathrm{loop}}_{M,D,Q}
      \otimes_{R_Q,\operatorname{aug}}\bQ
       \xrightarrow{\sim}R_X,
 \qquad \Theta_p\otimes1\longmapsto\vartheta_p.
\end{equation}
By Theorem~\ref{beta:thm-classwise-comparison}, their reductions under
this identification are $T_k(a_1,\ldots,a_k)
=\epsilon(a_1\cdots a_k)$ for $k=2,3$.

\begin{lemma}[Nondegeneracy over {$\bQ[Q]$}]
\label{beta:lem-polynomial-nondegeneracy}
Suppose $I_\epsilon=0$.
Then
\[
 \mathcal R^{\mathrm{loop}}_{M,D,Q}
   \longrightarrow
   \Hom_{R_Q}(\mathcal R^{\mathrm{loop}}_{M,D,Q},R_Q),
 \qquad a\longmapsto\widetilde T_2(a,-)
\]
is injective.
\end{lemma}

\begin{proof}
Since $Q\subset\Lambda$ and $\Lambda$ is a free abelian group,
$R_Q\subset\bQ[\Lambda]$ is a domain.
Let $a=\sum_{i=1}^m a_i\Theta_{p_i}$, with distinct $p_i$ and
$a_i\in R_Q$, satisfy $\widetilde T_2(a,b)=0$ for every $b$.
Injectivity of the augmented pairing implies that the
functionals
\[
 T_2(\vartheta_{p_i},-):R_X\longrightarrow\bQ,
 \qquad 1\le i\le m,
\]
are linearly independent. Consequently there are labels
$r_1,\ldots,r_m$ such that
\[
 \det\bigl(T_2(\vartheta_{p_i},\vartheta_{r_j})\bigr)_{i,j=1}^m
      \ne0.
\]
Indeed, the columns of this matrix, with $r$ ranging over the
basis labels, span $\bQ^m$; otherwise a nonzero linear combination
of the displayed functionals would vanish on the whole theta
basis. Set
\[
 H_{ij}:=\widetilde T_2(\Theta_{p_i},\Theta_{r_j})\in R_Q.
\]
The specialization identity
$\operatorname{aug}(H_{ij})
=T_2(\vartheta_{p_i},\vartheta_{r_j})$
gives $\operatorname{aug}(\det H)\ne0$, hence $\det H\ne0$ in
$R_Q$. The equations $\sum_i a_iH_{ij}=0$ and the adjugate identity
imply $(\det H)a_i=0$ for every $i$. As $R_Q$ is a domain,
all $a_i$ vanish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{beta:thm-coefficient-comparison}]
The trace assertion follows from Theorem~\ref{trace:all}.
For $n\ge2$ Theorem~\ref{trace:criterion} gives canonicity
on the Gross--Siebert side after refinement. Part~(iii)
below identifies that fibre with the loop mirror, since
refinement does not change the latter or its trace. In
dimensions zero and one the mirror is smooth.
The basis map $\Phi_Q$ in
\eqref{beta:eq-polynomial-comparison} is an $R_Q$-module
isomorphism. Let $\epsilon_{\mathrm{GS}}$ denote the
$\vartheta_0^{\mathrm{GS}}$-coefficient map on
$R^{\mathrm{GS}}_{M,D}$. Theorem~\ref{beta:thm-classwise-comparison},
including the unit conventions, states that
\begin{equation}\label{beta:eq-trace-intertwining}
 \widetilde T_k(a_1,\ldots,a_k)
 =\epsilon_{\mathrm{GS}}\bigl(
       \Phi_Q(a_1)\cdots\Phi_Q(a_k)\bigr),
 \qquad k=2,3.
\end{equation}

\emph{Existence and uniqueness.}
Define
\[
 m_Q(a,b):=\Phi_Q^{-1}\bigl(\Phi_Q(a)\Phi_Q(b)\bigr).
\]
Theorem~\ref{beta:thm-gs-polynomial} ensures that the right-hand side
belongs to the direct sum
$\mathcal R^{\mathrm{loop}}_{M,D,Q}$; no completion of $R_Q$ or
of this module is involved. Equation
\eqref{beta:eq-trace-intertwining} gives
\[
 \widetilde T_2(m_Q(a,b),c)
  =\epsilon_{\mathrm{GS}}(
          \Phi_Q(a)\Phi_Q(b)\Phi_Q(c))
  =\widetilde T_3(a,b,c).
\]
If $m'_Q$ also satisfies
\eqref{beta:eq-reconstruction-identity}, then
\[
 \widetilde T_2(m_Q(a,b)-m'_Q(a,b),c)=0
 \quad\text{for every }c.
\]
Lemma~\ref{beta:lem-polynomial-nondegeneracy} implies
$m_Q(a,b)=m'_Q(a,b)$.
Associativity, commutativity, and the unit follow from the
corresponding properties of the Gross--Siebert algebra.
The identity
$\epsilon_{\mathrm{GS}}\Phi_Q=\widetilde\epsilon$
and \eqref{beta:eq-trace-intertwining} prove the asserted trace
formulas and part~(ii).

\emph{Specialization.}
The quotient comparison of Theorem~\ref{beta:thm-classwise-comparison}
and $I_\epsilon=0$ identify the augmented product with loop fusion.
The underlying $R_Q$-module is free by definition.

\emph{Higher traces.}
Apply $\epsilon_{\mathrm{GS}}$ to the image under $\Phi_Q$ of
$\Theta_{p_1}\cdots\Theta_{p_d}$ and use the coefficientwise
Frobenius identity of Theorem~\ref{beta:thm-frobenius}.
This yields \eqref{beta:eq-higher-refined-traces}.
Balancing gives
\[
 L_\beta(p_1,\ldots,p_d)\ne0
 \quad\Longrightarrow\quad
 A\cdot\beta=\sum_{j=1}^d w_A(p_j).
\]
The slice of $Q$ of this degree is finite, which proves the
last finiteness assertion.
\end{proof}

\begin{corollary}\label{pv:cor-torus-reconstruction}
Suppose $X$ contains an open algebraic torus and the intersection
map $b:\beta\mapsto(D_i\cdot\beta)_i$ is injective on
$Q^{\rm gp}$. Then Theorem~\ref{beta:thm-coefficient-comparison}
applies.
\end{corollary}
\begin{proof}
By \cite[Theorem~1.2(1)]{KeelYu} and
\cite[Corollary~1.2]{JohnstonComparison} the Gross--Siebert
two-input trace is nondegenerate over the numerical effective
monoid ring. For any finite list of distinct input labels $p_i$,
the corresponding rows are independent over its fraction field
by clearing denominators. Some square minor on columns $r_j$
is therefore nonzero, and it remains nonzero in $R_Q$.
Every monomial $q^\gamma$ in its determinant has
$b(\gamma)=\sum_i v(p_i)+\sum_j v(r_j)$ by boundary balancing,
where $v(p)$ denotes the contact vector and $v(0)=0$.
Injectivity of $b$ makes this determinant a nonzero scalar times
one monomial. It stays nonzero under augmentation.
Theorem~\ref{beta:thm-classwise-comparison} identifies the
augmented matrix with the loop trace matrix. This proves
$I_\epsilon=0$.
\end{proof}

\begin{remark}\label{beta:rem-scope-reconstruction}
The coefficient-valued forms are defined by collision branches.
The Gross--Siebert product supplies a solution of
\eqref{beta:eq-reconstruction-identity} under the absolute hypotheses.
The condition $I_\epsilon=0$ gives both uniqueness over $R_Q$
and recovery of loop fusion at augmentation.
\end{remark}

\begin{corollary}[Contact weight and curve degree]
\label{beta:cor-weight-grading}
The assignments
\[
 \deg(q^\beta)=A\cdot\beta,\qquad
 \deg(\Theta_p)=w_A(p)
\]
make $\mathcal R^{\mathrm{loop}}_{M,D,Q}$ a nonnegatively graded
$\bQ$-algebra. Specialization at $q^\beta=1$ identifies its
induced increasing filtration with the contact-weight
filtration on $LH^0_\Omega(X)$.
\end{corollary}

\begin{proof}
The balancing identity for a nonzero coefficient is
\[
 N_{p,q}^{r,\beta}\ne0
 \quad\Longrightarrow\quad
 A\cdot\beta+w_A(r)=w_A(p)+w_A(q).
\]
Every term of $\Theta_p\Theta_q$ therefore has the sum of the
input degrees. Under augmentation, the span of monomials
$q^\beta\Theta_p$ of degree at most $P$ maps precisely to
the span of $\vartheta_p$ with $w_A(p)\le P$: one inclusion
uses $A\cdot\beta\ge0$, and the other uses $\beta=0$.
The latter span is $F_PLH^0_\Omega(X)$ by
\cite[Theorem~1.6]{LoopsMirrors}.
\end{proof}

\begin{corollary}[Normality of the absolute coefficient family]
\label{normal:cor-coefficient-family}
Under the hypotheses of Theorem~\ref{beta:thm-coefficient-comparison},
put $B=\C[Q]$ and
$S=\mathcal R^{\mathrm{loop}}_{M,D,Q}\otimes_{\bQ}\C$.
Then $S$ is a finitely generated normal domain.
Every geometric fibre of $\Spec S\to\Spec B$ is reduced and connected.
Over a Zariski open neighbourhood of the augmentation point the
fibres are geometrically normal and geometrically integral.
Write $b:Q^{\rm gp}\to\Z^r$ for
$\beta\mapsto(D_i\cdot\beta)_i$. Over any coefficient-torus character
trivial on $\ker b$, the geometric fibre is isomorphic to the
geometric augmentation fibre. In particular this holds over the
entire coefficient torus if $b$ is injective.
\end{corollary}

\begin{proof}
Filter $S$ by the $B$-spans of the $\Theta_p$ with $w_A(p)\le d$.
Write $H=\gr_F(R_X\otimes_{\bQ}\C)$ for the contact face algebra.
In the product of two basis elements, weight balance and positivity
of $A$ on $Q\setminus\{0\}$ imply that only $\beta=0$ contributes
to the highest possible weight. Augmentation therefore identifies
these leading coefficients with those of $H$. It follows that
\[
                  \gr_F S=B\otimes_\C H.
\]
The filtered basis gives the same identity after every base change.
The face algebra $H$ is finitely generated and embeds in the product
of the polynomial rings of its maximal cones
\cite[Section~16]{LoopsMirrors}. It remains reduced after every field
extension. Thus every geometric fibre of $S$ is reduced. An idempotent
of positive filtration degree would have a nonzero leading symbol with
square zero. Since the degree-zero filtered piece of a geometric fibre
is its ground field, every such fibre is connected.

Let $\mathscr S=\bigoplus_{d\ge0}t^d F_dS$. Lifting homogeneous
generators of $H$ and inducting on weight gives finite generation of
$\mathscr S$ over $B$, with $t$ as an additional generator.
The Rees theta basis makes $\mathscr S$ free over $B$ and identifies
its fibres with the Rees algebras of the corresponding filtered
fibres of $S$. Thus $\operatorname{Proj}\mathscr S\to\Spec B$ is
projective and flat. Indeed, a Veronese subalgebra gives projectivity,
and each affine chart is the degree-zero direct summand of a flat
homogeneous localization. At the augmentation the affine fibre is
the normal domain $R_X\otimes_{\bQ}\C$. Its Rees algebra is normal
by Lemma~\ref{normal:lem-rees}, so its Proj is normal.
By openness of geometric normality for proper flat morphisms of
finite presentation \cite[Theorem~12.2.4(iv)]{EGAIV3}, the
projective fibres are geometrically normal on a neighbourhood of the
augmentation. Restriction to $D_+(t)=\Spec S$ gives geometric
normality there for the affine fibres. Their geometric connectedness
then gives geometric integrality.

The saturation of $Q$ makes $B$ a normal domain. Write
$K=\operatorname{Frac}(B)$. Freeness embeds $S$ in the normal
domain $S_K$, the generic fibre. An element $x$ of
$\operatorname{Frac}(S)$ integral over $S$ therefore belongs to
$S_K$. For each height-one prime $\mathfrak p$ of $B$, take a
uniformizer $\pi$ of $B_{\mathfrak p}$ and the least $m\ge0$ such
that $y=\pi^m x$ belongs to $S\otimes_B B_{\mathfrak p}$.
If $m>0$, multiplying a monic equation of degree $e$ for $x$ by
$\pi^{me}$ gives $\bar y^e=0$ in the reduced fibre over $\mathfrak p$.
This contradicts minimality of $m$. Each theta coefficient of $x$
thus belongs to every $B_{\mathfrak p}$ of height one, hence to $B$.
This proves $x\in S$.

Over an algebraically closed field extension $k/\C$, a character
$\chi:Q^{\rm gp}\to k^\times$ trivial on $\ker b$ has the form
$\lambda\circ b$ for some character $\lambda:\Z^r\to k^\times$,
since $k^\times$ is divisible. Write $v(p)$ for the contact vector
of $p$, with $v(0)=0$. Boundary balancing gives
$b(\beta)=v(p)+v(q)-v(r)$ in every nonzero product coefficient.
Thus $\Theta_p\mapsto\lambda(v(p))\vartheta_p$ identifies the
$\chi$-fibre with the augmentation fibre over $k$.
\end{proof}

\begin{remark}[Dependence on the compactification]
The construction retains the numerical class in $M$ and thus
depends on the compactifying pair and the monoid $Q$.
For this fixed pair, changing the ample divisor used to bound the
finite sums does not change the traces or the reconstructed
unfiltered $R_Q$-algebra. Enlarging $Q$ inside the same curve
lattice replaces $R_Q$ by the larger monoid ring and gives the
corresponding scalar extension. Boundary modifications used in
the proof preserve the traces after $q^{\beta'}\mapsto
q^{\pi_*\beta'}$; this is the fixed-class formula, not a claim
that the two numerical curve lattices are identical.
\end{remark}

\section{Further comparisons for the absolute mirror}
\label{sec:absolute-consequences}

We apply the absolute product comparison to the marked surface mirror, describe the numerical coefficient family, and compare with non-Archimedean disk counts.

\subsection{The surface Loop--Floer comparison}\label{surf:subsec-proof}

\begin{proof}[Proof of Theorem~\ref{surf:thm-loop-floer}]
\emph{The trace on the identity fibre.}
On the specialized Gross--Siebert algebra $S$, let
$\epsilon_S$ extract the coefficient of $\vartheta^{\rm GS}_0$.
The anticanonical divisor $D$ is connected since it supports an
ample divisor, and it has a node by maximal boundary. Thus $(M,D)$
is a positive Looijenga pair, with boundary a cycle of smooth rational
curves. After corner blowups it admits a
toric model \cite[Proposition~2.3]{LaiZhou}. In particular $X$
contains an open torus. Over the torus of numerical curve classes,
\cite[Corollary~1.2]{JohnstonComparison} and
\cite[Proposition~7.2]{LaiZhou} identify the Gross--Siebert
theta algebra with the Gross--Hacking--Keel surface mirror algebra,
preserving the theta basis. Augmentation is evaluation at the
identity $e$ of this torus, so $Y_e=\Spec S$ is the identity
fibre of the surface mirror family, as in \cite[\S20.1]{LoopsMirrors}.
By \cite[Definition~1.2 and Theorem~1.8]{LaiZhou}, its compactification
$(\overline Y_e,B_e)$ is smooth along its anticanonical boundary cycle
and has at worst Du Val singularities in the interior.

We identify $\epsilon_S$ on this particular fibre. Fix an oriented
node of the marked boundary in the compactified family of
\cite[Theorem~1.8]{LaiZhou}, choosing an ordering of its two branches.
Locally on the parameter torus near $e$,
choose a relative logarithmic volume form $\omega$, normalized to have
iterated residue $1$ at the node. The relative dualizing line
bundle twisted by the boundary is trivial on each proper fibre, so
cohomology and base change gives a local generator, which one can
divide by its nowhere vanishing iterated residue. In relative analytic
coordinates $a,b$ defining the ordered branches, write
$\omega=h\,d\log a\wedge d\log b$, with $h|_{a=b=0}=1$.
For each relative theta function $\vartheta_p$, the normalized integral
$(2\pi i)^{-2}\int_\gamma\vartheta_p\omega$ over a small oriented
linking torus $\gamma$ is the constant term in
$a,b$ of $\vartheta_p h$. To see that it varies holomorphically, choose
$N$ so large that the product $(ab)^N\vartheta_p h$ is holomorphic. The integral
is its coefficient of $a^Nb^N$. On general fibres this
integral equals $\delta_{p0}$ by \cite[Lemma~6.1 and Theorem~6.5,
$r=0$]{MandelTrace}. The same equality therefore holds at $e$ for
each $p$.

Let $\pi:Z\to Y_e$ be the minimal resolution. It is crepant and
$\Gamma(Z,\mathcal O_Z)=S$ by normality. The resolved compactification
is a Looijenga pair and, after corner blowups, has a toric model.
Its dense torus $T$ gives an injection
$S\hookrightarrow\C[x^{\pm1},y^{\pm1}]$, with common fraction field.
In oriented toric coordinates the volume form pulls back to
$d\log x\wedge d\log y$, since the toric form has the same divisor on
the resolved compactification and the residue fixes the scalar.
The linking torus and a product of coordinate circles in $T$ represent
the same oriented homology class in $Z$ by \cite[Lemma~6.1]{MandelTrace}.
The preceding integral calculation thus gives, for every $f\in S$,
\[
           \epsilon_S(f)=\operatorname{CT}_{x,y}(f|_T).
\]

Choose finite algebra generators of $S$, including $1$. Let $\Delta$
be the convex hull of their Laurent supports. If $0$ were outside the
interior of $\Delta$, there would be a nonzero primitive integral
covector $v$ nonnegative on all those supports. The associated
monomial valuation would be nonnegative on $S$ and hence centred on
$Y_e$. Its order on $d\log x\wedge d\log y$ is $-1$, as is seen on
a toric model with ray $v$. This contradicts canonicity of $Y_e$, since the generator
$\omega_e$ of its dualizing sheaf has nonnegative order at every
divisorial valuation centred on $Y_e$. Thus $0$ is
interior to $\Delta$. A general linear combination $W$ of the generators
has Newton polytope $\Delta$. Given $0\ne f\in S$, choose $m$ large
enough that $0$ is interior to
$\operatorname{Newt}(fW^m)=\operatorname{Newt}(f)+m\Delta$.
The constant-term theorem \cite[\S3, Theorems~4 and~5]{DuistermaatKallen}
gives $k\ge1$ with $\epsilon_S((fW^m)^k)\ne0$.
Taking $g=f^{k-1}W^{mk}$ proves that $(f,g)\mapsto\epsilon_S(fg)$
has zero radical. By Theorem~\ref{beta:thm-classwise-comparison}
the augmented theta-basis identification carries this pairing to
the loop pairing. Its radical over $\bQ$ also vanishes, as can be
tested against the rational theta basis. Theorem~\ref{beta:thm-coefficient-comparison}
now identifies $R$ with $S$ and $\check X$ with $Y_e$.

\emph{The resolved mirror and its wrapped equivalence.}
The compactified identity fibre has the deformation type of $(M,D)$
by \cite[Theorem~1.8]{LaiZhou}. Its period is computed on the minimal
resolution by \cite[Definition~2.16 and Proposition~6.21]{LaiZhou}.
On the lattice orthogonal to the boundary it is the
image of the base point under a homomorphism of tori and hence is trivial
at the identity. By Torelli \cite[Theorem~2.10]{HackingKeating}, the
resolved pair is the distinguished smooth pair, with interior $Z$.
Corner blowups used to choose a toric model preserve this interior and
pull back the orthogonal lattice and its period
\cite[\S20.1]{LoopsMirrors}.

For the logarithmic grading fixed by $\Omega$, the Weinstein completion
of $X$ is the corresponding almost toric model
\cite[\S1.1.2 and Theorem~1.12, Case~1]{Varolgunes}.
With the surface marking fixed, Hacking--Keating's wrapped equivalence identifies the perfect envelope
of its wrapped Fukaya category $\mathcal W$ with $\operatorname{Perf}(Z)$. Their proof identifies the enhanced directed categories and
localizes on both sides before passing to derived categories
\cite[Theorem~4.7 and \S4.5, proof of Theorem~4.9]{HackingKeating}. See also
\cite[Theorem~1.10]{Varolgunes}. The smoothness of $Z$ identifies its
perfect complexes with its bounded coherent derived category.
The Weinstein cocores satisfy the open--closed nondegeneracy criterion
\cite[Remark~1.3 and Corollary~1.4]{CDRGG}. Ganatra's closed--open
isomorphism \cite[Theorem~1.1]{Ganatra} and derived Morita invariance
\cite[\S\S3.8, 5.4]{KellerDG} therefore give unshifted isomorphisms of
unital graded algebras
\[
 SH^*_\Omega(X;\C)\simeq HH^*(\mathcal W)\simeq
 HH^*(\operatorname{Perf}(Z)).
\]
In degree zero this identifies $SH^0_\Omega(X;\C)$ with
$\Gamma(Z,\mathcal O_Z)=R$.

\emph{Hochschild cohomology of the resolution.}
Write $HH^k=HH^k(\operatorname{Perf}(Z))$. By the multiplicative
Hochschild--Kostant--Rosenberg theorem \cite[Corollary~1.5]{CalaqueVdB},
$HH^\bullet$ identifies with $\bigoplus_{p,q}H^q(Z,\bigwedge^pT_Z)$
in degree $p+q$, with exterior and cup product. The Todd correction
is trivial here. Indeed, crepancy gives $\omega_Z\simeq\mathcal O_Z$
and $c_1(T_Z)=0$. Since $\pi$ is proper with fibres of dimension at
most one, formal functions and vanishing on the infinitesimal fibres
give $R^q\pi_*\mathcal F=0$ for $q\ge2$ and coherent $\mathcal F$.
Thus $H^2(Z,\Omega_Z^2)=0$ by affineness of $\check X$.
Rationality of Du Val singularities gives $R^1\pi_*\mathcal O_Z=0$.
Consequently
\[
 \begin{aligned}
 HH^0 &=R, & HH^1 &=\Gamma(Z,T_Z),\\
 HH^2 &=\Gamma(Z,\textstyle\bigwedge^2 T_Z)\oplus H^1(Z,T_Z),
   & HH^k &=0\quad(k\notin\{0,1,2\}).
 \end{aligned}
\]
The klt extension theorem \cite[Theorem~1.4]{GKKP} identifies
$\pi_*\Omega^1_Z$ with the reflexive one-forms on $\check X$.
Contraction with the crepant volume therefore identifies
$\Gamma(Z,T_Z)=\Gamma(U,T_U)=\operatorname{Der}_{\C}(R)$.
The inverse volume identifies $\Gamma(Z,\bigwedge^2 T_Z)$ with $R$.

It remains to compute $R^1\pi_*T_Z\simeq R^1\pi_*\Omega^1_Z$.
This coherent sheaf is supported at the singular points. For such a point
$y$, write $E_1,\ldots,E_{r_y}$ for the components of the reduced
exceptional fibre $E_y$. On analytification the holomorphic de Rham
complex resolves $\C_{Z^{\rm an}}$, so there is a spectral sequence of sheaves of complex vector
spaces
\[
 E_1^{p,q}=R^q\pi^{\rm an}_*\Omega^p_{Z^{\rm an}}
       \ \Longrightarrow\ R^{p+q}\pi^{\rm an}_*\C_{Z^{\rm an}}.
\]
Proper coherent comparison carries the above direct-image vanishings
to analytifications. It follows that $E_1^{1,1}=E_\infty^{1,1}$ since the adjacent
terms in the $q=1$ row vanish, and no higher differential can enter
or leave it. By proper base change for the constant sheaf,
the degree-two abutment at $y$ is $H^2(E_y,\C)\simeq\C^{r_y}$,
since $E_y$ is an ADE tree of projective lines. Hence the stalk of
$R^1\pi^{\rm an}_*\Omega^1_{Z^{\rm an}}$ has complex dimension at most $r_y$.
Restriction to the components gives a morphism from this stalk to
$\bigoplus_j H^1(E_j,\Omega^1_{E_j})\cong\C^{r_y}$. The classes
$c_1(\mathcal O_Z(E_i))$ map to the rows $(E_i\cdot E_j)_j$ in the degree
bases. The ADE intersection matrix is nonsingular, so restriction is an
isomorphism. It is linear over $\mathcal O_{\check X^{\rm an},y}$, which
acts on the target through the residue field. By coherent comparison
(the sheaves have finite support) and affineness, we obtain as $R$-modules
\[
 H^1(Z,T_Z)\simeq\bigoplus_{y\in\check X_{\rm sing}}
                      (R/\mathfrak m_y)^{r_y}.
\]

\emph{Comparison with loop cohomology.}
On every smooth principal open of $\check X$, restriction projects the
Hochschild description to ordinary polyvectors and preserves products.
The double dual kills the finite-length summand, and the
remaining modules are reflexive. Theorem~\ref{pv:thm}(i) identifies
the double dual of $L^k$ with the same sections over $U$, compatibly with
products.

All degree shifts on the first page of the contact spectral
sequence \cite[Theorem~1.2]{LoopsMirrors} vanish here. Its arc
term is the cohomology of the smooth affine surface $X$. A nonzero
contact term is the cohomology of a punctured normal line bundle over
a boundary component minus its two nodes, or of a two-torus over a
node. Each component minus its nodes is $\C^*$, whose algebraic line
bundles are trivial. A smooth affine complex surface has the homotopy
type of a real CW complex of dimension at most two. Every first-page
term therefore vanishes outside degrees zero through two, as does $L^\bullet$. The kernel and cokernel of $L^1\to\operatorname{Der}_{\C}(R)$ and the torsion of $L^2$
have finite length by Theorem~\ref{pv:thm}(ii), since the singular points are isolated.
When $\check X$ is smooth, $Z=U=\check X$ is affine, so both graded
algebras identify with its global polyvectors. This recovers the
full comparison of \cite[Theorem~1.10]{LoopsMirrors}.
\end{proof}

\subsection{Curve classes as winding numbers}
\label{trace:torus}

There is an ordinary loop space on which the unspecialized
coefficients can be read one at a time. Choose line bundles
$L_1,\ldots,L_a$ on $M$ whose numerical classes form a basis
of $N^1(M)_\bQ$, and put
\[
 \ell:\Lambda\hookrightarrow\Z^a,\qquad
 \ell(\beta)=(c_1(L_i)\cdot\beta)_i,\qquad
 V=L_1^\times|_X\times_X\cdots\times_X L_a^\times|_X .
\]
Here $L_i^\times$ is the complement of the zero section.
The map $\ell$ is injective with finite cokernel by numerical
duality. Use local fibre coordinates $w_i$ on $V$ and the volume
$\Omega_V=\Omega\wedge\bigwedge_i d\log w_i$, where pullback
from $X$ is understood. Changes of frame add base differentials
and so do not change this form.

\begin{theorem}[Winding and individual structure constants]
\label{trace:torus-theorem}
Write $Z^u=\prod_i Z_i^{u_i}$ for $u\in\Z^a$. There is an
isomorphism of $\bQ$-algebras
\begin{equation}\label{trace:torus-iso}
 \begin{split}
 R^{\mathrm{GS}}_{M,D}
  \otimes_{R_Q,\ q^\beta\mapsto Z^{-\ell(\beta)}}
        \bQ[\Z^a]&\xrightarrow{\ \sim\ } LH^0_{\Omega_V}(V;\bQ),\\
 Z^u\vartheta_p^{\mathrm{GS}}&\longmapsto\vartheta_{(p,u)} .
 \end{split}
\end{equation}
The arc trace on the right extracts $Z^0\vartheta_0^{\mathrm{GS}}$
on the left. In particular
\begin{equation}\label{trace:torus-product}
 \vartheta_{(p,u)}\vartheta_{(q,v)}
  =\sum_{b,\beta} N_{p,q}^{b,\beta}
                \vartheta_{(b,u+v-\ell(\beta))}.
\end{equation}
Every $N_{p,q}^{b,\beta}$ is a nonnegative integer. The entire
space of the Gross--Siebert family over the coefficient torus
$\Spec\C[\Lambda]$ has at worst canonical singularities.
\end{theorem}

\begin{proof}
\emph{The labels.}
Compactify $V$ by the fibre product $\pi:\widetilde M\to M$
of the projective completions of the $L_i$. Its boundary is
the union of $\pi^{-1}D$ and the zero and infinity sections
$S_i^0,S_i^\infty$ pulled back from the factors. It is SNC,
and $\Omega_V$ has precisely this polar divisor, with simple
poles and no zeros. There are zero-dimensional strata over any
zero-dimensional stratum of $D$. The divisor
$\sum_i(S_i^0+S_i^\infty)$ is relatively ample; adding a
sufficiently large multiple of $\pi^*A$ gives an ample divisor
positive on every boundary component. In particular $V$ is
affine. Its labels are exactly $(p,u)$ with $p\in\Lambda_D$,
$u\in\Z^a$: $u_i$ records the order of the fibre coordinate,
positive at zero and negative at infinity. For given signs and
support the strata are products of punctured line bundles over
the corresponding base strata, so no additional component
labels occur. A winding here uses the extension of $L_i$ over
$M$ and a frame near the centre of the base arc. It is not
an additive grading on $V$.

\emph{Two and three inputs.}
Choose $k=2,3$ and labels $(p_j,u_j)$.
For the moment suppose no whole input is $(0,0)$.
Take a general pointed smooth source
$(\Pj^1;c_1,\ldots,c_k,c_*)$ and a general output
$\tilde x=(x,\xi_1,\ldots,\xi_a)$ in $V$. By
Theorems~\ref{beta:thm-classwise-comparison}
and~\ref{beta:thm-generic-log-maps} on $\widetilde M$, the
arc coefficient of the product is the number of fixed-source
maps through this output with the specified contacts and no
others. This is a count after making the inputs divisorial and
summing over the permitted classes. Equivalently one counts
ordinary maps to $\widetilde M$ with exactly those contact
vectors and stratum labels: on a smooth source a map away from
the boundary off the markings lifts uniquely to the proper
subdivision, and the valuation at each marking has a unique
lift into the relative interior of its specified ray. Indeed,
in the subdivided toric chart the orders of the new coordinates
are the pairings of their characters with the original contact
vector. The order along the ray is its integral multiplicity;
all other local coordinates defining the boundary are units.
Blowing down reverses this construction. The curve class on
$M$ is the pushforward of the class of this same map through
the modification and $\pi$.

A projected map $f:\Pj^1\to M$ of class $\beta$ must have
contacts $p_j$ and output $x$. To lift it, for each $i$ we
need a meromorphic section of $f^*L_i$ with divisor
$\sum_j u_{j,i}[c_j]$ and value $\xi_i$ at $c_*$. Such a
section exists exactly when
\[
                         \sum_j u_j=\ell(\beta),
\]
and is then unique: on $\Pj^1$ degree determines the line
bundle, and a section with prescribed divisor is unique up to
a nonzero constant. The section gives a regular map to the
projective completion even at a pole. This handles simultaneous
base and fibre contacts of either sign and explains the minus
sign in \eqref{trace:torus-iso}.

When at least two $p_j$ are nonzero, forgetting the
zero-contact markings and projecting the output preserve
genericity. The omitted markings impose no conditions, since
the inverse image of $D$ already consists of the specified
nonzero contacts. Theorem~\ref{beta:thm-generic-log-maps} on
$M$ therefore gives exactly the sum of the corresponding
$L_\beta$ with $\ell(\beta)=\sum_j u_j$, omitting the zero
labels. With just one nonzero $p_j$ there is no such curve
through a general point by the one-contact argument in
Proposition~\ref{trace:minimal}. With no nonzero $p_j$,
affineness of $X$ forces the constant map, and it contributes
once precisely for $\sum_j u_j=0$. These are exactly the
unit conventions. If one input is $(0,0)$ remove it on both
sides, using the individual arc coefficients for one remaining
input.

\emph{The product.}
Transport the algebra on the left of \eqref{trace:torus-iso}
by the displayed basis map to the vector space on the right.
Its two- and three-input arc coefficients are precisely the
counts just computed, by
Theorem~\ref{beta:thm-coefficient-comparison}: extracting $Z^0$
selects exactly the stated sum of winding vectors. The actual
two-input loop pairing on $V$ is nondegenerate by
Theorem~\ref{trace:all}. Pair the difference of the two proposed
products of any two elements with every third element, using
this common pairing. The equality of the three-input forms
makes all those pairings zero. This proves the isomorphism.
Since $\ell$ is injective, for fixed $p,q,b$ distinct $\beta$
give distinct output labels in \eqref{trace:torus-product}.
Each coefficient is thus an individual loop multiplicity
\eqref{normal:eq-residue}.

Finally the homomorphism
$\C[\Lambda]\to\C[\Z^a]$, $q^\beta\mapsto Z^{-\ell(\beta)}$,
gives a finite \'etale surjection of tori. After this base
change the total family over the coefficient torus is the
affine loop mirror of $V$ by \eqref{trace:torus-iso}.
Canonicity follows by Theorem~\ref{trace:all} and
Theorem~\ref{trace:criterion} applied to $V$, and \'etale
descent (equivalently, pull a resolution back along the cover
and compare discrepancies). This is a statement about the
total space, not each individual fibre.
\end{proof}

\subsection{Specializing the curve classes}
\label{trace:characters}

Let $\chi:\Lambda\to\C^\times$ be a character. Denote the
Gross--Siebert fibre at $q^\beta=\chi(\beta)$ by $Y_\chi$,
its theta coefficient at zero by $e_\chi$, and the radical of
the resulting pairing by $J_\chi$. Canonicity of the total
space does not by itself settle canonicity of these fibres.

\begin{theorem}[A sufficient condition for canonical fibres]
\label{trace:positive}
Every $Y_\chi$ is integral, normal, Gorenstein and log canonical,
and $J_\chi=0$ if and only if $Y_\chi$ is canonical. There
exists a nonzero polynomial
$P\in\Z_{\ge0}[Q]$ such that
\[
           P(\chi)\ne0 \quad\Longrightarrow\quad
           Y_\chi\text{ is canonical and } J_\chi=0 .
\]
In particular this holds for every positive real character,
and more generally whenever $\chi$ is positive real on the
kernel of the boundary-intersection map. The exceptional
hypersurface is only an upper bound for the non-klt locus.
\end{theorem}

\begin{proof}
First, boundary-stratum refinement commutes with the product
after pushforward of curve classes. Indeed, before any
specialization, retain only the monomials of effective classes
in the product on the refinement. They suffice by the
definition using maps. Push their classes forward to $M$,
obtaining a product over $R_Q$. Its two- and three-input
traces agree with those on $M$ by
Theorem~\ref{beta:thm-classwise-comparison} and
Proposition~\ref{beta:prop-class-preservation}.
Uniqueness in Theorem~\ref{beta:thm-coefficient-comparison}
identifies the products. This argument makes no assertion
that a chosen auxiliary cone on the refinement maps into the
original auxiliary cone.

We can therefore work with connected intersections, replacing
$\chi$ by its composition with pushforward. The changes to
Lemma~\ref{trace:period} are as follows. Use
\[
                  q^\beta\longmapsto
                        \chi(\beta)s^{A\cdot\beta}.
\]
The balancing identity again gives the Rees algebra of the
specialized product. This substitution to every finite order
is made on the same chart maps. It scales each decorated term
by a nonzero constant, without changing its degree or its
exponent. At a ridge the right hand side of
\eqref{trace:node} becomes
$\chi([C_\rho])s^d f_{\rho,\chi}$, with $f_{\rho,\chi}\equiv1$
modulo $s$. Thus the central fibre, the Fitting-ideal argument,
and the logarithmic Jacobians are unchanged. The action giving
weight zero to the glued volume is still equivariant, and no
broken line acquires a new constant monomial. Consequently the
same proof gives normality, the stated singularity properties,
and the residue formula for $e_\chi$. The remainder of
Theorem~\ref{trace:criterion}, applied only to the specialized
Gross--Siebert algebra over $\C$, proves the equivalence with
$J_\chi=0$ and the inclusion $I(Z)\subset J_\chi$ for every
lc centre $Z$. In dimension one the two boundary points of
$\Pj^1$ detect numerical classes, and a rescaling of the
theta generators identifies every torus fibre with the
Laurent polynomial case. Dimension zero is immediate.

Suppose $n\ge2$. For the empty face let $P_\varnothing$
be the coefficient of $\vartheta_0^{\mathrm{GS}}$ in the
coefficient-valued product from
Proposition~\ref{trace:minimal}. For each nonempty face
$\tau$ of dimension less than $n$, choose a maximal cone
containing it and take one list of inputs $p_a$ and output
$b$ as in Lemma~\ref{trace:stratum}, with $L,r,N$ chosen as
in the proof of Theorem~\ref{trace:all}. Make these choices
before specializing: use the subdivision and bounded list
of curve classes to order $L$ in the unspecialized diagram
on this fixed refinement. Indeed, each wall there carries a
finite truncated sum of decorated monomials, and specialization
only multiplies their coefficients and collects like terms.
No wall of new support can occur. We may keep the full
subdivision with the identity map at any wall that disappears.
Thus the same $r,N$ work for every $\chi$. Let $P_\tau$ be
the coefficient of $\vartheta_b^{\mathrm{GS}}$ in
$\prod_a\vartheta_{p_a}^{\mathrm{GS}}$. All these polynomials
have nonnegative integer coefficients by
Theorem~\ref{trace:torus-theorem}, and each is nonzero at
augmentation by the chosen witness and
Theorem~\ref{beta:thm-coefficient-comparison}. Take for $P$
their product, pushing forward the curve monomials to $M$.
This is a nonzero polynomial of the asserted kind. Within any
factor all classes have the same intersections with the boundary
components by balancing, also after pushforward by the projection
formula. Their character values thus have the same phase when
$\chi$ is positive on the specified kernel.

If $Y_\chi$ is not klt, take any lc centre $Z$. If $Z$ is
a point then $I(Z)\subset J_\chi$ and $e_\chi(1)=1$ make
$e_\chi$ evaluation at that point. Each nonzero label has
zero evaluation, so $P_\varnothing(\chi)=0$. Otherwise take
the closure of $Z\times\Gm$ in the specialized Rees family.
The geometric part of Lemma~\ref{trace:initial} gives a
maximal limiting face $\tau$ of dimension $\dim Z$.
Lemmas~\ref{trace:tangent} and~\ref{trace:evaluation} apply
unchanged: the extra scalar in each ridge equation is
independent of the tangential variables, and the degree bounds, wall tangencies
and straight-line terms are the same. In the slice calculation
use the specialized Gross--Siebert product itself, not the
loop product. Its outputs of loss at most $L$ have the same
uniform offset bound by balancing. Their transverse constant
terms therefore yield at $s^L$ a Laurent polynomial in $y$
which vanishes for general $y$ because each input vanishes
to the prescribed order. The coefficient of $y^b$ is exactly
$P_\tau(\chi)$: different labels on that face have different
exponents. Thus $P(\chi)=0$ in every non-klt case. Since the
fibres are Gorenstein, this proves the assertion.
\end{proof}

\subsection{The total space over the toric base}
\label{trace:toric}

Let $T=\Spec\C[Q]$, with open torus $T^\circ=\Spec\C[\Lambda]$,
and let
\[
 f:\mathcal Z=\Spec(R^{\mathrm{GS}}_{M,D}\otimes_\bQ\C)
                \longrightarrow T,\qquad
 B=(\mathcal Z\setminus f^{-1}(T^\circ))_{\rm red}.
\]

\begin{theorem}\label{trace:total}
The morphism $f$ is flat Gorenstein, with semi-log-canonical
closed fibres. The pair $(\mathcal Z,B)$ is log canonical and
$K_{\mathcal Z}+B$ is Cartier. The total space $\mathcal Z$
is of klt type, hence has rational singularities. It is klt
if and only if $T$ is $\bQ$-Gorenstein, and canonical if and
only if $T$ is canonical.
\end{theorem}

\begin{proof}
\emph{The fibres.}
Finite type and flatness follow from the filtered generators
and free theta basis in the proof of
Corollary~\ref{normal:cor-coefficient-family}. To treat any
closed point, including one where some monomials vanish,
pass to a connected-intersection refinement and push the
effective monomials forward as in the proof of
Theorem~\ref{trace:positive}. Filter the resulting fibre by a
positive ample boundary weight on the refinement. By balancing
only curve class zero on the refinement contributes at top
weight. The associated graded is its face algebra, independently
of the point: these top terms can equally be computed at
augmentation. Thus \cite[Theorem~16.7 and Proposition~16.8]{LoopsMirrors}
give pure dimension $n$, Gorensteinness and semi-log-canonicity.
The Gorenstein locus of a flat morphism of finite presentation
is open, and every closed point lies over a closed point.
It follows that $f$ is Gorenstein. In particular
$\omega_{\mathcal Z/T}$ is a line bundle commuting with base
change: in the affine flat presentation the relative dualizing
complex is invertible, has its sole cohomology in degree $-n$
by the fibre dimensions, and satisfies derived base change
\cite[Tags~0E0Q and~0E9M]{Stacks}.

\emph{The log pair.}
Choose a proper smooth toric subdivision $g:T'\to T$, and
write $f':\mathcal Z'\to T'$ for the base change, $h$ for the
map to $\mathcal Z$, and $B'$ for the reduced inverse image
of the toric boundary. Both total spaces are normal and
integral. Indeed flatness embeds their coordinate rings on
toric affine charts into the common generic fibre algebra,
a normal domain by Theorem~\ref{trace:torus-theorem}. They
satisfy $S_2$ by flatness over a normal base with
Cohen--Macaulay fibres. At a codimension-one point not
dominating the base the image is a codimension-one point by
flatness, and the fibre is regular there: its local ring has
dimension zero and is reduced by the face filtration, valid
over every residue field. A uniformizer of the base therefore
generates the maximal ideal there. This proves $R_1$.

Write $\Omega_T$ for the rational volume given by the wedge
of the logarithmic differentials of a character basis. It has
divisor minus the reduced toric boundary on both bases. For
a rational generator $\xi$ of the relative dualizing line
bundle, use $\xi\wedge f^*\Omega_T$ to choose the canonical
divisor on $\mathcal Z$, and likewise after pullback. Then
\[
  K_{\mathcal Z}+B=\operatorname{div}(\xi),\qquad
  K_{\mathcal Z'}+B'=h^*(K_{\mathcal Z}+B).
\]
Indeed the maps are smooth at the generic points of all
vertical divisors by the preceding calculation and
characteristic zero. Thus each boundary component occurs
with multiplicity one, and the two identities follow in
codimension one by base change of the relative dualizing line.

At each closed point of $T'$ include the local boundary
equations in a full regular parameter system. Apply
\cite[Theorem~4.62, (2)$\Rightarrow$(4)]{KollarFamiliesTrace}
to $f'$ over that local base, with zero relative boundary:
the morphism is flat of pure relative dimension, the relative
canonical class is Cartier and the closed fibre is slc.
It follows that the total pair with all parameter divisors
pulled back is slc. This is the family form of inversion of
adjunction; no normality of intermediate coordinate sections
is needed. Remove the auxiliary divisors and use normality
of $\mathcal Z'$ to obtain log canonicity of $(\mathcal Z',B')$.
Crepant descent gives log canonicity of $(\mathcal Z,B)$.

\emph{Discrepancies.}
Take $\lambda$ in the interior of $\R_{\ge0}Q$ and integral.
For small positive rational $\delta$ the divisor
$B-\delta\operatorname{div}(q^\lambda)$ is effective.
The new log discrepancies over the boundary are strictly
positive, as $q^\lambda$ vanishes along the full boundary.
Off it the total space is canonical by
Theorem~\ref{trace:torus-theorem}. This gives a klt pair
and rational singularities by
\cite[Theorem~5.22]{KMTrace}.

If $T$ is $\bQ$-Gorenstein, its reduced toric boundary is
the rational principal divisor of a character
$q^m$, $m\in\Lambda_\bQ$. Here and below a rational exponent
denotes division of the divisor by a common denominator.
Indeed the Cartier criterion on a single affine toric cone
gives $\langle m,u_\rho\rangle=1$ on every primitive ray
of the dual cone. Thus $m$ is interior and the preceding
argument, subtracting all of $B$, gives klt singularities.
If $T$ is canonical, for every nonzero dual lattice point
$u$ of that cone we have $\langle m,u\rangle\ge1$: for
primitive $u$ insert its ray in a toric subdivision and read
the log discrepancy from $\Omega_T$, then take multiples.
Any divisorial valuation over $\mathcal Z$ with centre in $B$
defines just such a nonzero lattice point by
$\beta\mapsto v(q^\beta)$. Removing $B$ therefore raises
its log discrepancy by at least one, proving canonicity.

Conversely every closed fibre has a smooth point, and $f$
is smooth at it by flatness. The $\bQ$-Cartier property of
the canonical class and canonicity descend along a smooth
surjective morphism: reflexive canonical powers pull back
up to the relative canonical line, and a resolution of the
base pulls back to a resolution with the same discrepancies.
Apply this to the smooth locus of $f$, whose image is open
and contains every closed point of $T$.
\end{proof}

\subsection{Comparison with analytic disks}
\label{trace:kwy}

We use the absolute affine mirror of Keel--White--Yu
\cite[Example~1.3, Theorem~1.12]{KWYTrace}. This subsection takes
their construction, including its associativity and finite
\'etale disk counts, as input. For an open algebraic torus in
$X$ the comparison with the Keel--Yu construction is due to
Johnston \cite[Corollary~1.2]{JohnstonComparison}. Here no such
torus is required. We use the end condition of
\cite[Construction~1.10]{KWYTrace}: the closed end disc maps
into the toric end, and the seam maps into the smaller gluing
region. Thus we read $T_f$ in place of $G_f$ as target of
$E_f^\circ$ in the two lines defining the locus on
\cite[p.~27]{KWYTrace}, as required also by the opening of
\S7 and the proof of Claim~13.14 there. The literal $G_f$
would exclude the end mark itself.

The point of the argument below is that
\cite[\S13]{KWYTrace} prescribes a toric end for a
\emph{nonzero} output. We will not infer a formula for the
output-zero trace by substituting the zero vector for that ray.

\begin{theorem}\label{trace:kwy-theorem}
Under the absolute hypotheses, the Keel--White--Yu multiplication,
with numerical curve monomials sent to the corresponding monomials
in $R_Q$, is the Gross--Siebert multiplication in the same theta
basis. In particular it agrees with
Theorem~\ref{beta:thm-coefficient-comparison}.
\end{theorem}

\begin{proof}
\emph{The extra torus.}
Work over trivially valued $\C$. We use both $X$ and
$X^+=X\times\Gm^3$, with compactifications $M$ and
$M^+=M\times(\Pj^1)^3$ and the product boundaries.
These are connected projective SNC pairs with trivial log
canonical bundle, hence their own relative minimal models over a
point, and have maximal boundary. For the proper exhaustion in
\cite[Assumptions~1.1 and~3.1]{KWYTrace}, take the coordinate
functions of a closed affine embedding: they are rational on the
compactification, and imposing upper bounds on all their norms
gives a closed subset of a compact analytic polydisc. Both
affines contain no complete curves.

Write $e_I=\sum_{i\in I}e_i$ in the standard lattice of the
extra torus. For $k=2,3$ give the inputs of the algebra of $X^+$
the labels
\[
             (p_j,e_{I_j})\quad(1\le j\le k)
\]
where the $I_j\subset\{1,2,3\}$ are disjoint and nonempty.
Put $I=\bigcup_j I_j$. By
\cite[Lemma~15.5]{KWYTrace} every output has the form
$(b,e_I)$, with disk class $(\beta,0)$ in
$N_1(M)\oplus\Z^3$: for each added factor subtract the two
section identities to obtain the output winding, then either
identity gives degree zero. Thus every output and every
intermediate label is nonzero, even for $b=0$.

\emph{Choice of a geometric fibre of the disk count.}
We recall the conditions that matter from
\cite[Construction~1.10, \S\S7, 9 and~13]{KWYTrace}.
For each coefficient one may choose the gluing domain over a
small closed box in the interior of a maximal cone containing
the output in its closure, sufficiently close to that output
and away from the finite walls in question. Take the boxes and
interior tropical points rational, using a common discrete
valuation extension of the constant field for the models in
\cite[Proposition~A.40]{KWYTrace}. Take a product box
$G_M\times G_T$ for the horizontal and added coordinates, and a
smaller open box inside it. In this paragraph boxes also denote
their analytic inverse images. At a maximal cone, $G_M$ is a
polyannulus in the tube of the corresponding zero stratum,
not an algebraic torus in $X$. Choose one horizontal
identification with a toric polyannulus and its product with
the identity in the added variables for the gluing. The log
volume can be taken to agree with the toric volume up to a
constant by \cite[Proposition~12.10]{KWYTrace}, so the log
canonical degree condition is satisfied. One can shrink the
boxes and make these choices by
\cite[Assumptions~7.17, 13.15 and Proposition~13.17]{KWYTrace}.
For $b\ne0$ take the horizontal box admissible also for the
horizontal output $b$. For $b=0$ take the horizontal box near
the origin inside any maximal cone. The relevant complements
of walls are open dense, so the two choices are compatible
after shrinking. Make the inputs divisorial by blowups of
boundary strata, as in \cite[Construction~1.10,
Propositions~9.9--9.10]{KWYTrace}; choose the boxes as above
also for these finite subdivisions. Here the primitive input
rays in one disk problem are all distinct: on $X^+$ by the
vertical coordinates, and on $X$ we shall initially only count
pairs on distinct rays. Thus we never have to interpret the
degree condition in \cite[Definition~7.25(3)]{KWYTrace} for
two inputs on the same divisor. Choose the interior tropical
evaluation away also from the auxiliary codimension-one sets
of \cite[Definition--Lemma~9.2]{KWYTrace}, for the toric fans
of the ends as well as for the original pairs.

Use \cite[Theorem~13.4, Remark~13.19]{KWYTrace} to count over
a point of the prescribed product skeleton, extending its
completed residue field to an algebraically closed complete
valued field. All maps have stable marked source by
\cite[Definitions~7.34 and~7.36, Theorem~13.4(3)]{KWYTrace}.
The chosen pointed curve is smooth, so there are no additional
nodes, and the count is cardinality without automorphisms or
multiplicities. In an affine coordinate $t$ on the source
take the evaluation point $q=0$, the first two inputs
$c_1=1,c_2=\infty$, and when present a third input $c_3$
of norm one with generic residue. Put the auxiliary end
mark $z$ at norm $\rho$ with $0<\rho<1$. Use the joint Gauss
point in these moduli coordinates and in the target box
at interior radii of the smaller box. This is the skeletal
point with the pair $q,z$ separated from the other marks by
an edge of length $-\log\rho$: the only branch vertex on
their path is trivalent, as required by
\cite[Definition~7.2 and Remark~13.5]{KWYTrace}.
There is no upper bound on this length. Indeed the conditions
on the boxes in \cite[Assumptions~13.1--13.2, 13.15]{KWYTrace}
are independent of it. One uses the degree over \emph{any}
skeletal point, not a single prescribed neighbourhood $W$:
see \cite[Theorem~13.4(4), its proof on pp.~52--53 and
Remark~13.19]{KWYTrace}. The annuli of
\cite[Definition~7.10]{KWYTrace} occur in an auxiliary marked
space used to prove properness. For the unprimed count
\cite[Definitions~7.28, 9.7, 13.18]{KWYTrace}, the two closed
discs and their intersection are
\[
  B=\{|t-z|\ge\rho\},\qquad E=\{|t-z|\le\rho\},\qquad
  S=\{|t-z|=\rho\};
\]
in particular $q\in S$. By \cite[Lemma~13.3]{KWYTrace} the
tropical point of the whole seam is that of $q$.

On these smooth domains taking contact vectors in the original
compactification is equivalent to taking divisorial contacts
on the subdivision. Indeed away from the inputs the body maps
to the open variety. At an input, in a local parameter $u$,
the pullback of a boundary blowup ideal is generated by
$u^{\min m_i}$, since each defining coordinate is a unit times
$u^{m_i}$. Thus the lift is forced by the universal property
of the blowup. In a toric chart the orders of the new boundary
coordinates are the pairings with the corresponding characters;
on the chosen ray only its integral multiplicity remains and
all other such coordinates are units. This also fixes the
stratum component. No branch or root is chosen. The gluing
chart in the open variety is unchanged. The class is pushed
down on the same reduction by \cite[(9.1)]{KWYTrace}.
Projection forgetting $z$ and the extra target coordinates
gives the algebraic generic point of
$\mathcal M_{0,k+1}\times X$. Indeed a monomial valuation
at the maximal cone has zero kernel on the function field
of $X$, and the remaining cross-ratio when present is an
independent Gauss variable. Projection forgetting only
the extra target coordinates retains the corresponding joint
skeletal point.

Here is the order of the field choices. First take the joint
Gauss point of all the indicated coordinates \emph{except}
$z$, and its completed residue field $K_0$. With rational
tropical coordinates this field is discretely valued. In the
case $b=0$ the horizontal algebraic fixed-source fibre is
finite \'etale over $K_0$ by
Theorem~\ref{beta:thm-generic-log-maps}, with the zero-label
conventions of Theorem~\ref{trace:torus-theorem}. Although the
count there is stated on complex points, the finite \'etale
degree is the same at the geometric generic point. A finite
extension $K_1/K_0$ splits this finite algebra and gives all
the maps, since the smooth marked source has no automorphisms.
For one horizontal nonzero contact there are none; with no
such contact only the constant map occurs. Now adjoin an
independent Gauss variable $z$ of norm $\rho$ to $K_1$ and
complete, taking $-\log\rho$ any sufficiently large integer.
The restriction to $K_0(z)$ is the required Gauss valuation.
No new horizontal algebraic maps appear after further extension
to an algebraically closed complete field. In the nonzero
horizontal output case one likewise takes a common complete
algebraically closed extension of the two skeletal residue
fields via the product projection.

\emph{The vertical functions.}
On the complete source each vertical coordinate is meromorphic:
the coordinate on the body agrees on the overlap with the
corresponding character of the toric end. For $i\in I_j$
its divisor is $[c_j]-[z]$; for $i\notin I$ its divisor is
zero. This is because the toric valuation at $z$ is
$-(b,e_I)$. The value at $q$ is prescribed, hence the function
is unique. Explicitly it is a scalar times
$(t-c_j)/(t-z)$, with numerator $1$ when $c_j=\infty$,
or constant for $i\notin I$. Its norm on the overlap is
its norm at $q$, as all the finite $c_j$ have norm one.
Thus the vertical part satisfies the gluing condition in
both directions. The gluing is analytic, not just pointwise:
the two closed discs are an admissible affinoid cover and
the two maps agree as morphisms on their overlap. In fact
one may use a thin annulus about $S$. For a given counted
curve, the preimage of the open smaller gluing region contains
$S$, hence a full annular neighbourhood by compactness of the
source. For the vertical functions constructed here, varying
$\log|t-z|$ by less than $\delta$ varies each log norm by at
most $\delta$ provided $\rho e^\delta<1$. Choose $\delta$
inside the margin of the evaluation in the smaller box.

\emph{Horizontal output zero.}
For $b=0$ every horizontal character on the end has order zero
at $z$ and no other zero or pole on $E$. Each such character
and its inverse attain their maximum norm at the same Gauss
point of this closed disc. Its norm is therefore constant,
so the entire horizontal image of $E$ stays in the glued
polyannulus over $G_M$, in fact in the tropical fibre through
the evaluation. We obtain a map of the whole analytic
projective line to $M$, algebraic by proper GAGA. In this case
one can also see algebraicity directly: in projective
coordinates the ratios are meromorphic on the analytic
projective line, hence rational by subtracting their finitely
many principal parts and using constancy of global analytic
functions.

Its numerical class is exactly the horizontal disk class.
Indeed the disk class in \cite[(9.1), Definition~9.2,
Proposition~9.4 and Definition~13.20]{KWYTrace} pushes
forward the proper components of the reduction of the body.
Take a model of the complete pointed curve adapted to the
circle, as in \cite[Definition~9.2]{KWYTrace}, refining it
so that the algebraic horizontal map extends. This is possible
by resolving the graph over the valuation ring; subdivisions
preserve the contraction of the seam. Then
all the added end and overlap components project to the same
zero stratum of $M$, since the whole horizontal end lies in
the tube of that stratum. They contribute no one-cycle. Thus the pushforward of the entire
special-fibre cycle is that of the proper body components;
components cut by the seam have zero pushforward.
Equivalently, test the class against a general member of
any very ample system on $M$ avoiding this stratum. Its
pullback misses the end and the overlap even on reduction,
so the degree on the complete curve equals its degree on
the proper body components by conservation of degree.
These systems span the numerical divisor space.

Conversely every fixed-source horizontal map of that class
with the specified contacts and output gives such an analytic
map. There are only finitely many over the chosen generic
point, all defined over $K_1$ as explained above. For each,
the inverse image of the smaller horizontal box contains a
disc about the $K_1$-point $q=0$, a condition preserved after
base change. Choose $\rho$ small enough that $|t|\le\rho
e^\delta$ lies in these finitely many discs. This contains
$E$ and its outer collar. Use the horizontal torus coordinates there and
the vertical functions just found. At $z$ the resulting
torus map extends with the required contact: the order
of each character is its pairing with $-(0,e_I)$.
Together with the body this is exactly a map into the glued
target with the prescribed data. These constructions are
inverse. Thus the coefficient at $(0,e_I)$ of the product
is the horizontal Gross--Siebert two- or three-input trace
over $R_Q$, including the cases of horizontal unit labels.

\emph{Recovery of the multiplication.}
For two inputs with vertical sets $\{1\},\{2\}$ write the
product as $\sum_b d_b\vartheta_{(b,e_{\{1,2\}})}$, retaining
the curve monomials in $d_b$. Multiply by
$\vartheta_{(c,e_3)}$ and extract the coefficient with
horizontal label zero. Associativity and the computation
above with $k=2,3$ give, for every $c$,
\[
 \sum_b d_b\,\epsilon_{\mathrm{GS}}
       (\vartheta_b^{\mathrm{GS}}\vartheta_c^{\mathrm{GS}})
  =\epsilon_{\mathrm{GS}}
       (\vartheta_{p_1}^{\mathrm{GS}}\vartheta_{p_2}^{\mathrm{GS}}
          \vartheta_c^{\mathrm{GS}}).
\]
Here we used precisely \cite[(1.9), Theorem~1.12 and
Proposition~15.2]{KWYTrace} for the multi-input multiplication.
Lemma~\ref{beta:lem-polynomial-nondegeneracy} and
Theorem~\ref{trace:all} now give
$d_b=\sum_\beta N_{p_1,p_2}^{b,\beta}q^\beta$.

For $p_1,p_2,b\ne0$ with $p_1,p_2$ on distinct rays,
these same $d_b$ are the original
Keel--White--Yu coefficients on $X$. Indeed forget the
vertical coordinates on the body and project the toric end:
the ray $-(b,e_{\{1,2\}})$ projects to the ray $-b$.
Conversely add the unique vertical functions above. On the
overlap the chosen gluing is a product; at $z$ extension to
the new toric end follows by the character criterion, since
the orders are exactly the pairings with
$-(b,e_{\{1,2\}})$. This also accounts for the multiplicity
when $b$ is not primitive: no choice of a root is made.
The horizontal disk class is unchanged by projection, by
proper pushforward on the same model of the body in
\cite[(9.1)]{KWYTrace}. The vertical classes vanish by
balancing. These inverse operations identify the two
geometric fibres of the counts.

\emph{The class-zero product and the remaining coefficients.}
By balancing, for either product the highest possible
contact weight is precisely the part of curve class zero,
since $A$ is ample. In the Gross--Siebert product this gives
the face product $\cdot_0$ by the proof of
Corollary~\ref{normal:cor-coefficient-family}; see also
\cite[\S16]{LoopsMirrors}. On the analytic side use
\cite[Lemma~15.5 and Proposition~17.7]{KWYTrace}. In
particular $\vartheta_0$ acts as the identity at class zero.
It is idempotent by degree and its multiplication is injective
by the contact filtration, so it is the unit also before
passing to class zero.

For clarity we give the class-zero check for nonunit inputs
even with disconnected strata, keeping all component labels.
On a fixed closed maximal cone $\sigma$ the face restriction
sends a basis element to its exponent monomial if its marked
face belongs to $\sigma$, and to zero otherwise. Distinct
labels with nonzero restriction give distinct monomials:
for a subset of the boundary components of the chosen zero
stratum, the component of their intersection containing it
is unique. These restrictions are jointly injective. For
$r$ interior to $\sigma$, face multiplication by $r$ kills
the terms outside $\sigma$ and translates the exponents on
$\sigma$ injectively, since the translated exponents are
interior to this same cone.

Suppose $n\ge2$. For inputs on distinct nonzero rays the
class-zero products already agree: the only possible
difference is a unit term, forbidden at class zero by
positive weight. For inputs $p,q$ on one ray, take $r$
interior to any maximal cone, avoiding the rays of $q$
and of every term in the two class-zero products of $p,q$;
require also that $q+r$, when defined in the cone, not lie
on the ray of $p$. This excludes only finitely many rays
and at most an affine line in that cone. Associate $p,q,r$
at class zero. Every other multiplication needed is now on
distinct rays, so multiplying the two proposed products of
$p,q$ by $r$ gives the same answer using $\cdot_0$.
Injective translation on each chosen cone proves equality.

If there were any discrepancy take the least $A$-degree $d$
of a coefficient discrepancy, now necessarily positive.
Write $\Delta$ for the part of the difference of degree $d$
in the curve variables, retaining the monomials. Subtract
associativity at degree $d$; the terms using two positive
degrees cancel by minimality. Suppressing the theta symbols,
\[
 \Delta(p,q)\cdot_0 r+\Delta(p\cdot_0 q,r)
   =p\cdot_0\Delta(q,r)+\Delta(p,q\cdot_0 r).
\]
Choose $p,q$ with $\Delta(p,q)\ne0$. Take $r$ deep inside
a maximal cone containing a term of this difference, of
weight greater than $w_A(p)$. Avoid the finitely many rays
of $q$ and of the terms of $p\cdot_0 q$, and require also
that no term of $q\cdot_0 r$ lies on the ray of $p$. This is
possible since the last restriction excludes at most an
affine line in the chosen cone. All differences except the
first then involve pairs on distinct rays, so are multiples
of the unit. But the first term has a nonzero coefficient at
weight at least $w_A(r)$: multiplication by an interior
monomial restricts to that cone and shifts the distinct
remaining exponents by $r$. This contradicts the identity.

In dimension one the pair is the projective line with two
boundary points. Subtracting the two balance equations fixes
the output to be the sum of the signed integers indexing the
inputs. For equal signs the class is zero. For opposite signs
with nonzero sum we already have equality. For $p,-p$
with $p\ne0$, their product is a scalar times the unit, with
the curve degree fixed to $|p|$ by either balance equation.
Take $r$ of the same sign as $p$ and with $|r|>|p|$.
The right side of
$(\vartheta_p\vartheta_{-p})\vartheta_r
=\vartheta_p(\vartheta_{-p}\vartheta_r)$
is known in both algebras, since $r-p$ has the same sign as
$p$. Comparing the coefficient of $\vartheta_r$ therefore
fixes the scalar. In dimension zero there is only the unit.
\end{proof}

\section{Relative loop mirror family for Gross--Siebert degeneration data}
\label{proj:sec-loop-proj}

The input to this section is a relative Gross--Siebert degeneration,
with its normalized good contact complex and central-fibre grading.
The loop construction uses the same relative target. A projective
compactification is used only to present its loop spaces and contact
filtrations; its additional boundary components are excluded from the
relative loop sectors. We distinguish the Gross--Siebert input from
the additional degeneration requirements under which the loop theory of
\cite[Theorem~1.1]{LoopsMirrors} applies. The resulting multiplication is loop
fusion. An identification with punctured Gromov--Witten multiplication
is not built into its definition; the comparison under additional
ambient hypotheses is proved in Section~\ref{proj:sec-comparison}. All loop groups initially have coefficients in $\bQ$;
we extend scalars to $\C$ when forming algebras and schemes.

\subsection{Relative data, normalization, and additional degeneration requirements}

Fix a smooth connected projective complex $n$-fold $M$, with $n\ge1$,
a reduced SNC divisor $D$ supporting an ample divisor with positive
coefficients, and a rational $n$-form $\Omega$ with
$\operatorname{div}_M\Omega=-D$. Put $X=M\setminus D$.
In the following definition a divisorial log structure records regular
functions invertible away from the indicated reduced divisor.

\begin{definition}[Normalized relative degeneration data]
\label{proj:def-degeneration}
Let $S$ be a smooth connected noncomplete complex curve, with distinct
points $s_0,s_1\in S$. Fix a projective surjective log smooth morphism
\[
 g:(\mathcal Y,\mathcal D)\longrightarrow(S,\{s_0\}),
\]
where $\mathcal Y$ is smooth and connected of dimension $n+1$, and
$\mathcal D$ is a reduced SNC divisor. Its components are indexed by
a finite set $I_{\mathrm{rel}}$, and
\[
 \mathcal D=\bigcup_{i\in I_{\mathrm{rel}}}\mathcal D_i
     =\mathcal D^{\mathrm{hor}}\cup g^{-1}(s_0)_{\mathrm{red}},
 \qquad
 g^*(s_0)=\sum_{i\in I_{\mathrm v}}m_i\mathcal D_i.
\]
Here $I_{\mathrm v}\subset I_{\mathrm{rel}}$ indexes the central
components, $m_i\in\Z_{>0}$ is their scheme-theoretic multiplicity,
and every component of $\mathcal D^{\mathrm{hor}}$ dominates $S$.
Fix an isomorphism of pairs
\[
 (g^{-1}(s_1),\mathcal D^{\mathrm{hor}}|_{g^{-1}(s_1)})
       \simeq(M,D).
\]
Choose numbers $a_i\in\bQ_{\ge0}$ such that
\begin{equation}\label{proj:eq-gs-relative-class}
 K_{\mathcal Y}+\mathcal D-g^*(K_S+\{s_0\})
       \equiv_{\bQ}\sum_{i\in I_{\mathrm{rel}}}a_i\mathcal D_i,
 \qquad
 \min_{i\in I_{\mathrm v}}\frac{a_i}{m_i}=0.
\end{equation}
The symbol $\equiv_{\bQ}$ means equality of rational intersection
numbers with every proper integral curve in $\mathcal Y$.
The logarithmic canonical expression on the left is the first Chern
class of the determinant of the relative logarithmic cotangent bundle.
\end{definition}

This is the smooth SNC case of
\cite[Basic Setup~1.1 and Definition~1.11]{GSIntrinsic}. In this case
the required generation of the rationalized group of the characteristic
log structure follows from the global boundary components. Locally
along the central fibre, log smoothness has the monomial description
\[
 t\circ g=u\,x_1^{m_1}\cdots x_k^{m_k},
\]
where $t$ is a parameter at $s_0$, $u$ is invertible, and the boundary
is a union of coordinate hyperplanes; away from $s_0$ the corresponding
boundary strata are smooth over $S$. The multiplicities $m_i$ need
not equal $1$.

The normalization in \eqref{proj:eq-gs-relative-class} is exactly
the relative convention of \cite[\S1.2]{GSIntrinsic}. If initially
$\widetilde a_i\ge0$, put
\[
 \lambda=\min_{i\in I_{\mathrm v}}\frac{\widetilde a_i}{m_i},
 \qquad
 a_i=\begin{cases}
       \widetilde a_i-\lambda m_i,&i\in I_{\mathrm v},\\
       \widetilde a_i,&i\notin I_{\mathrm v}.
      \end{cases}
\]
The divisor $g^*(s_0)$ has degree zero on every proper curve in
$\mathcal Y$: such a curve maps constantly to the noncomplete curve
$S$, and the pullback of a line bundle along a constant map is trivial.
Thus subtracting $\lambda g^*(s_0)$ preserves the numerical class.
A component is \emph{good} precisely when its normalized coefficient
$a_i$ is zero. For a central component this means minimal initial
ratio $\widetilde a_i/m_i$, not necessarily
$\widetilde a_i=0$.

We specify the contact complex without suppressing disconnected
intersections. For $J\subset I_{\mathrm{rel}}$ put
\[
 \mathcal D_J=\bigcap_{i\in J}\mathcal D_i,
 \qquad
 \mathcal D_J^\circ=\mathcal D_J\setminus
             \bigcup_{i\notin J}\mathcal D_i,
 \qquad \mathcal D_\varnothing=\mathcal Y.
\]
The cone complex $\Sigma(\mathcal Y,\mathcal D)$ has one cone
$\R_{\ge0}^{J}$ for each connected component of every nonempty
$\mathcal D_J$, with face maps induced by containment of strata.
Its zero cone corresponds to the open stratum.
Let $B$ be the subcomplex consisting of cones whose rays are good.
It has the integral lattices $\Z^{J}$ on these cones. Its integral
points, including their stratum labels, form the set $B(\Z)$.
The height function is
\[
 h(p)=\sum_{i\in I_{\mathrm v}}m_ip_i\quad(p\in B),
\]
where $p_i$ is the contact coordinate, set equal to zero when the
corresponding ray is absent. In particular $h\ge0$ on $B$.

\begin{definition}[Additional degeneration requirements]
\label{proj:def-additional-degeneration-requirements}
Let $g:(\mathcal Y,\mathcal D)\to(S,\{s_0\})$ be normalized
relative degeneration data as in Definition~\ref{proj:def-degeneration}.
We say that these data satisfy the \emph{additional degeneration
requirements} if they are equipped with the following choices
satisfying conditions (i)--(iii). These conditions are requirements
for the loop construction in addition to the Gross--Siebert
degeneration hypotheses of Definition~\ref{proj:def-degeneration}.
\begin{enumerate}[(i)]
\item The pointed base is equipped with an isomorphism
\[
 S\simeq\A^1\setminus\{c_1,\ldots,c_s\},
 \qquad \tau(s_0)=0,\quad\tau(s_1)=1,
\]
where $\tau$ is the affine coordinate, the $c_a$ are distinct and
different from $0,1$, and $s=0$ is allowed. We also write $\tau$
for its pullback to $\mathcal Y$.
\item The variety $U=\mathcal Y\setminus\mathcal D$ is affine.
There is a rational $(n+1)$-form $\Omega_V$, nowhere vanishing
on $U$, with
\[
 \operatorname{div}_{\mathcal Y}\Omega_V
     =\sum_{i\in I_{\mathrm{rel}}}(\nu_i-1)\mathcal D_i,
 \qquad \nu_i\in\Z_{\ge0},\qquad
 (\nu_i=0\ \Longleftrightarrow\ a_i=0).
\]
Its residue along $g^{-1}(s_1)$ is prescribed by
\[
 \operatorname{Res}_{\tau=1}\frac{\Omega_V}{\tau-1}=\Omega.
\]
The convention is
$\operatorname{Res}_{\tau=1}((d\tau/(\tau-1))\wedge\eta)
=\eta|_{\tau=1}$.
\item There is a smooth connected projective compactification
$\overline V$ and an extension
$\pi:\overline V\to\Pj^1$ of $g$, with
$\pi^{-1}(S)=\mathcal Y$. Its boundary
$E=(\overline V\setminus U)_{\mathrm{red}}$
is SNC and supports an ample divisor
\[
 L=\sum_{i=1}^r w_iE_i,\qquad w_i\in\Z_{>0}.
\]
The components are numbered so that $I_{\mathrm{rel}}\subset
\{1,\ldots,r\}$ and $E_i\cap\mathcal Y=\mathcal D_i$ for
$i\in I_{\mathrm{rel}}$; the remaining components lie over
$\Pj^1\setminus S$.
\end{enumerate}
\end{definition}

Conditions (i)--(iii) are not consequences of the Gross--Siebert
degeneration hypotheses. The chosen volume determines the same
good components; equality $\nu_i=a_i$ is sufficient but is not
required. In the parameterized base, $d\tau/\tau$ trivializes the
log canonical bundle of $(S,\{0\})$, so
$\sum\nu_i\mathcal D_i$ represents the same relative logarithmic
canonical class. The rational numbers $a_i$ need not themselves be
orders of an ordinary volume form. An arbitrary smooth pointed curve
need not admit the parameterization in (i), and a non-affine total
open space is not covered by the affine loop theory used here.
The section does not assert a loop construction for such inputs
without further foundational work.

The form extends rationally to $\overline V$. Define integers
$\nu_i$ on every auxiliary component by
\begin{equation}\label{proj:eq-volume-discrepancies}
 \operatorname{div}_{\overline V}\Omega_V
      =\sum_{i=1}^r(\nu_i-1)E_i.
\end{equation}
No nonnegativity is imposed on $\nu_i$ for
$i\notin I_{\mathrm{rel}}$. Those components will be excluded
before applying the degree-zero contact argument.

\subsection{The relative loop sectors and contact labels}

Use the compactification $\overline V$, boundary
$E=\bigcup_{i=1}^rE_i$, volume $\Omega_V$, and ample divisor
$L=\sum_iw_iE_i$ specified in
Definition~\ref{proj:def-additional-degeneration-requirements}. Thus
$\pi^{-1}(S)=\mathcal Y$ and
$U=\mathcal Y\setminus\mathcal D=\overline V\setminus E$.
Identify the relative boundary indices with a subset
$I_{\mathrm{rel}}\subseteq\{1,\ldots,r\}$, so that
$E_i\cap\mathcal Y=\mathcal D_i$ for $i\in I_{\mathrm{rel}}$;
the remaining components lie over the omitted base points or
over infinity. Use the volume discrepancies of
\eqref{proj:eq-volume-discrepancies}.
The integers $\nu_i$ need not be nonnegative on auxiliary
components. On the relative components, condition (ii) of
Definition~\ref{proj:def-additional-degeneration-requirements} requires $\nu_i\ge0$ and
$\nu_i=0\Longleftrightarrow a_i=0$.

For $v\in\N^r$, extend the height and define the other valuations by
\[
 b_i=\operatorname{ord}_{E_i}(\tau),\qquad
 b_{ai}=\operatorname{ord}_{E_i}(\tau-c_a),\qquad
 h(v)=\sum_i b_iv_i,\qquad
 \ell_a(v)=\sum_i b_{ai}v_i.
\]
Here $c_1,\ldots,c_s$ are the omitted points of the parameterized
base $S=\A^1\setminus\{c_1,\ldots,c_s\}$.  Each of $\tau$ and
$\tau-c_a$ is a unit on $U$. For a field $K$ over $\C$ and a loop
$\gamma:\Spec K((z))\to U$, its unit valuation means the
$z$-adic order of the pulled-back unit in $K((z))^\times$.
When $s=0$, all conditions involving the omitted points are empty.
Their loop valuations are locally
constant, simultaneously define open-and-closed loop sectors,
and are additive under fusion by \cite[Proposition~11.9]{LoopsMirrors}.
We select the sectors
\begin{equation}\label{proj:eq-relative-sectors}
 \operatorname{ord}_z\tau\ge0,\qquad
 \operatorname{ord}_z(\tau-c_a)=0\quad(1\le a\le s).
\end{equation}
For a field-valued loop in $U$, properness gives a unique
extension to a formal disk in $\overline V$.
Conditions \eqref{proj:eq-relative-sectors} say exactly that
the centre of its base disk belongs to $S$, hence that its
centre in $\overline V$ belongs to $\mathcal Y$.
Indeed a centre over infinity gives a negative order of $\tau$,
and a centre over $c_a$ gives a positive order of $\tau-c_a$.
Conversely, at a centre in $S$ all $\tau-c_a$ have order zero,
and $\tau$ has nonnegative order. Thus this restriction retains
the specified relative target, without adjoining its auxiliary
compactification fibres.

For a subset $I\subseteq\{1,\ldots,r\}$ set
\[
 E_I=\bigcap_{i\in I}E_i,\qquad
 E_I^\circ=E_I\setminus\bigcup_{j\notin I}E_j,
 \qquad E_\varnothing=\overline V,\quad E_\varnothing^\circ=U.
\]
For $v\in\N^r$ put
\[
 I(v)=\{i:v_i>0\},\qquad
 w(v)=\sum_iw_iv_i,\qquad \kappa(v)=\sum_i\nu_iv_i.
\]
If $E_{I(v)}^\circ$ is nonempty, its contact sector satisfies
\eqref{proj:eq-relative-sectors} precisely when
$I(v)\subseteq I_{\mathrm{rel}}$.  In particular, on every
selected contact piece one has $\kappa(v)\ge0$.
Define the relative good index set and contact labels by
\begin{equation}\label{proj:eq-labels}
\begin{split}
 J_{\mathrm{rel}}&=\{i\in I_{\mathrm{rel}}:\nu_i=0\}
                  =\{i\in I_{\mathrm{rel}}:a_i=0\},\\
 \Lambda_{\mathrm{rel}}&=\{0\}\sqcup
 \{(v,C):v\in\N^r\setminus\{0\},\
       I(v)\subseteq J_{\mathrm{rel}},\
       C\in\pi_0(E_{I(v)}^\circ)\}.
\end{split}
\end{equation}
Set $v(0)=0$ and $v((v,C))=v$. A connected component of $E_I$ is smooth and
irreducible, and its complement of the remaining boundary
divisors is a nonempty irreducible open subset. Hence its
closed and open component labels correspond. For
$I\subseteq I_{\mathrm{rel}}$, these are also the component
labels of the corresponding relative strata: a component
cannot be supported over an omitted point, because that would
put it inside an additional boundary divisor, contrary to the
SNC condition.

Let $\Sigma_{\mathrm{rel}}$ be the finite cone complex with a
cone $\R_{\ge0}^{I}$ for each connected component of every
nonempty $E_I$, $I\subseteq J_{\mathrm{rel}}$, glued along
the faces specified by incidence of strata. Include its vertex
for the label $0$. This is the good contact complex $B$ of the
given Gross--Siebert data, with its integral lattices and
connected-stratum labels; its integral points are exactly
$\Lambda_{\mathrm{rel}}$. Its height is nonnegative on every
cone: it is $m_i$ on a central divisor ray and zero on a
horizontal divisor ray.

\subsection{Fundamental classes on the selected sectors}

We apply \cite[Lemma~3.15 and Propositions~3.21--3.22]{LoopsMirrors} after
restricting to \eqref{proj:eq-relative-sectors}. No assertion
about a theta basis of the unrestricted loop algebra is needed.
Define
\[
 \mathsf A_j=
 LH^0_{\Omega_V}(U;\bQ)_{
       \operatorname{ord}\tau=j,\
       \operatorname{ord}(\tau-c_1)=\cdots=
       \operatorname{ord}(\tau-c_s)=0}\otimes_{\bQ}\C
 \quad(j\ge0),
 \qquad
 \mathsf A=\bigoplus_{j\ge0}\mathsf A_j.
\]
The unit-valuation property gives
\begin{equation}\label{proj:eq-height-grading}
 \mathsf A=\bigoplus_{j\ge0}\mathsf A_j,
 \qquad \mathsf A_i\mathsf A_j\subseteq\mathsf A_{i+j}.
\end{equation}
Thus $\mathsf A$ is a unital subalgebra of the degree-zero loop
fusion algebra, with its pole filtration $F_\bullet\mathsf A$.

For finitely many closed pole stages, choose simultaneous
finite-factor presentations retaining their reduced contact
pieces and overlaps. Restrict these presentations to the
selected unit-valuation sectors. This is permitted by the
open-and-closed valuation decomposition: the positive pole weights bound every contact coordinate on
a fixed pole stage, so only finitely many valuation tuples occur.
The corresponding finitely many open-and-closed projectors are
idempotents. Retain these idempotents in a common finite-factor
refinement, together with the contact pieces and overlaps.
Their pullbacks agree on the overlaps, and every comparison map
respects the unit valuations. Thus the selected summand is an
open-and-closed restriction of each refined finite factor. Restriction therefore commutes with normalized dualizing
complexes, smooth comparison, closed pole inclusions, and descent.

On an open-and-closed volume-index level, the resulting finite
closed filtration has the form
\[
 \varnothing=Y_{-1}\subset Y_0\subset\cdots\subset Y_P=Y,
 \qquad \delta_Y=\delta\in\Z.
\]
Each layer is a finite disjoint union of smooth connected contact
pieces $T_{v,C,\alpha}$; $\alpha$ distinguishes pieces on the
chosen chart. The volume-index formula is
\begin{equation}\label{proj:eq-contact-index}
 \delta=\dim T_{v,C,\alpha}+\kappa(v).
\end{equation}
Every piece here is selected, so $I(v)\subseteq I_{\mathrm{rel}}$
and $\kappa(v)\ge0$, irrespective of the volume discrepancies
on the auxiliary boundary. Smooth comparisons of relative
dimension $e$ change the volume index by $e$; closed pole
inclusions carry the compatible proper-trace maps on the
normalized dualizing complexes.

\begin{lemma}[Top-dimensional classes in a closed filtration]
\label{proj:lem-top-classes}
Let $Y_\bullet$ be a finite closed filtration of a finite-type
complex scheme. Suppose that each reduced layer is a finite
disjoint union of smooth connected locally closed subsets of
dimension at most $\delta$, for a fixed integer $\delta\ge0$.
Then $H^{BM}_{2\delta}(Y_p;\C)$ has a basis given by the
fundamental classes of the reduced closures of the
$\delta$-dimensional layer pieces in $Y_p$.
Closed inclusions between stages preserve these classes.
Under a smooth comparison of relative dimension $e$, their
smooth Gysin pullbacks are the sums of the fundamental classes
of the inverse-image components of dimension $\delta+e$,
each with multiplicity one.
\end{lemma}

\begin{proof}
Reduction does not change Borel--Moore homology. The dimension
bound on the pieces gives $\dim Y_p\le\delta$. The closure
of a $\delta$-dimensional piece is an irreducible component of
$Y_p$; conversely, every irreducible component of dimension
$\delta$ contains a dense layer piece of that dimension.
Two disjoint pieces cannot both be dense in the same irreducible
component. Removing the lower-dimensional components, the
singular loci of the top-dimensional components, and their
pairwise intersections removes a closed subset of dimension
at most $\delta-1$. Borel--Moore localization identifies
$H^{BM}_{2\delta}(Y_p;\C)$ with the top homology of the
remaining disjoint smooth dense opens. Complex orientations
give the claimed basis. Closed-stage inclusions preserve the
closures; the dimension bound prevents a top-dimensional
closure from becoming properly contained in a larger component.

A smooth pullback of relative dimension $e$ takes a complex
fundamental class to the fundamental class of its inverse
image, with multiplicity one on each component and dimension
increased by $e$. Taking closures in the Cartesian closed
filtrations proves the final assertion.
\end{proof}

\begin{proposition}[The relative good-cone theta basis]
\label{proj:lem-contact-basis}
There are canonical normalized fundamental classes
$\vartheta_p$, $p\in\Lambda_{\mathrm{rel}}$, such that
\begin{equation}\label{proj:eq-theta-basis}
 \mathsf A=\bigoplus_{p\in\Lambda_{\mathrm{rel}}}\C\vartheta_p,
 \qquad \vartheta_0=1,
 \qquad
 F_m\mathsf A=\bigoplus_{w(v(p))\le m}\C\vartheta_p.
\end{equation}
The height-$j$ part is spanned by the labels with $h(v(p))=j$.
For the fixed compactification, these classes are independent
of the positive ample boundary weights used for the pole
filtration. The associated graded algebra
$T_{\mathrm{rel}}=\operatorname{gr}_F\mathsf A$ has basis
$e_p$, $p\in\Lambda_{\mathrm{rel}}$, with unit $e_0$ and
multiplication
\begin{equation}\label{proj:eq-face-product}
 e_{v,C}e_{v',C'}
  =\sum_{\substack{Z\in\pi_0(E_{I(v)\cup I(v')})\\
                           Z\subset C\cap C'}} e_{v+v',Z}.
\end{equation}
An empty sum is zero. Closed components in this formula are
identified with their open component labels.
\end{proposition}

\begin{proof}
On a nonempty constant-index level of a selected finite-factor
diagram, \eqref{proj:eq-contact-index} and $\kappa(v)\ge0$
give $\delta\ge0$ and $\dim Y_p\le\delta$. Consequently
$K_p=\omega_{Y_p}[-2\delta]$ is connective and
\[
 H^0R\Gamma(Y_p,K_p)=H^{BM}_{2\delta}(Y_p;\C).
\]
By Lemma~\ref{proj:lem-top-classes}, the latter group has the
basis of closures of the pieces with $\kappa(v)=0$. On the
selected sectors this condition is exactly
$I(v)\subseteq J_{\mathrm{rel}}$. Lower-dimensional
irreducible components may exist, but do not contribute.

For a label $(v,C)$ of weight $m=w(v)$, sum the fundamental
classes of its chart pieces at the closed stage $Y_m$.
Their smooth Gysin pullbacks agree on common finite-factor
refinements, and normalization absorbs the shift by twice the
relative dimension. Since the complexes are connective,
$H^0R\Gamma(Y_p,K_p)=\Gamma(Y_p,\mathcal H^0K_p)$.
The compatible degree-zero sections therefore descend on the
nice \'etale atlas. This defines $\vartheta_{v,C}$ at pole
stage $m$, restricting to the constant class $1_C$ on its
contact component. The construction uses finite-dimensional
fundamental classes and their comparison maps, not a
Borel--Moore cycle on an infinite-dimensional space.

Closed-stage compatibility preserves the class at every larger
pole stage. All selected contact-layer complexes are connective,
their shifts being $2\kappa(v)\ge0$. Localization gives
injectivity on degree zero under increasing pole bounds, and
the constructed classes split the map to the degree-zero group
of each layer. Induction and the filtered colimit yield
\eqref{proj:eq-theta-basis}. This argument only concerns the
selected valuation summands and makes no connectivity or
theta-basis assertion for the omitted summands.

Two positive ample weight vectors give cofinal closed pole
filtrations. In a common larger stage the closure of each
retained contact piece is the same for either filtration.
Its normalized fundamental class is therefore the same,
proving independence from the weights. Finally, the leading
term of fusion is the logarithmic contact product of
\cite[Lemma~11.7]{LoopsMirrors}. It restricts the two constant classes
to their common boundary components and multiplies them there.
This is precisely \eqref{proj:eq-face-product}.
\end{proof}

\subsection{The height grading and the projective loop construction}
\label{proj:subsec-algebra}

Both the sector selection and fusion use the functions on the
given relative target. In particular, if
\begin{equation}\label{proj:eq-structure-constants}
 \vartheta_p\vartheta_q
   =\sum_{r'\in\Lambda_{\mathrm{rel}}}
             c_{pq}^{r'}\vartheta_{r'},\qquad c_{pq}^{r'}\in\C,
\end{equation}
then the sum is finite, and a nonzero coefficient implies
$h(v(r'))=h(v(p))+h(v(q))$.
The height-zero algebra $\mathsf A_0$ is spanned by the good
horizontal contact labels. This is a description inside the
total-space loop theory; it does not identify $\mathsf A_0$
with the loop algebra of an individual fibre.
All occurrences of $\operatorname{Proj}_h$ use this height
grading, not the contact filtration defined by $L$.

\begin{definition}[Intrinsic relative loop mirror family]
\label{proj:def-mirror}
The scheme
\[
 Y_g^{\mathrm{loop}}=\operatorname{Proj}_h\mathsf A
       \longrightarrow\operatorname{Spec}\mathsf A_0
\]
is the intrinsic relative loop mirror family associated to the given
Gross--Siebert degeneration with the choices specified in
Definition~\ref{proj:def-additional-degeneration-requirements}.
We abbreviate this scheme by $Y$. Its multiplication is the
restriction of loop fusion. The good contact labels and height
come from the same relative degeneration as Gross--Siebert's
construction, while comparison of the two multiplications is
a separate assertion. Its dimension is computed in Theorem~\ref{proj:prop-algebra}.
\end{definition}

\begin{proof}[Proof of Theorem~\ref{proj:prop-algebra}]
By Proposition~\ref{proj:lem-contact-basis}, the selected algebra
has the fundamental-class basis $\{\vartheta_p:p\in\Lambda_{\mathrm{rel}}\}$,
its contact filtration is multiplicative, and
$\gr_F\mathsf A=T_{\mathrm{rel}}$.  No assertion about a basis
or finite generation of the full loop ring is needed.

The algebra $T_{\mathrm{rel}}$ is finitely generated even when
boundary intersections are disconnected.  For each ray $i$ of
$\Sigma_{\mathrm{rel}}$, let $t_i$ be its primitive basis class.
For each nonzero cone, let $I$ be its set of rays, let $C$ be
its connected-stratum label, and let $\mathbf1_I\in\N^r$
have entries one on $I$ and zero elsewhere.  The common-face
formula~\eqref{proj:eq-face-product} gives
\[
 e_{v,C}=e_{\mathbf1_{I(v)},C}
                  \prod_{i\in I(v)}t_i^{v_i-1}.
\]
There are only finitely many cones and component labels, so the
classes $e_{\mathbf1_I,C}$ form a finite generating set together
with the unit.  Their component labels are retained; they cannot
in general be recovered from the vector $\mathbf1_I$ alone.

Height is nonnegative on every cone of $\Sigma_{\mathrm{rel}}$.
Consequently its height-zero locus is a union of faces, obtained
by keeping only the height-zero rays.  Applying the same argument
to that finite subcomplex proves that $(T_{\mathrm{rel}})_0$
is finitely generated.  The filtration respects height, whence
\[
 \gr_F\mathsf A_0=(T_{\mathrm{rel}})_0.
\]
For either $\mathsf A$ or $\mathsf A_0$, lift a finite set of
contact-homogeneous generators of its associated graded algebra.
Given an element of filtration degree $m$, a polynomial in the
lifts has the same degree-$m$ symbol.  Subtraction lowers the
filtration degree.  Induction, starting with degree zero, proves
that the lifts generate the filtered algebra.  Since the face
generators are homogeneous for height, their lifts can be chosen
homogeneous for height as well.  This proves both finiteness
assertions.

Write $\mathsf A_+=\bigoplus_{j>0}\mathsf A_j$.
The normalization in \eqref{proj:eq-gs-relative-class} gives a good
central ray $i$. The symbol $e_i$ of its primitive theta class has
nonzero powers $e_{k e_i}$ by \eqref{proj:eq-face-product}.
Thus $\mathsf A_+$ contains a nonnilpotent element and $Y$ is nonempty.
Choose finitely many positive-height generators of $\mathsf A$
over $\mathsf A_0$, of heights $e_1,\ldots,e_s$.
They give a closed immersion of $Y$ into the weighted projective
space with those weights over $\Spec\mathsf A_0$.
For a common multiple $N$ of the $e_i$, the polynomial algebra
in the weighted coordinates is finite over the algebra generated
by their powers of degree $N$.  The induced map of weighted
projective space to ordinary projective space is finite:
the powers have no common zero on Proj, and on each standard
chart the coordinate algebra is integral and finite over the
corresponding degree-zero chart algebra.  A finite morphism is
projective.  This proves projectivity of $Y$ over the stated base.

For completeness, dimension can be read from the same contact
filtration.  On a cone of dimension $e$, the number of lattice
points with $w(v)\le m$ grows with order $m^e$: the weight is
strictly positive away from the vertex, so its unit sublevel set
is a bounded rational polytope of dimension $e$.
Finite unions and their shared faces leave the largest exponent
unchanged.  Thus $\dim_{\C}F_m\mathsf A$ and
$\dim_{\C}F_m\mathsf A_0$ have growth exponents $d$ and $d_0$.
These exponents are their Krull dimensions, as follows. Let $W$
be the span of $1$ and the finite homogeneous lifts in the algebra
under consideration, and let $c$ be the largest contact degree of
these lifts. Induction on symbols proves that $F_m$ is spanned by
monomials in the lifts of total contact degree at most $m$.
Consequently $F_m\subset W^m\subset F_{cm}$, omitting constant
generators; the case of a constant algebra is immediate.
For a finitely generated commutative algebra of dimension $a$,
Noether normalization supplies a polynomial subalgebra in $a$
variables over which it is finite. Expressing these variables in
bounded powers of $W$ gives a lower growth bound of order $m^a$.
Express multiplication by the generators on finitely many module
generators over that polynomial subalgebra. The degrees of the
finitely many matrix entries are bounded, giving the upper bound
of order $m^a$. Thus the growth exponent of $W^m$, and hence of
$F_m$, is the Krull dimension.

We now check that $d_0\le n$ is automatic for the relative data.
Height is strictly positive on each vertical ray over $0$ and
zero on every horizontal ray, so a height-zero cone has only
horizontal rays.  At a point of the central fiber, the local
monomial description of log smoothness has
\[
 \tau=\varepsilon x_1^{m_1}\cdots x_k^{m_k},
 \qquad k\ge1,\quad m_i>0,
\]
where $\varepsilon$ is a unit, the divisors $x_i=0$ for
$1\le i\le k$ are vertical, and the horizontal boundary divisors
are among the remaining coordinate divisors in dimension $n+1$.
There are therefore at most $n+1-k\le n$ horizontal components
through that point.  Away from the central fiber, a base coordinate
is independent of the boundary coordinates, and relative normal
crossings again allow at most $n$ horizontal components.
Every height-zero cone thus has dimension at most $n$, proving
the claim also for the subcomplex of good components.

The closed subset $V(\mathsf A_+)$ in
$\Spec\mathsf A$ is $\Spec\mathsf A_0$.
Under \eqref{proj:eq-dimension-test}, it has dimension smaller
than $\dim\mathsf A$, so at least one $(n+1)$-dimensional
irreducible component is not contained in it.  Minimal primes
of a graded algebra are homogeneous.  For each component visible
in Proj, pass to its homogeneous domain quotient $B$.
Its fraction field has a subfield of homogeneous fractions of
height zero, which is the function field of $\operatorname{Proj}_hB$.
A nonzero positive-height homogeneous element is transcendental
over that subfield; adjoining it makes the full fraction field
algebraic, since powers of every homogeneous fraction can be
adjusted to height zero.  Thus this Proj component has dimension
$\dim B-1$.  Taking the largest visible component gives $n$.

\emph{The full ambient log Calabi--Yau case.}
Under the two ambient hypotheses, Theorem~\ref{normal:thm} gives
a normal domain $R_V=LH^0_{\Omega_V}(U;\bQ)\otimes_{\bQ}\C$ of
dimension $n+1$. Every component of $E$ gives a nonzero primitive theta class.
If $c_a$ were omitted, components over $0$ and $c_a$ would give
classes of respective $(h,\ell_a)$-degrees $(m,0)$ and $(0,m')$,
with $m,m'>0$. Their product would have bidegree $(m,m')$. The summand of this bidegree vanishes,
since $\tau$ and $\tau-c_a$ cannot both have
positive order on a Laurent loop. This contradicts integrality.
Hence $S=\A^1$ and $\mathsf A=(R_V)_{h\ge0}$.

For any $\Z$-graded domain $T$ with nonzero homogeneous elements
of both signs, put $T_{\ge0}=\bigoplus_{j\ge0}T_j$. Multiplication by
a sufficiently high power of a positive-degree element gives
$\operatorname{Frac}(T_{\ge0})=\operatorname{Frac}(T)$. Moreover
\[
        K(\operatorname{Proj} T_{\ge0})=\operatorname{Frac}(T_0).
\]
Indeed, for a homogeneous fraction $f/g$ of common degree $k\ge0$
and $0\ne v\in T_{-b}$, $b>0$, multiply numerator and denominator
by $g^{b-1}v^k$, of degree $-k$. Both products have degree zero.
If $T$ is normal, $T_0=T^{\Gm}$ and
$T_{\ge0}\simeq(T[x])^{\Gm}$ via $a_j\mapsto a_jx^j$, with $\deg x=-1$, are normal. An invariant
fraction integral over the invariant ring is integral over the
original domain, hence belongs to that domain and is invariant.
The same argument gives normality of the degree-zero rings of
homogeneous localizations.

Apply this to $T=R_V$, using the theta classes of components over
$0$ and $\infty$ for the two signs. It follows that
$d=\dim\mathsf A=n+1$ and $Y\to\Spec\mathsf A_0$ is birational
between normal integral schemes. The dimension calculation above gives
$\dim Y=d_0=n$. Properness lifts the generic point of $Y$ over
each height-one valuation ring of $\mathsf A_0$, so every global
function belongs to their intersection $\mathsf A_0$.
\end{proof}

\subsection{Dependence on the data and the dimension condition}

\begin{remark}[Dependence on the supplied relative data]
\label{proj:rem-intrinsic-scope}
The algebra $\mathsf A$ is attached to the open variety $U$, its
volume $\Omega_V$, and the map $U\to S\setminus\{s_0\}$, with
the indicated parameterization of $S$. Its defining conditions
\eqref{proj:eq-relative-sectors} say that the formal centre lies in
the specified relative target $\mathcal Y$. Compactification
independence of the loop complex and fusion, together with their
compatibility with unit valuations \cite[Propositions~11.8--11.9]{LoopsMirrors}, therefore
makes $Y_g^{\mathrm{loop}}$ independent of the compactification and
polarization used to present these fixed data. The contact Rees
family additionally uses $F_\bullet$, and the boundary-contact
refinement uses the chosen weights $k^{(a)}$ and boundary components.
No independence from changing the degeneration, shrinking its base,
or changing the chosen volume form is asserted.

The base of the projective morphism is $\Spec\mathsf A_0$.
An isomorphism
\[
 \mathsf A_0\cong LH^0_\Omega(X;\bQ)\otimes_{\bQ}\C
\]
would require a further fibre comparison. Height zero requires
$\tau(\gamma(z))\in K[[z]]^\times$ for a loop
$\gamma:\Spec K((z))\to U$ over a field $K$; it does not require
this series to be the constant $1$. The other sector conditions only
exclude the omitted base points. Thus a fibre comparison does not
follow from selecting the height-zero summand.

Under the ambient hypotheses of Theorem~\ref{proj:prop-algebra},
$\Spec\mathsf A_0$ is the affinization of $Y$. The flatness in
Theorem~\ref{proj:prop-rees} concerns the contact parameter $u$.
\end{remark}

\begin{remark}[Normalization and maximality]
\label{proj:rem-maximality}
Condition (ii) of
Definition~\ref{proj:def-additional-degeneration-requirements}
retains exactly the normalized good components of the given
Gross--Siebert input. In particular some central component has
$\nu_i=0$; an unnormalized volume with positive discrepancy on
every central component fails this condition.
This requirement is imposed before taking loop cohomological degree
zero. It does not change the height $h$.

For general relative data, \eqref{proj:eq-dimension-test} is a
condition on the good complex. For example, a blowup inside
$\mathcal Y$ along a smooth centre of codimension $c$, having
normal crossings with the boundary and contained generically in
exactly $k$ components $E_{i_1},\ldots,E_{i_k}$, has exceptional
volume discrepancy
\[
 \nu_F=c-k+\sum_{j=1}^k\nu_{i_j}.
\]
Indeed, the relative canonical divisor of the blowup contributes
$(c-1)F$, and the pullback of the volume divisor contributes
$\sum_j(\nu_{i_j}-1)F$; the coefficient of $F$ in that divisor
is $\nu_F-1$. If $c>k$, then $\nu_F>0$. Blowing up a stratum
of zero-discrepancy components instead gives $c=k$ and a subdivision
of the same-dimensional good cones. Such operations alone do not
create a missing maximal good cone.
\end{remark}

\section{Formal contact families}
\label{proj:sec-formal-families}

Retain the relative loop algebra $\mathsf A$ and its contact
filtration from Section~\ref{proj:sec-loop-proj}. We construct
a one-parameter Rees family and a refinement that records all
boundary-contact defects. Their multiplications use only the
fusion product already defined on $\mathsf A$.

\subsection{A formal contact degeneration}
\label{proj:subsec-formal}

Introduce an indeterminate $u$, distinct from the original unit
$\tau$.  The contact Rees algebra is
\[
 \mathcal Q=\bigoplus_{m\ge0}(F_m\mathsf A)u^m
       \ \subset\ \mathsf A[u].
\]
It is an algebra over $\C[u]$, because $1\in F_1\mathsf A$.
Give $u$ height zero and give $\vartheta_pu^m$ height $h(v(p))$.
Its height-zero part is
\[
 \mathcal Q_0=\bigoplus_{m\ge0}(F_m\mathsf A_0)u^m.
\]

\begin{proof}[Proof of Theorem~\ref{proj:prop-rees}]
Take height-homogeneous generators of $\gr_F\mathsf A$ and
lifts $a_1,\ldots,a_s$ of contact degrees $m_1,\ldots,m_s$.
The elements $u,a_1u^{m_1},\ldots,a_su^{m_s}$ generate
$\mathcal Q$: match a leading symbol as in the proof of
Theorem~\ref{proj:prop-algebra},
multiply the resulting expression by the needed power of $u$,
and induct on contact degree.  The projectivity argument in
Theorem~\ref{proj:prop-algebra} applies to this graded algebra.

As a submodule of $\mathsf A[u]$, the algebra $\mathcal Q$
is torsion-free over the principal ideal domain $\C[u]$ and
is therefore flat over it.  On a standard Proj chart one first
localizes at a positive-height homogeneous element and then
takes height zero.  Localization preserves flatness, and the
height-zero summand is a direct summand of that localized graded
module.  The chart is therefore flat over $\C[u]$.
This proves the asserted flatness over $\C[u]$.
Finally, the identities
\[
 \mathcal Q[u^{-1}]=\mathsf A[u,u^{-1}],
 \qquad \mathcal Q/u\mathcal Q=\gr_F\mathsf A
\]
follow directly from the definition of the Rees algebra.
Taking height Proj, which commutes with these base changes,
gives the two fibre descriptions.

Suppose $\mathsf A$ is a normal domain. Its associated graded algebra
$T_{\rm rel}$ is reduced, since restriction to the maximal cones
embeds the face algebra \eqref{proj:eq-face-product} in the product
of their polynomial rings. Lemma~\ref{normal:lem-rees} gives
normality of $\mathcal Q$. Height-zero invariants give normality of its
base algebra and of its Proj charts as in Theorem~\ref{proj:prop-algebra}.
Under the ambient hypotheses, the restriction over $u\ne0$ is the
product of $Y\to\Spec\mathsf A_0$ with $\Gm$, hence birational.
This dense open determines the function fields of the total space and base.
\end{proof}

The formal family is the completion of $\mathfrak Y$ along
$u=0$.  More explicitly, put
\[
 \mathfrak Y_N=
  \operatorname{Proj}_h(\mathcal Q/u^{N+1}\mathcal Q)
       \quad(N\ge0),
 \qquad
 \widehat{\mathcal Q}_0
       =\varprojlim_N\mathcal Q_0/u^{N+1}\mathcal Q_0.
\]
Then
\[
 \widehat{\mathfrak Y}
   =\left(|\mathfrak Y_0|,
       \varprojlim_N
       (\mathcal O_{\mathfrak Y}/u^{N+1}\mathcal O_{\mathfrak Y})
          |_{|\mathfrak Y_0|}\right)
       \longrightarrow\operatorname{Spf}
                           \widehat{\mathcal Q}_0.
\]
Its $N$th infinitesimal thickening is $\mathfrak Y_N$.
This specifies the inverse limit on structure sheaves and does
not apply ordinary Proj to an ungraded completed ring.
It is a projective formal morphism and is flat over
$\operatorname{Spf}\C[[u]]$ in the sense that its thickenings
are flat over $\C[u]/(u^{N+1})$.

\subsection{Boundary-contact coefficient parameters}
\label{proj:subsec-multirees}

There is a refinement that records the whole boundary-contact
defect, without introducing curve classes.  The fundamental classes
in Proposition~\ref{proj:lem-contact-basis} are defined on the same
contact loci for every positive ample boundary polarization.
Changing that polarization changes their weight bounds, but not
their finite-factor fundamental cycles or their fusion product.
Consequently the same basis realizes every such filtration.

Choose linearly independent positive rational ample weights
$k^{(1)},\ldots,k^{(r)}$ so that $w$ lies in the interior of
their positive span, and rescale them to be integral.
Such a choice exists because the positive ample weights form an
open cone containing $w$: take a sufficiently small rational
simplicial cone around its ray.  Define the additive monoid
\[
 P=\{d\in\Z^r:k^{(a)}\cdot d\ge0\text{ for }1\le a\le r\}.
\]
It is finitely generated: subdivide its rational polyhedral cone
into rational simplicial cones, choose integral ray generators,
and reduce the coefficients of a lattice point modulo their integer
parts.  The remainder lies in a bounded fundamental parallelepiped,
which has finitely many lattice points.  Linear independence of the
weights makes $P$ pointed, meaning $P\cap(-P)=\{0\}$.
Moreover $w\cdot d>0$ for every nonzero $d\in P$.
For $p,q,r'\in\Lambda_{\mathrm{rel}}$, write
$\vartheta_p\vartheta_q=\sum_{r'}c_{pq}^{r'}\vartheta_{r'}$.
Multiplicativity of each ample contact filtration on the selected
algebra implies
\[
 c_{pq}^{r'}\ne0
 \quad\Longrightarrow\quad
 d(p,q;r')=v(p)+v(q)-v(r')\in P.
\]
For $i\notin I_{\mathrm{rel}}$, every selected label has
$v_i(p)=0$, so every actual defect also has $i$th coordinate zero.
The auxiliary compactifying divisors do not acquire new contact labels
or new nonzero defect coordinates in this construction.
Let $\C[P]$ have basis $q^d$, $d\in P$, with
$q^dq^{d'}=q^{d+d'}$, and put
\[
 \mathcal B=\bigoplus_{p\in\Lambda_{\mathrm{rel}}}\C[P]\Theta_p,
 \qquad
 \Theta_p\Theta_q=
       \sum_{r'}c_{pq}^{r'}q^{d(p,q;r')}\Theta_{r'}.
\]
This is a commutative associative algebra with unit $\Theta_0$.
Indeed, for inputs $p_1,p_2,p_3$ and final output $s$, the exponents
in the two associations are
\[
 \begin{split}
 d(p_1,p_2;a)+d(a,p_3;s)
   &=v(p_1)+v(p_2)+v(p_3)-v(s),\\
 d(p_2,p_3;a)+d(p_1,a;s)
   &=v(p_1)+v(p_2)+v(p_3)-v(s).
 \end{split}
\]
They do not depend on the intermediate label $a$.
Associativity therefore reduces
coefficient by coefficient to associativity in $\mathsf A$.

Give $\Theta_p$ contact filtration degree $w(v(p))$ and give
the coefficient algebra filtration degree zero.
Since every nonzero defect has positive $w$-weight,
\[
 \gr\mathcal B=\C[P]\otimes_{\C}T_{\mathrm{rel}}.
\]
Lifting generators and inducting on contact degree proves that
$\mathcal B$ is finitely generated over $\C[P]$.
It is free over that ring by its definition.
Put $\mathfrak m_P=(q^d:d\in P\setminus\{0\})$ and
$\mathfrak a_P=(q^d-1:d\in P)$ in $\C[P]$.
The two specializations are
\[
 \mathcal B/\mathfrak a_P\mathcal B\cong\mathsf A,
 \qquad
 \mathcal B/\mathfrak m_P\mathcal B\cong T_{\mathrm{rel}}.
\]
For the second identity, the terms that survive have defect zero;
strict positivity of $w$ on $P\setminus\{0\}$ identifies these
with exactly the leading contact products.
Give its coefficients height zero and $\Theta_p$ height $h(v(p))$.
These heights are already nonnegative because all labels lie in
$\Lambda_{\mathrm{rel}}$.  Write $\mathcal B_j$ for its
height-$j$ summand and $\mathcal B_0$ for its height-zero subalgebra.
The coefficient algebra has height zero, so a finite homogeneous
presentation shows that $\mathcal B_0$ is generated over
$\C[P]$ by the height-zero generators.  Hence
\[
 \operatorname{Proj}_h\mathcal B\longrightarrow\Spec\mathcal B_0
\]
is projective.  Its composite morphism to $\Spec\C[P]$ is flat:
$\mathcal B$ is free over $\C[P]$, homogeneous localization
preserves flatness, and the degree-zero chart algebra is a direct
summand of the localized module.

The homomorphism $\C[P]\to\C[u]$, $q^d\mapsto u^{w\cdot d}$,
recovers the contact Rees algebra $\mathcal Q$: the basis element indexed by $p$ maps to
$\vartheta_pu^{w(v(p))}$. Completing at the monomial ideal
$\mathfrak m_P$ gives a multiparameter formal
family by the same inverse-limit construction on structure sheaves.
Since the cone defining $P$ is full-dimensional,
$P^{\mathrm{gp}}=\Z^r$. Over the coefficient torus the basis change
$\Theta_p\mapsto q^{v(p)}\vartheta_p$ identifies the algebra with
$\mathsf A[\Z^r]$ and preserves height. Section~\ref{proj:sec-comparison}
compares these boundary parameters with curve classes.

\begin{corollary}\label{normal:cor-multirees}
Suppose $\mathsf A$ is a normal domain. The boundary-contact algebra
$\mathcal B$ and its height-zero subalgebra $\mathcal B_0$ are normal
domains, and its height Proj is normal and integral. The affine and
projective families have normal geometric fibres over the coefficient
torus $\Spec\C[\Z^r]$. Under the ambient hypotheses of
Theorem~\ref{proj:prop-algebra}, the height Proj is birational over
$\Spec\mathcal B_0$.
\end{corollary}
\begin{proof}
Use the embedding $\Theta_p\mapsto q^{v(p)}\vartheta_p$ in
$\mathsf A[\Z^r]$. Divide each $k^{(a)}$ by the greatest common
divisor of its entries and denote the resulting primitive form by
$k_a$. Write $F^{(a)}_m\mathsf A$ for the contact filtration of
weight $k_a$, extended by zero for $m<0$. Then
\[
 \mathcal B=\bigcap_{a=1}^r S_a,\qquad
 S_a=\bigoplus_{e\in\Z^r}q^e F^{(a)}_{k_a\cdot e}\mathsf A.
\]
Indeed, $q^e\vartheta_p$ belongs to the intersection exactly when
$e-v(p)\in P$. Splitting $k_a:\Z^r\to\Z$ identifies $S_a$ with
the group algebra of $\ker k_a$ over the Rees algebra for
$F^{(a)}$. The associated graded for each such filtration is the
reduced contact face ring. Lemma~\ref{normal:lem-rees} gives
normality of each Rees algebra, hence of its Laurent polynomial
extension $S_a$ and of their intersection. Taking height-zero torus
invariants preserves normality, both in $\mathcal B$ and in each
homogeneous localization defining a Proj chart. The preceding trivialization over the coefficient torus gives
the assertion about its geometric fibres. In the ambient case, the
height Proj morphism over that torus is the product of the birational
morphism in Theorem~\ref{proj:prop-algebra} with the torus.
\end{proof}

\section{Comparison with the Gross--Siebert relative mirror}
\label{proj:sec-comparison}

We first identify the closed coefficient fibres for every normalized
relative degeneration satisfying the additional degeneration requirements
of Definition~\ref{proj:def-additional-degeneration-requirements}.
We then prove a full comparison under further hypotheses on its compatible
compactification, using the absolute theorem of
Section~\ref{beta:subsec-reconstruction}.

\subsection{The common closed coefficient fibre}

Fix a curve-class group and a finitely generated
saturated sharp monoid $P_{\mathrm{GS}}$ satisfying
\cite[Basic Setup~1.6]{GSIntrinsic}. Here sharp means that its only
invertible element is $0$. Curve classes are constant in connected
families of stable maps, a map of class zero is constant, and the
stable-map moduli spaces of a fixed class are of finite type; the
monoid contains the classes of all such maps. Write $q^\beta$ for
the basis monomial of $\C[P_{\mathrm{GS}}]$ indexed by
$\beta\in P_{\mathrm{GS}}$. For a monomial ideal $I$ with
$\C[P_{\mathrm{GS}}]/I$ finite-dimensional, put
\[
 S_I=\C[P_{\mathrm{GS}}]/I,
 \qquad
 R_I^{\mathrm{GS}}
       =\bigoplus_{p\in B(\Z)}S_I\vartheta_p^{\mathrm{GS}}.
\]
The product on this module is the punctured-map product recalled
in Section~\ref{beta:subsec-gs-specialization}; its associativity for these relative
data is \cite[Theorem~1.15]{GSIntrinsic}. The grading is
$\deg\vartheta_p^{\mathrm{GS}}=h(p)$, and coefficients have
height zero. Set
\[
 \mathfrak m_{\mathrm{GS}}
       =(q^\beta:\beta\in P_{\mathrm{GS}}\setminus\{0\}).
\]
Thus $S_{\mathfrak m_{\mathrm{GS}}}=\C$.

\begin{proposition}[Common contact algebra and closed coefficient fibre]
\label{proj:prop-classical-comparison}
For the given normalized relative degeneration satisfying
Definition~\ref{proj:def-additional-degeneration-requirements},
there is a canonical height-graded isomorphism
\[
 \gr_F\mathsf A=T_{\mathrm{rel}}
       \xrightarrow{\ \sim\ }
       R_{\mathfrak m_{\mathrm{GS}}}^{\mathrm{GS}},
 \qquad e_p\longmapsto\vartheta_p^{\mathrm{GS}}.
\]
Consequently the special fibre of the loop contact Rees family is
isomorphic to the closed coefficient fibre of the Gross--Siebert
relative Proj family, including their morphisms to the spectra of
the respective height-zero algebras:
\[
 \mathfrak Y_0
       \cong\operatorname{Proj}_h
                  R_{\mathfrak m_{\mathrm{GS}}}^{\mathrm{GS}}.
\]
\end{proposition}

\begin{proof}
The sector selection and the equality of good component sets
identify $\Lambda_{\mathrm{rel}}$ with $B(\Z)$, including
connected-stratum labels, and preserve height. Modulo
$\mathfrak m_{\mathrm{GS}}$, only curve class zero remains in the
Gross--Siebert product. Its constant-map calculation
\cite[Lemma~1.18 and Proposition~1.19]{GSIntrinsic} gives a coefficient
one for each common-cone sum and zero otherwise. With disconnected
strata retained this is precisely the incidence sum in
\eqref{proj:eq-face-product}. Thus the indicated basis map is a
graded algebra isomorphism. Theorem~\ref{proj:prop-rees}
identifies $\mathfrak Y_0$ with
$\operatorname{Proj}_h(\gr_F\mathsf A)$, and the final assertion
follows by taking height Proj and height-zero subalgebras.
\end{proof}

\subsection{Comparison through an absolute log Calabi--Yau compactification}
\label{proj:subsec-ambient-comparison}

There is a multiplicative comparison under additional hypotheses
on the compactification of the same relative target.  Throughout
this subsection retain the normalized relative degeneration data of
Definition~\ref{proj:def-degeneration} and the choices satisfying
Definition~\ref{proj:def-additional-degeneration-requirements},
and assume in addition
\eqref{proj:eq-ambient-hypotheses}.
Maximal boundary here means that $n+1$ distinct components of
$E$ have nonempty intersection. The ample divisor
$L=\sum_iw_iE_i$ is the one specified in
Definition~\ref{proj:def-additional-degeneration-requirements}(iii).
Thus the projective pair $(\overline V,E)$ satisfies the
hypotheses of Theorem~\ref{beta:thm-coefficient-comparison},
in dimension $n+1$. The first condition in
\eqref{proj:eq-ambient-hypotheses} concerns every boundary
component, including the auxiliary fibres outside $\mathcal Y$.
It also implies $a_i=0$ for every $i\in I_{\mathrm{rel}}$,
by the good-component compatibility in
Definition~\ref{proj:def-additional-degeneration-requirements}(ii).

We specify a common coefficient group for the absolute and
relative constructions. Let
\[
 \Lambda=N_1(\overline V)_{\Z}/\mathrm{tors}
\]
be the lattice of integral numerical curve classes in the
projective compactification, and choose a rational polyhedral
cone $\sigma\subset\Lambda_{\R}$ such that
\[
 \overline{\mathrm{NE}}(\overline V)\subset\sigma,
 \qquad L\cdot\beta>0\quad(0\ne\beta\in\sigma).
\]
As in Section~\ref{beta:subsec-gs-specialization}, ampleness
provides such a cone. Put $Q=\sigma\cap\Lambda$ and
$R_Q=\C[Q]$. In particular $Q$ contains all absolute effective
classes, not just the classes of curves in the relative target.
It is finitely generated, saturated and sharp, and has finite
slices of bounded $L$-degree.

For the relative construction, a stable map to $\mathcal Y$
is assigned its numerical class after composition with
$\mathcal Y\hookrightarrow\overline V$. This is admissible
curve-class data for \cite[Basic Setup~1.6]{GSIntrinsic}:
classes are constant in connected families; a map of class
zero is constant, because $L$ has positive degree on every
nonconstant effective curve; and the fixed-class relative
moduli stack is an open substack of the finite-type stable-map
stack for $\overline V$. All relative Gross--Siebert algebras
in this subsection use this specified common coefficient
group and monoid.

Write $\Lambda_E$ for the full contact-label set of
$(\overline V,E)$, with its connected-stratum labels.
For $p,q,r\in\Lambda_{\mathrm{rel}}\subseteq\Lambda_E$,
$\beta\in Q$, and a point $z$ in the open output stratum
inside $\mathcal Y$, denote the point-constrained punctured
map stacks by
\[
 \mathcal M^{\mathrm{abs}}_\beta(p,q,-r;z),\qquad
 \mathcal M^{\mathrm{rel}}_\beta(p,q,-r;z).
\]
They are the stacks of
Section~\ref{beta:subsec-gs-specialization} for targets
$(\overline V,E)$ and $(\mathcal Y,\mathcal D)$,
respectively. If $r=0$, take $z\in U$. In the relative
Gross--Siebert construction these are absolute punctured
maps to the target $\mathcal Y$, as in
\cite[\S3.5]{GSIntrinsic}; the adjective relative refers to
the degeneration, and does not replace their obstruction
theory by that for maps over $S$.

\begin{lemma}[Restriction of the constrained punctured-map problem]
\label{proj:lem-absolute-relative}
For these contacts, point constraint, and coefficient class,
the open inclusion of targets induces an isomorphism
\[
 \mathcal M^{\mathrm{rel}}_\beta(p,q,-r;z)
    \xrightarrow{\ \sim\ }
 \mathcal M^{\mathrm{abs}}_\beta(p,q,-r;z)
\]
identifying their virtual fundamental classes. In particular
their structure constants agree:
\begin{equation}\label{proj:eq-ambient-relative-counts}
 N^{\mathrm{rel},\beta}_{p,q}{}^r
       =N^{\mathrm{abs},\beta}_{p,q}{}^r.
\end{equation}
\end{lemma}

\begin{proof}
Let $F_\infty=\pi^*(\infty)$. It is an effective nef Cartier
divisor supported on auxiliary boundary components. Every
selected contact vector has coordinate zero on those
components. If an absolute punctured map of the specified
class exists, logarithmic balancing against the boundary
divisors, \cite[Corollary~1.17]{GSIntrinsic}, gives
\[
 E_i\cdot\beta=v_i(p)+v_i(q)-v_i(r),
 \qquad F_\infty\cdot\beta=0.
\]
For every irreducible component $C_\alpha$ of its underlying
source, the number
$\deg(\pi\circ f|_{C_\alpha})^*\mathcal O_{\Pj^1}(1)$
is nonnegative. Their sum is $F_\infty\cdot\beta=0$, so
each is zero. The map to $\Pj^1$ is therefore constant on
each source component. Connectedness makes these constants
equal, and the fixed output point identifies the common
value with $\pi(z)\in S$. Thus the entire image is contained
in $\pi^{-1}(\pi(z))\subset\mathcal Y$.

This argument applies to every geometric fibre of a family
in the constrained stack. Consequently the inverse image of
the closed complement of $\mathcal Y$ is empty, and the
family factors uniquely through the open target $\mathcal Y$.
It proves the asserted isomorphism on families, including
nonreduced bases. The log structure on
$(\mathcal Y,\mathcal D)$ is the restriction of that on
$(\overline V,E)$, so the inclusion is strict and log \'etale.
The output evaluation stacks and the fixed logarithmic point
constraint restrict accordingly. The logarithmic tangent
bundle and the punctured-map obstruction theory therefore
restrict to the identical ones on the relative target.
The isomorphism identifies the virtual fundamental classes,
and hence their degrees.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{proj:thm-ambient-comparison}]
Apply Theorem~\ref{beta:thm-coefficient-comparison} to
$(\overline V,E)$, extending its coefficients to $\C$.
It gives a polynomial absolute Gross--Siebert algebra and a
basis-preserving identification of its augmentation with
$LH^0_{\Omega_V}(U;\bQ)\otimes\C$.

Theorem~\ref{proj:prop-algebra} gives $S=\A^1$.
Balancing against the principal divisor of $\tau$ gives
$h(r)=h(p)+h(q)$ for every nonzero absolute structure constant,
with coefficient monomials of height zero. The span of the
nonnegative-height basis elements is therefore a subalgebra. Its labels are precisely
$\Lambda_{\mathrm{rel}}$. Lemma~\ref{proj:lem-absolute-relative}
identifies its coefficients with the relative punctured-map
coefficients. This proves polynomiality and identifies
$R_{\mathrm{rel},Q}^{\mathrm{GS}}$ with that subalgebra.
The full absolute coefficient algebra is normal by
Corollary~\ref{normal:cor-coefficient-family}. It is finitely
generated and the components over $0$ and $\infty$ give nonzero
homogeneous elements of opposite heights. The invariant-ring and
fraction-field arguments in Theorem~\ref{proj:prop-algebra} give
normality of the relative coefficient algebra and birationality of
its height Proj over its height-zero base. Finite generation of the
torus invariants gives projectivity by the weighted homogeneous
presentation used in the same theorem. The same
valuation restriction on loop cohomology is $\mathsf A$.
The theta classes in Proposition~\ref{proj:lem-contact-basis}
are the restrictions of the ambient fundamental classes:
they use the same contact pieces, complex orientations and
finite-factor comparison maps. Restricting the ambient
augmentation isomorphism proves
\eqref{proj:eq-ambient-augmentation}.

For completeness, the sums needed here are finite independently
of specialization. A nonzero coefficient satisfies
\begin{equation}\label{proj:eq-ambient-weight-balance}
 L\cdot\beta+w(v(r))=w(v(p))+w(v(q)).
\end{equation}
There are finitely many classes of the resulting bounded
$L$-degree in $Q$ and finitely many output labels of bounded
contact weight. Thus augmentation is applied to an actual
polynomial algebra, not to a formal power series ring.

Write
$c_{pq}^r=\sum_{\beta\in Q}N^{\mathrm{rel},\beta}_{p,q}{}^r$,
as follows from part~(i). The loop theta basis gives the
following free $\C[u]$-module description of its Rees algebra:
\[
 \mathcal Q
     =\bigoplus_{p\in\Lambda_{\mathrm{rel}}}
          \C[u]\,u^{w(v(p))}\vartheta_p.
\]
The proposed map in \eqref{proj:eq-ambient-rees} is therefore
a module isomorphism. Under it a product on the left maps to
\[
 \sum_{r,\beta}N^{\mathrm{rel},\beta}_{p,q}{}^r
          u^{L\cdot\beta+w(v(r))}\vartheta_r
   =u^{w(v(p))+w(v(q))}\sum_r c_{pq}^r\vartheta_r,
\]
by \eqref{proj:eq-ambient-weight-balance}. This is exactly the
product of the two images in the loop Rees algebra, so the
map is multiplicative. It preserves height, since coefficients
have height zero. Height Proj and the height-zero subalgebra
commute with these coefficient base changes, proving the
scheme and base comparisons in parts~(i) and~(ii).

For the formal statement set
\[
 I_N=(q^\beta:L\cdot\beta>N)\subset\C[Q]
       \qquad(N\ge0).
\]
These ideals have finite colength and form a cofinal system
for the monomial-adic topology. Indeed, put
$\mathfrak m_Q=(q^\beta:\beta\in Q\setminus\{0\})$ and let
$D_Q$ be the largest $L$-degree of a fixed finite set of nonzero
monoid generators of $Q$. Then
\[
 \mathfrak m_Q^{N+1}\subseteq I_N,\qquad
 I_{D_QN}\subseteq\mathfrak m_Q^{N+1}.
\]
Both inclusions follow by expressing a monomial as a product
of generators, whose $L$-degrees lie between $1$ and $D_Q$.
The map $\varphi_L$
induces maps
$\C[Q]/I_N\to\C[u]/(u^{N+1})$. Put
$R_{\mathrm{rel},I_N}^{\mathrm{GS}}
 =R_{\mathrm{rel},Q}^{\mathrm{GS}}/
           I_NR_{\mathrm{rel},Q}^{\mathrm{GS}}$.
Reducing
\eqref{proj:eq-ambient-rees} gives
\[
 R_{\mathrm{rel},I_N}^{\mathrm{GS}}
       \otimes_{\C[Q]/I_N}\C[u]/(u^{N+1})
     \ \cong\ \mathcal Q/u^{N+1}\mathcal Q.
\]
Taking height Proj at each finite level identifies the
Gross--Siebert thickenings after base change with
$\mathfrak Y_N$. Their compatible inverse limit on structure
sheaves is the formal isomorphism asserted in part~(iii),
with the corresponding inverse limit of height-zero bases.
No ordinary Proj of an ungraded completed ring is involved.
\end{proof}

\begin{corollary}[Boundary-defect coefficient comparison]
\label{proj:cor-boundary-comparison}
Retain the hypotheses of Theorem~\ref{proj:thm-ambient-comparison}.
Let $k^{(a)}$, $P$, and $\mathcal B$ be as in
Section~\ref{proj:subsec-multirees}, and put
$L_a=\sum_i k_i^{(a)}E_i$.
Choose the coefficient cone $\sigma$ above so that, additionally,
\[
 L_a\cdot\beta>0
       \quad(0\ne\beta\in\sigma,\ 1\le a\le r).
\]
Then the boundary intersection map
\[
 d_E:Q\longrightarrow P,
 \qquad \beta\longmapsto(E_1\cdot\beta,\ldots,E_r\cdot\beta)
\]
is a well-defined monoid homomorphism, and the basis map induces
a height-graded algebra isomorphism
\begin{equation}\label{proj:eq-boundary-comparison}
 R_{\mathrm{rel},Q}^{\mathrm{GS}}
       \otimes_{\C[Q],\,q^\beta\mapsto q^{d_E(\beta)}}\C[P]
       \xrightarrow{\ \sim\ }\mathcal B,
 \qquad \vartheta_p^{\mathrm{GS}}\longmapsto\Theta_p.
\end{equation}
It identifies their height Proj families and their height-zero
bases. The same holds for the corresponding completed base
change at the monomial ideals.
\end{corollary}

\begin{proof}
The extra coefficient-cone choice is possible. The compact
slice
$\overline{\mathrm{NE}}(\overline V)\cap\{L\cdot\beta=1\}$
lies in the open region where all the finitely many ample
linear forms $L_a$ are positive. Enclose this slice in a
rational polytope within that region and take its cone.
For $\beta\in Q$, the inequalities
$k^{(a)}\cdot d_E(\beta)=L_a\cdot\beta\ge0$ show that
$d_E(\beta)\in P$. Moreover $d_E(\beta)\ne0$ for
$\beta\ne0$, since $w\cdot d_E(\beta)=L\cdot\beta>0$.

For every contributing coefficient, individual boundary
balancing gives
\[
 d_E(\beta)=v(p)+v(q)-v(r)=d(p,q;r).
\]
Consequently all classes contributing to a fixed output
specialize to the same boundary monomial, and their
coefficients sum to $c_{pq}^r$ by
\eqref{proj:eq-ambient-augmentation}. The base-changed product
is therefore exactly the defining product of $\mathcal B$.
Both modules are free on the same theta labels, proving
\eqref{proj:eq-boundary-comparison}. It is height graded,
so it gives the asserted Proj and base identifications.
Since nonzero monoid elements map to nonzero elements, the
coefficient map sends the maximal monomial ideal of $\C[Q]$
into that of $\C[P]$ and is continuous. Completing the
base-changed algebra and its Proj thickenings gives the formal
assertion. This specialization records boundary intersections;
it need not distinguish different curve classes with the same
intersection vector.
\end{proof}

\subsection{Scope of the comparison}

\begin{remark}[Coefficient directions and the remaining relative problem]
\label{proj:rem-gs-relative-input}
Proposition~\ref{proj:prop-classical-comparison} applies to every
normalized relative degeneration satisfying
Definition~\ref{proj:def-additional-degeneration-requirements}.
Theorem~\ref{proj:thm-ambient-comparison} requires the further
ambient hypotheses stated there.
The latter theorem identifies the full contact family after the
specified coefficient substitution, not the universal curve-class
family with all of its parameters independent. Distinct curve
classes can have the same $L$-degree, or even the same intersection
number with every boundary component.
Both sides of the theorem use the specified ambient numerical
class lattice $\Lambda$. If one starts with a finer class group,
one must first specify a homomorphism to $\Lambda$ that agrees
with the numerical class of every stable map and permits the
corresponding finite coefficient aggregation. No identification
with an arbitrarily chosen finer coefficient ring is asserted.

The absolute comparison in
Section~\ref{beta:subsec-reconstruction} is used on the full
absolute loop ring before its relative sectors are selected.
It cannot instead be applied directly to the zero-output trace
on $\mathsf A$. Indeed, let
$\epsilon:\mathsf A\to\C$ extract the coefficient of
$\vartheta_0$. Nonnegative additivity of height gives
\[
 \epsilon(ab)=0\qquad
 (a\in\mathsf A_{>0},\ b\in\mathsf A),
 \qquad
 \mathsf A_{>0}=\bigoplus_{j>0}\mathsf A_j.
\]
Thus the positive-height ideal lies in the radical of the pairing
$(a,b)\mapsto\epsilon(ab)$. Equality of these traces alone does
not recover the positive-height multiplication.
For a degeneration satisfying the additional degeneration requirements
but not the ambient hypotheses,
a full comparison therefore still requires a multiplicative
argument: for example, a direct comparison of collision coefficients
with punctured-map invariants for arbitrary output contacts.
Neither the common contact algebra nor the coefficient
substitution alone supplies that argument.

The height grading used throughout follows
\cite[Construction~1.23]{GSIntrinsic}. The independent contact
Rees filtration is not the Proj grading of the absolute
compactification in \cite[Construction~1.24]{GSIntrinsic}.
\end{remark}

\section{The relative mirror of the smooth cubic complement}
\label{mir:sec-cubic-limit}

For the maximal degeneration of a smooth cubic complement used in
\cite[\S3]{VanGarrelRuddatSiebert}, the coefficient is the intersection with the horizontal divisor $D_4$. Write $m_4(p)$ for contact with $D_4$ and $G_k\mathsf A$ for the span of the classes with $m_4(p)\le k$. The two defining relations can be computed on the collision families of this degeneration.

\begin{maintheorem}[The relative loop mirror family for the smooth plane cubic]\label{thm:cubic-projective-comparison}
On the smooth refinement specified in Section~\ref{mir:sec-cubic-limit}, $G$ is a multiplicative filtration of the relative loop algebra. The Rees algebra for horizontal contact has the height-graded presentation
\begin{equation}\label{mir:eq-cubic-loop-rees}
 \bigoplus_{k\ge0}(G_k\mathsf A)q^k
 \ \cong\ 
 \frac{\C[q,A,B,C,H,\mathcal W]}
      {(ABC-H^3,\;H\mathcal W-q(A+B+C))}.
\end{equation}
Here $A,B,C,H$ are the four primitive vertical theta classes of height one, and $\mathcal W=qW$ for the primitive horizontal class $W$ of height zero. Its height Proj at $q=1$ is the relative loop mirror. The horizontal contact Rees algebra is a normal domain and the
height Proj at $q=1$ is a smooth integral surface. After extension
to $\C[[q]]$, its height Proj agrees over $\operatorname{Spec}\C[[q]][\mathcal W]$ with the relative Gross--Siebert mirror specialized by $\beta\mapsto D_4\cdot\beta$.
\end{maintheorem}

\subsection{The smooth fibre and its graded algebras}
Let $E\subset\Pj^2$ be a smooth cubic, $X=\Pj^2\setminus E$ and
$\operatorname{div}\Omega=-E$. We use $E$ as polarization and take $s=\vartheta_{1,E}$, the normalized contact-one fundamental class. Write $V=H^1(E;\bQ)$ and $\langle u,v\rangle=\int_Eu\smile v$.
By the de Rham comparison and the smooth cubic calculation in \cite[Theorems~1.1 and~9.1]{DeRhamLH}, $LH^*_{\Omega}(X)$ is free over $\bQ[s]$ on the coefficient spaces
\[
\begin{array}{c|cccc}
 &1&a(V)&b(V(-1))&\bQ c\cong\bQ(-2)\\ \hline
 \text{degree}&0&1&2&3\\
 \text{initial contact}&0&1&0&1 .
\end{array}
\]
Here $(-1)$ denotes the Tate twist. With the fiber-first orientation of that calculation, the only nonzero pairing of positive-degree generator spaces, up to graded commutativity, is $a(u)b(v)=\langle u,v\rangle c$. For $g\in\bQ[s]$ one has $\Delta(g(s)b(v))=g'(s)a(v)$, and rotation vanishes on the other three free summands. In particular
\[
       LH^0_{\Omega}(X)=\bQ[s],\qquad
       F_m LH^0_{\Omega}(X)=\langle 1,s,\ldots,s^m\rangle .
\]
The contact spectral sequence degenerates at $E_1$ by \cite[\S9.1]{DeRhamLH}. On the Floer side the associated graded in degree zero is $\bQ[t]$ by \cite[Theorem~1.2]{PomerleanoIntrinsic}, so a lift of $t$ gives a filtered degree-zero identification. The elliptic boundary has no zero-dimensional stratum, so Theorem~\ref{surf:thm-loop-floer} does not apply. Moreover the affine mirror does not compute the higher groups:
$LH^3_\Omega(X)\otimes_\bQ\C=\C[s]c$ is free of rank one, whereas
$\bigwedge^3 T_{\Spec\C[s]}=0$.

\begin{proposition}[Loop--Floer BV comparison for the smooth cubic]
\label{mir:prop-cubic-floer}
There is a noncanonical isomorphism of graded BV algebras over $\C$
\[
  LH^*_\Omega(X)\otimes_{\bQ}\C \simeq SH^*_\Omega(X;\C).
\]
No compatibility with the pole and action filtrations is asserted.
\end{proposition}

\begin{proof}
By \cite[Theorems~1.10, 1.12, Case~2, and Appendix~A]{Varolgunes},
the wrapped mirror is the complement $Z$ of an $I_9$ fibre in a
rational elliptic surface; the other singular fibres are three $I_1$ fibres
\cite[Table~7.1]{MirandaPersson}. Write $\pi:Z\to B=\A^1_t$ for the
elliptic fibration. As in Section~\ref{surf:subsec-proof}, the enhanced
wrapped equivalence and closed--open map give
$SH^*\simeq HH^*(\operatorname{Perf}Z)$. Multiplicative HKR
identifies this with the cup and exterior algebra of polyvector
cohomology. The Todd correction is trivial: $K_Z\simeq\mathcal O_Z$
and $H^2(Z,\Omega_Z^2)=0$ since $\pi$ is proper of relative
dimension one over an affine curve.

Let $F$ be the divisor of the three finite singular values and $N$
the scheme of their nodes. The cotangent sequence is
\[
 0\longrightarrow\pi^*\Omega_B^1\longrightarrow\Omega_Z^1
 \longrightarrow I_N\omega_\pi\longrightarrow0.
\]
At a node this is the sequence for $xy=t-t_0$, and the image in the
relative dualizing line is $(x,y)\omega_\pi$. On the compact base
the logarithmic Kodaira--Spencer map for the four singular values is
a nonzero map $\mathcal O(1)\to\mathcal O(-1)\otimes
\Omega_{\Pj^1}^1(\log(F+\infty))\simeq\mathcal O(1)$, hence an
isomorphism. It is nonzero because the fibration is nonisotrivial.
Over $B$ the ordinary connecting map is its twist by $-F$:
$\pi_*I_N\omega_\pi=(\pi_*\omega_\pi)(-F)$, and
$\Omega_B^1=\Omega_B^1(\log F)(-F)$. Evaluation of the relative
dualizing generator at the single node on each singular fibre
also gives $R^1\pi_*I_N\omega_\pi\simeq R^1\pi_*\omega_\pi$.
The long exact sequence therefore gives
\[
 \pi_*\Omega_Z^1=\mathcal O_B\,dt,\qquad
 R^1\pi_*\Omega_Z^1\xrightarrow{\sim} R^1\pi_*\omega_\pi,\qquad
 R^1\pi_*\mathcal O_Z\otimes\Omega_B^1\longrightarrow
 R^1\pi_*\Omega_Z^1\quad\text{zero}.
\]
The inverse image of $1$ under the open--closed isomorphism generates
$HH_2(\operatorname{Perf}Z)=H^0(Z,K_Z)$ over $\C[t]$, by its module
compatibility with the closed--open map \cite[Theorem~1.1]{Ganatra}.
It thus corresponds to a nowhere vanishing form $\eta$.
Under contraction with $\eta$,
the vector field corresponding to $dt$ generates $H^0(T_Z)$.
Its product with $H^1(\mathcal O_Z)$ is zero by the last map,
while wedging with it identifies $H^1(T_Z)$ with
$H^1(\bigwedge^2T_Z)$ by the middle map, up to sign.
The bivector $\eta^{-1}$ pairs $H^1(\mathcal O_Z)$ isomorphically
with the same top summand. Relative duality gives free rank-one
modules for $H^1(\mathcal O_Z)$ and $H^1(\omega_\pi)$ over $\C[t]$.
Thus the HKR algebra has free ranks $1,2,2,1$, zero product of two
degree-one classes, and a perfect degree $1$ by degree $2$ pairing
into degree $3$.

The open--closed map intertwines the Floer BV operator with Connes'
operator \cite[Theorem~5.14]{GanatraCyclic}. By HKR for the cap
product and the mixed complex \cite[Theorem~1.1]{CalaqueRossiVdB}
\cite[\S2]{WeibelCyclic}, this is $d$ on form cohomology after
contraction with $\eta$. For a section $P$ of $\pi$, the class
$\alpha=c_1(\mathcal O_Z(P))$ generates $H^1(Z,\Omega_Z^1)$ by its
relative trace; hence $dt\wedge\alpha$ generates $H^1(Z,\Omega_Z^2)$.
The class $\alpha$ is represented by a \v Cech $d\log$ cocycle, so
$d\alpha=0$. The only nonzero components are
\[
  g\longmapsto g'\,dt,\qquad
  g\alpha\longmapsto g'\,dt\wedge\alpha,\qquad g\in\C[t].
\]
Indeed $d:H^1(\mathcal O_Z)\to H^1(\Omega_Z^1)$ is $\C[t]$-linear
by the vanishing of the $dt$-map above. Its projection to
$H^1(\omega_\pi)$ is the relative derivative, zero on the generic
elliptic fibre, so the map is zero. All other components vanish
by degree or because
$d(g\,dt)=0$.

Thus on the two degree-two generators corresponding to $1,\alpha$,
the BV operator differentiates the coefficient and sends the
generators to the degree-one basis $dt,dt\wedge\alpha$ under
contraction. The pairing $(x,y)\mapsto\Delta(tx)y$ of these
degree-two generators is perfect and alternating by the BV
identity and $xy=0$. Choosing paired bases identifies this pairing
and the differentiation rule with those on the loop side, with
$s\mapsto t$.
\end{proof}

A loop in a fixed smooth fibre has height zero, since the base coordinate is a nonzero constant there. We will identify the height-zero algebra of the relative model by its own primitive horizontal generator. To determine the positive-height multiplication we now work on the total space.

\subsection{The relative degeneration of the cubic}
\label{proj:rem-cubic-gs-model}

Use the degeneration of \cite[\S3.1]{VanGarrelRuddatSiebert}. In
$\Pj(1,1,1,3)_{X,Y,Z,U_3}\times\A^1_\tau$ it is given by
\[
 XYZ=\tau(U_3+f(X,Y,Z)),\qquad
 \overline{\mathcal D}=V(\tau U_3)_{\rm red},
\]
where $f$ is a general cubic. Over $\tau\ne0$ its fibre is $\Pj^2$
with boundary $XYZ=\tau f$. One can arrange a prescribed smooth cubic
$E=V(e)$ at $\tau=1$ by taking a triangle in general position relative
to $E$ and $f=XYZ-\lambda e$ for general $\lambda\ne0$.
The vertices lie off $E$, the sides meet $E$ transversely, and $V(f)$
is smooth by Bertini and transversality at the base points.
Delete from the affine base the finitely many nonzero parameters with
singular boundary. Denote the resulting base by $S$.

We specify a projective SNC model. First blow up the toroidal point
$[0:0:0:1]$ over $0$. Locally this is the vertex of
$\A^3/\mu_3$ for the diagonal action. Its blowup is the total space
of $\mathcal O_{\Pj^2}(-3)$ locally over the cone, and subdivides the
central cone at $h=(e_1+e_2+e_3)/3$, where $e_1,e_2,e_3$ are the
primitive vertical rays. The three resulting cones are unimodular in
$\Z^3+\Z h$. All four vertical rays have height one. Away from the
vertex there are three ordinary double points on the double curves
of the central fibre, away from $U_3=0$. They have equation $xy=\tau v$.
Successively blowing up the strict transforms of two of the three
vertical Weil divisors resolves them projectively: at a node the
first incident divisor has ideal $(x,\tau)$ after relabeling, and
the small resolution has charts $x=\tau t$, $v=ty$ and
$\tau=xt$, $y=tv$. Elsewhere these blowups are isomorphisms wherever
their centres are Cartier. Thus the central fibre has multiplicities
one and is SNC. The horizontal component meets it transversely:
at an outer triple point $U_3=0$ is a coordinate and $\tau$ is a
unit times the product of the two local vertical coordinates.
Together with smoothness of the horizontal family over
$S\setminus\{0\}$ this gives log smoothness.

The total open is affine: over the affine base $S\setminus\{0\}$ it
is the standard affine open $D_+(XYZ-\tau f)$ in the relative projective
plane. On the chart $Z=1$, with coordinates $x,y$, take the rational
volume
\[
       \Omega_V=\frac{d\tau}{\tau}\wedge
                \frac{dx\wedge dy}{xy-\tau f(x,y,1)} .
\]
A scalar normalizes its residue at $\tau=1$. Over $\tau\ne0$ this is the usual relative logarithmic form along the cubic. On the scalar cover of the chart $U_3=1$ put $\tau=xyz/(1+f(x,y,z))$. Writing $\epsilon=x\partial_x+y\partial_y+z\partial_z$, the projective numerator is $\iota_\epsilon(dx\wedge dy\wedge dz)$. Since $xyz-\tau f=\tau$ and $\epsilon(\tau)=3\tau/(1+f)$, the pullback of $\Omega_V$ is $3\,dx\wedge dy\wedge dz/(xyz)$. This computes its simple poles at the generic points of the original vertical components and at the quotient chart. The small resolutions
are isomorphisms in codimension one; the toric subdivision pulls back
the logarithmic torus volume to a logarithmic volume with a simple
pole on the new divisor. All five relative components are good, with
normalized coefficients $a_i=0$.

To obtain the compactification in
Definition~\ref{proj:def-additional-degeneration-requirements},
homogenize the displayed family over $\Pj^1$. On this hypersurface
$V(U_3)$ plus the sum of the fibres over $0$, $\infty$, and the
omitted finite parameters is ample: its class is the restriction of
$\mathcal O(3)\boxtimes\mathcal O(b)$ with $b>0$.
Perform the projective modifications above and resolve the boundary
over the omitted base points, leaving the SNC model over $S$ fixed.
At each blowup the invertible transform of the centre ideal is
relatively ample and is represented by a divisor supported on the
boundary. Adding this divisor to a sufficiently large multiple of the
pullback of the preceding ample boundary gives an ample divisor with
strictly positive coefficients on the entire new boundary. This
proves all the additional degeneration requirements.

Write $A,B,C,H$ for the height-one theta labels on the vertical rays
$e_1,e_2,e_3,h$ and $W$ for the height-zero label of the horizontal
divisor $D_4$. The outer maximal cones are spanned by two cyclically
adjacent $e_i$ and the horizontal ray; the inner cones are spanned
by two such $e_i$ and $h$ \cite[\S3.3]{VanGarrelRuddatSiebert}.
Consequently the common closed coefficient algebra of
Proposition~\ref{proj:prop-classical-comparison} on the smooth
model is the face ring
\[
                \C[A,B,C,H,W]/(ABC,HW).
\]
On the model retaining the quotient point, the central cone
contains the lattice relation $e_1+e_2+e_3=3h$, and its face ring is
$\C[A,B,C,H,W]/(ABC-H^3,HW)$, as in
\cite[(3.13)]{VanGarrelRuddatSiebert}. Their one-parameter
specialization uses $\beta\mapsto D_4\cdot\beta$, which sends
exceptional classes of horizontal degree zero to exponent zero
\cite[Proposition~3.3 and Remark~3.4]{VanGarrelRuddatSiebert}.
This accounts for the distinction between that coefficient direction
and an ample degree on the smooth model.

The cubic degeneration lies outside the ambient comparison of
Theorem~\ref{proj:thm-ambient-comparison}. Its relative boundary
has triple intersections, so every compatible compactification has
maximal boundary. Its single horizontal ray gives $d_0=1$.
The full ambient volume condition would instead give $d_0=2$ by
Theorem~\ref{proj:prop-algebra}. We therefore compute fusion on the
total space of the pencil.

\subsection{The two cubic fusion relations}
\label{mir:subsec-cubic-fusion}

Use the same letters $A,B,C,H,W$ for the normalized loop theta classes of the five rays. If $n=(n_A,n_B,n_C,n_H,n_W)$
is supported on a cone, put $\delta(n)=n_W$.  Thus $G_k\mathsf A$ is the span of the $\vartheta_n$ with $\delta(n)\le k$.

\begin{proof}[Proof of the presentation and comparison in Theorem~\ref{thm:cubic-projective-comparison}]
\emph{Possible outputs.}
Use $[X_1:X_2:X_3:U_3]$ for the weighted homogeneous coordinates
and $\tau$ for the pencil parameter. On $U_3\ne0$ take the quotient
chart $U_3=1$ with coordinates $x_1,x_2,x_3$ up to their simultaneous
multiplication by $\mu_3$. It has equation
\[
 x_1x_2x_3=\tau(1+f(x_1,x_2,x_3)).
\]
The three functions $g_i=X_i^3/U_3=x_i^3$ are regular on the open
target. At the generic loop with label $n$ their orders are
\begin{equation}\label{mir:eq-cubic-orders}
 v_i(n)=3n_i+n_H-n_W,\quad i=A,B,C,\qquad
 \sum_i v_i(n)=3h(n)-3\delta(n).
\end{equation}
Here $i=A,B,C$ refers to $X_1,X_2,X_3$, respectively. Indeed,
at the generic point of each original central component exactly
its corresponding coordinate has a simple zero. The exceptional
valuation over the quotient point is
$(\tfrac13,\tfrac13,\tfrac13)$ on the $x_i$, and $U_3$ has a simple
zero along the horizontal divisor. These orders add on each contact
stratum. To check this at intersections, near the quotient point
$1+f$ is a unit and the divisors are toric. On an outer triple
stratum, for example $X_3=1$, the coordinates $X_1,X_2,U_3$
give $\tau=X_1X_2/(U_3+f(X_1,X_2,1))$ with unit denominator.
The generic points of the double strata avoid the three nodes.
These charts, and their generizations, give the asserted orders.

A nonzero coefficient of $\vartheta_{n'}\vartheta_{n''}$ at
$\vartheta_n$ requires
\begin{equation}\label{mir:eq-cubic-order-bounds}
             v_i(n)\ge v_i(n')+v_i(n'')\quad(i=A,B,C).
\end{equation}
Indeed, take a geometric normalization branch of the reduced
horizontal contact closure over a generic point of the output
component, as in Section~\ref{sec:collision-branches}.
Write $s=t^e$ for the collision parameter on the branch,
$\zeta$ for the source coordinate, and $d_1,d_2$ for the two marks
(distinct multiples of $s$). The pulled-back $g_i$ belongs to
$K[[t,\zeta]][((\zeta-d_1)(\zeta-d_2))^{-1}]$.
Its orders at the marked primes are at least the two prescribed
generic orders. After division by
$(\zeta-d_1)^{v_i(n')}(\zeta-d_2)^{v_i(n'')}$ it is regular,
by factoriality. Reduction modulo $t$ proves the inequality.
Height is additive, so summing proves multiplicativity of
$G$.

For inputs with zero horizontal contact the three inequalities
are equalities and $n_W=0$. For $A,B$ they give the unique output
with coordinates $(1,1,0,0,0)$, denoted $A+B$ as a contact label.
For $H,H$ the unique output is $2H$. For either $2H,H$ or
$A+B,C$ they give $3n_i+n_H=3$ for each $i$. Since no cone
contains all of $A,B,C$, the unique output is $3H$. The common-cone
leading product in Proposition~\ref{proj:lem-contact-basis} thus
gives $AB=\vartheta_{A+B}$, $H^2=\vartheta_{2H}$, and
$H^3=\vartheta_{3H}$, with multiplicity one.

For $W,H$ the output has height one and all $v_i(n)\ge0$.
An original central ray together with positive horizontal contact
would have a negative $v_i$. The remaining candidates are
$A,B,C,H$. To exclude $H$, use the $\mu_3$-torsor of the chart
$U_3=1$ over the open target. It is free there because the origin
lies over $\tau=0$. Its Kummer exponent around a marked prime is
the order of $g_i$ modulo $3$, using any generically nonzero
coordinate. The sum of the input exponents gives the output
exponent. In fact the punctured source ring above is factorial,
so its Picard group vanishes. Its units are products of powers of
the two marked equations and a unit of $K[[t,\zeta]]$; the latter
has a cube root for algebraically closed $K$. Thus a torsor is
represented by the corresponding product of marked powers
modulo cubes, and setting $t=0$ adds the exponents. The inputs
$W,H$ have exponents $-1,1$ and the candidate $H$ has exponent
$1$.

\emph{Multiplicities.}
We compute on geometric branches over a fixed generic output loop.
By \eqref{normal:eq-residue}, a geometric branch contributes the
order of $s$ on its normalization. The following local parametrizations give
one branch of order one for each of the surviving outputs.

Put $P=\zeta-d_1$ and $Q=\zeta-d_2$. In the chart $U_3=1$, write
$M_{ijk}=x_1^ix_2^jx_3^k$ for $i+j+k=3$. These invariant cubics generate the coordinate ring of $\A^3/\mu_3$. Together with $\tau$ and the inverses of the omitted base factors they determine a map to the open target.

For $\vartheta_{A+B}C$, attach $P$ to the $A+B$ mark and $Q$ to the $C$ mark. On a branch over the generic $3H$ output, every divided invariant
\[
    M'_{ijk}=M_{ijk}/(P^{i+j}Q^k)
\]
is regular by the marked orders. Its value at $t=\zeta=0$ is nonzero because the output direction is general on the exceptional $\Pj^2$. The divided invariants satisfy the Veronese identities. They are determined by the three free unit series
\[
  T=M'_{300},\qquad R=M'_{210}/T,\qquad V=M'_{201}/T,
  \qquad M'_{ijk}=T R^j V^k .
\]
Indeed these are the coordinates on the open $M'_{300}\ne0$ of the affine Veronese cone. The pencil parameter is recovered as $\tau=M_{111}/(1+f)$, where $f$ denotes the corresponding linear combination of the original $M_{ijk}$. Its denominator is a unit at the closed point. Conversely three such units give the required contacts: on the scalar cover the coordinates are $(Pa,PaR,QaV)$, with $a^3=T$. At the first mark the third coordinate is nonzero, and at the second the first two are nonzero. The invariant formulas construct the family independently of the choice of cube root.

For $HW$ take $P=\zeta-d_H$ and $Q=\zeta-d_W$. Over a generic output $A$, set
\[
 M'_{ijk}=\frac{Q}{P}M_{ijk},\quad T=M'_{030},\quad
 R=M'_{021}/T,\quad V=M'_{120}/T,\quad u=\tau/P .
\]
Marked divisibility again makes $M'_{ijk}$ and $u$ regular. At the special point $T,R,u$ are units, and $V$ vanishes. The divided Veronese coordinates give $M'_{ijk}=T V^i R^k$. Cancelling the marked factors in the pencil equation gives
\begin{equation}\label{mir:eq-cubic-mixed-equation}
           T V R=u\bigl(Q+P T f(V,1,R)\bigr).
\end{equation}
Conversely, given unit series $T,R,u$ with their prescribed reductions, this equation uniquely determines $V$ in the completed source ring: the derivative in $V$ at the closed point is $TR$, a unit. It recovers all invariant coordinates on the punctured source. At the $H$ mark the right side is $uQ\ne0$, giving normal orders $(1/3,1/3,1/3)$ on the scalar cover. At the $W$ mark $f(0,1,R(0,0))\ne0$ for the general output direction, so all three normal orders are $-1/3$ and $\tau\ne0$. These are the required exact contacts at separated marks. Permuting the coordinates gives the same parametrization at $B$ and $C$. Both parametrizations use functions on the quotient itself, so taking a scalar cover contributes no degree to either multiplicity.

We detail how these parametrizations count geometric branches.
In either case first take the three free series equal to their
prescribed reductions in $K[[\zeta]]$ and use the marks with
parameter $s$ itself. This gives a collision over $K[[s]]$ with
the chosen special loop. For an arbitrary normalized branch with
$s=t^e$, interpolate each free series $b$ by
$b_0+\lambda(b-b_0)$, where $b_0$ denotes its reduction at
$t=0$. In the mixed case solve \eqref{mir:eq-cubic-mixed-equation}
over $K[\lambda][[\zeta,t]]$ by the same unit derivative.
The resulting invariant coordinates are regular away from the two marked primes and have the stated input orders there. In both parametrizations $\tau$ is a product of marked factors and a unit, and $\tau-c_a$ is a unit since $c_a\ne0$. Thus the reconstructed punctured source maps to the chosen total open. These functions define a family in the collision pole stage: for any affine generator
with prescribed pole bound, multiplication by its two marked
denominators is regular by marked divisibility. Substitution in
the completed marked-source algebra is justified by
\eqref{beta:eq-complete-marked-source} (translate one mark to zero).
All special loops agree. Lift with the same special point to the
nice chart of the collision family. As in the interpolation
argument of Section~\ref{sec:collision-branches}, the completed
strict-henselian local ring of the horizontal closure at the
generic output maps to the domain $K[\lambda][[t]]$.
Its kernel and the two endpoint kernels are minimal primes since they avoid $s$ in a one-dimensional reduced local ring. Both endpoint kernels contain the interpolation kernel, so all three coincide. Every branch therefore contains the same
unramified family with the three free series fixed.
On this branch the injection into $K[[s]]$ extends to the
normalization and gives $\ord(s)=1$. This proves both
\[
                 ABC=H^3,\qquad HW=A+B+C .
\]

\emph{Presentation and coefficient direction.}
Call a monomial standard if its support lies in one of the six
maximal cones. Equivalently, it is divisible by neither $ABC$
nor $HW$. Since these cones are unimodular, the standard monomials
correspond bijectively to the contact labels. Their loop products
have leading class $\vartheta_n$ with coefficient one in the ample
contact filtration, by Proposition~\ref{proj:lem-contact-basis}.
They form a basis by induction in ample contact weight. In this
induction all lower terms have horizontal order at most that of
the monomial by \eqref{mir:eq-cubic-order-bounds}. Thus the
standard monomials with $W$-exponent at most $k$ are a basis
of $G_k\mathsf A$.

Send $\mathcal W$ to $qW$ and each of $A,B,C,H$ to the
corresponding loop class. The two relations give a surjection
in \eqref{mir:eq-cubic-loop-rees}. Reduction by the monic
relations expresses every polynomial as a $\C[q]$-linear
combination of standard monomials: give $A,B,C,\mathcal W$
weight two, $H$ weight one and $q$ weight zero, so each reduction
lowers the weight. The images of those monomials are the
independent loop basis elements times the corresponding powers
of $q$. This proves injectivity. The only standard monomials of height zero are the powers of $\mathcal W$, so the height-zero algebra is $\C[q,\mathcal W]$. Van Garrel--Ruddat--Siebert use curve
coefficient $q^{D_4\cdot\beta}$, where $D_4$ is the horizontal
boundary. Their Proposition~3.3 gives precisely
\eqref{mir:eq-cubic-loop-rees} after extension to $\C[[q]]$.
It identifies the height-zero algebras $\C[[q]][\mathcal W]$ and hence the height Proj schemes with their structure maps. Reduction modulo every $q^N$ also identifies their formal completions.
\end{proof}

\begin{corollary}\label{mir:cor-cubic-normality}
The relative loop algebra $\mathsf A$, its polynomial horizontal
contact Rees algebra in \eqref{mir:eq-cubic-loop-rees}, and every
fibre of this Rees algebra at $q\ne0$ are normal domains.
Their height Proj schemes are normal. At $q=1$ the relative loop
mirror family is a smooth integral surface. The affine fibre at $q=0$ is
reduced and has four irreducible components.
\end{corollary}

\begin{proof}
At $q=1$ eliminate $C$ using $C=HW-A-B$. The remaining equation
is $ABH W=H^3+AB(A+B)$. Its two coefficients as a polynomial in
$W$ are coprime in $\C[A,B,H]$, so it defines a domain.
On $H\ne0$ the original presentation gives the torus with
coordinates $A,B,H$. On $H=0$ one has $ABC=A+B+C=0$.
At a point with $(A,B,C)\ne(0,0,0)$, exactly one of $A,B,C$
vanishes and the other two are nonzero. The gradients of
$ABC-H^3$ and $HW-A-B-C$ are then independent. The remaining
locus $A=B=C=H=0$ is a line in the threefold. The hypersurface
thus satisfies Serre's conditions $R_1$ and $S_2$, proving the
assertion for $\mathsf A$. This line is the irrelevant locus.
The punctured cone is smooth, and on each standard open the invertible
height-one coordinate splits off a $\Gm$-factor. Thus the height Proj
at $q=1$ is smooth. Inverting $q$ identifies the Rees
algebra with $\mathsf A[q,q^{-1}]$ by $\mathcal W=qW$.

The fibre at zero of \eqref{mir:eq-cubic-loop-rees} is the complete intersection
$V(ABC-H^3,H\mathcal W)$. Its components are
$V(\mathcal W,ABC-H^3)$ and the three linear spaces
$V(H,A)$, $V(H,B)$, $V(H,C)$. The first is generically smooth
where $H\ne0$. On the second, $BC\mathcal W\ne0$ generically,
and the two equations give $H=A=0$ there. The same verification
applies to the last two components. The fibre is therefore
generically reduced and Cohen--Macaulay, hence reduced.
Lemma~\ref{normal:lem-rees} now gives normality of the horizontal
Rees algebra. Its homogeneous localizations have normal height-zero
subrings, which proves the assertion about the total Proj.
\end{proof}

The fibre at $q=1$ of the polynomial presentation
has height-zero algebra $\C[W]$. The smooth-fibre calculation of
\cite[Theorem~9.1]{DeRhamLH} identifies this polynomial base with
$LH^0_\Omega(\Pj^2\setminus E)\otimes_\F\C$ by sending $W$
to the chosen contact-one generator. The two positive-height
relations use the total space of the pencil. Horizontal contact
assigns degree zero to the four central rays, so its parameter
records a different coefficient specialization from the ample
polarization in Theorem~\ref{proj:thm-ambient-comparison}.

\section{Examples of the Nash ideal for surface mirrors}
\label{nash:examples}

We compute the ideal of Corollary~\ref{nash:cor} for a family of
positive log Calabi--Yau surfaces. All members are smooth on the
original side. The affine loop mirror has a singular subscheme of
length which can be read from three brackets.

\begin{example}[Blow-ups on one boundary component]\label{nash:ex-am}
Fix $k\ge1$ and distinct $b_1,\ldots,b_k\in\C^*$. Start with the
toric pair $(\Pj^1_x\times\Pj^1_w,D_{\rm tor})$, blow up the points
$(0,b_i)$, and let $D$ be the strict transform of the toric boundary.
The complement is
\[
 X=\{xy=\textstyle\prod_{i=1}^k(w-b_i)\}
       \subset\A^2_{x,y}\times\Spec\C[w^{\pm1}].
\]
Indeed, away from the other three boundary components the blow-up
chart retaining the exceptional curves minus their boundary points
has coordinate $y=\prod_i(w-b_i)/x$.
The roots are simple, so $X$ is smooth. These boundary blow-ups
preserve $K_M+D\sim0$ and the four boundary nodes. If $\pi$ is the
blow-down, the class $\pi^*\mathcal O(N,N)-\sum_i E_i$ is ample
for $N\gg0$. It has a boundary representative with coefficient $1$
on the transform of $x=0$, coefficient $N-1$ on $x=\infty$, and
positive coefficients summing to $N$ on $w=0,\infty$. Thus the
hypotheses of Corollary~\ref{nash:cor} hold.

For this toric model the distinguished smooth mirror interior $Z$
is obtained by doing all $k$ blow-ups successively at $w=-1$ on
the strict transform of $x=0$
\cite[\S2.1.1]{HackingKeating}, as in the algorithm following
\cite[Theorem~1.4, Case~1]{Varolgunes}. The surface comparison
in Section~\ref{surf:subsec-proof} identifies $R$ with
$\Gamma(Z,\mathcal O_Z)$. Put $z=w+1$. At the $i$th blow-up the
chart meeting the strict boundary has coordinates $z,x/z^i$.
On its exceptional curve $E_i$ one has
$\ord_{E_i} z=1$, $\ord_{E_i}x=i$, and $x/z^i$ has
transcendental residue at the generic point. On the dense torus
a regular function is a Laurent polynomial
$\sum_j a_j(w)x^j$, with $a_j\in\C[w^{\pm1}]$. Its order along
$E_i$ equals $\min_j(\ord_{w=-1}a_j+ij)$, since the terms attaining
this minimum have distinct powers of the transcendental residue.
The curves $E_i$ are the only codimension-one components of the
complement of the torus in $Z$. Normality therefore gives the
necessary and sufficient conditions $z^{-kj}\mid a_j$ for every
$j<0$. We obtain
\[
 R=\C[w^{\pm1},x,z^k/x]
   \cong\C[x,y,w^{\pm1}]/\bigl(xy-(w+1)^k\bigr).
\]
Here $y$ on the mirror denotes $z^k/x$.

Use the residue generator associated to $F=xy-z^k$ and
$dx\wedge dy\wedge dz$. By Theorem~\ref{pv:thm}(ii) there is
$a\in L^2$ whose symbol is its inverse. In the sign convention of
Section~\ref{pv:subsec-proof}, put
$P(f,g)=\sigma_2(a)(f,g)=-\{\{a,f\},g\}$. The Jacobian computation
in the proof of Corollary~\ref{nash:cor} gives
\[
 P(y,z)=y,\qquad P(z,x)=x,\qquad P(x,y)=-kz^{k-1}.
\]
Replacing $a$ by $u_\Omega$ multiplies all three values by the same
unit. For $k=1$ the mirror is the smooth hyperbola complement
$\{xy\ne1\}$ and $I=R$. For $k=m+1\ge2$, its unique singular
point is $(x,y,w)=(0,0,-1)$, of type $A_m$, and
\[
 I=(x,y,z^m),\qquad R/I\simeq \C[z]/(z^m),\qquad
 \dim_{\C}R/I=m .
\]
Thus the ideal distinguishes the scheme structures for different
$m$ even though their underlying singular loci are all single points.
The loop calculation holds for the whole family. Its interpretation
by brackets in ordinary $SH^*$ uses
Corollary~\ref{nash:cor-sh}.
\end{example}


\begin{thebibliography}{99}

\bibitem{AbramovichChenLogII}
D.~Abramovich and Q.~Chen,
\emph{Stable logarithmic maps to Deligne--Faltings pairs II},
Asian J. Math. \textbf{18} (2014), no.~3, 465--488.
\href{https://arxiv.org/abs/1102.4531}{arXiv:1102.4531}.

\bibitem{ACGSPunctured}
D.~Abramovich, Q.~Chen, M.~Gross, and B.~Siebert,
\emph{Punctured logarithmic maps},
Memoirs of the European Mathematical Society \textbf{15} (2025).
\href{https://doi.org/10.4171/MEMS/15}{doi:10.4171/MEMS/15}.

\bibitem{BBDTrace}
A.~A.~Beilinson, J.~Bernstein and P.~Deligne,
\emph{Faisceaux pervers},
Ast\'erisque \textbf{100} (1982), 5--171.

%\bibitem{LoopMirrorData} N.~Budur, \emph{What determines an intrinsic loop mirror? Primitive moments, tropical reciprocity and Hodge theory}, manuscript, 17 December 2026.

\bibitem{LoopsMirrors}
N.~Budur,
\emph{Loops and mirrors},  \href{https://arxiv.org/abs/2611.14110}{arXiv:2611.14110} (version used here is from 14 December 2026). 

\bibitem{DeRhamLH} ---,
\emph{De Rham loop cohomology},  December 17, 2026.

\bibitem{CalaqueRossiVdB}
D.~Calaque, C.~A.~Rossi, and M.~Van den Bergh,
\emph{C\u{a}ld\u{a}raru's conjecture and Tsygan's formality},
Ann. of Math. (2) \textbf{176} (2012), no.~2, 865--923.
\href{https://doi.org/10.4007/annals.2012.176.2.4}
{doi:10.4007/annals.2012.176.2.4}.

\bibitem{CalaqueVdB}
D.~Calaque and M.~Van den Bergh,
\emph{Hochschild cohomology and Atiyah classes},
Adv. Math. \textbf{224} (2010), no.~5, 1839--1889.
\href{https://doi.org/10.1016/j.aim.2010.01.012}{doi:10.1016/j.aim.2010.01.012}.

\bibitem{CDRGG}
B.~Chantraine, G.~Dimitroglou Rizell, P.~Ghiggini, and R.~Golovko,
\emph{Geometric generation of the wrapped Fukaya category of
Weinstein manifolds and sectors},
Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{57} (2024), no.~1, 1--85.
\href{https://doi.org/10.24033/asens.2570}{doi:10.24033/asens.2570}.

\bibitem{deFernexDocampo}
T.~de Fernex and R.~Docampo,
\emph{Jacobian discrepancies and rational singularities},
J. Eur. Math. Soc. \textbf{16} (2014), no.~1, 165--199.
\href{https://doi.org/10.4171/JEMS/430}{doi:10.4171/JEMS/430}.

\bibitem{DelignePeriod}
P.~Deligne, \emph{Th\'eorie de Hodge II},
Publ. Math. IH\'ES \textbf{40} (1971), 5--57.



\bibitem{Druel}
S.~Druel,
\emph{The Zariski--Lipman conjecture for log canonical spaces},
Bull. Lond. Math. Soc. \textbf{46} (2014), no.~4, 827--835.
\href{https://doi.org/10.1112/blms/bdu040}{doi:10.1112/blms/bdu040}.

\bibitem{DuistermaatKallen}
J.~J.~Duistermaat and W.~van der Kallen,
\emph{Constant terms in powers of a Laurent polynomial},
Indag. Math. (N.S.) \textbf{9} (1998), no.~2, 221--231.
\href{https://doi.org/10.1016/S0019-3577(98)80020-7}{doi:10.1016/S0019-3577(98)80020-7}.

\bibitem{FSperiod}
S.~Filipazzi and R.~Svaldi,
\emph{On the connectedness principle and dual complexes for
generalized pairs},
Forum Math. Sigma \textbf{11} (2023), e33.
\href{https://arxiv.org/abs/2010.08018v3}{arXiv:2010.08018v3}.

\bibitem{FujinoTrace}
O.~Fujino, \emph{Fundamental theorems for the log minimal model
program}, Publ. Res. Inst. Math. Sci. \textbf{47} (2011), 727--789.
\href{https://www.math.kyoto-u.ac.jp/~fujino/fundamental-rims01.pdf}{Author's version}.

\bibitem{Ganatra}
S.~Ganatra,
\emph{Symplectic cohomology and duality for the wrapped Fukaya category},
preprint (2013),
\href{https://arxiv.org/abs/1304.7312v1}{arXiv:1304.7312v1}.

\bibitem{GanatraCyclic}
S.~Ganatra,
\emph{Cyclic homology, $S^1$-equivariant Floer cohomology, and
Calabi--Yau structures},
Geom. Topol. \textbf{27} (2023), no.~9, 3461--3584.
\href{https://doi.org/10.2140/gt.2023.27.3461}
{doi:10.2140/gt.2023.27.3461}.

\bibitem{GKKP}
D.~Greb, S.~Kebekus, S.~J.~Kov\'acs, and T.~Peternell,
\emph{Differential forms on log canonical spaces},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{114} (2011), 87--169.
\href{https://doi.org/10.1007/s10240-011-0036-0}{doi:10.1007/s10240-011-0036-0}.

\bibitem{GromanReconstruction}
Y.~Groman,
\emph{Closed-string mirror reconstruction in dimension four},
preprint (2026),
\href{https://arxiv.org/abs/2611.41801}{arXiv:2611.41801}.

\bibitem{GSCanonical}
M.~Gross and B.~Siebert,
\emph{The canonical wall structure and intrinsic mirror symmetry},
Invent. Math. \textbf{229} (2022), 1101--1202.
\href{https://doi.org/10.1007/s00222-022-01126-9}
{doi:10.1007/s00222-022-01126-9}.

\bibitem{GSIntrinsic}
M.~Gross and B.~Siebert,
\emph{Intrinsic mirror symmetry},
J. Amer. Math. Soc. \textbf{39} (2026), 313--451.
\href{https://arxiv.org/abs/1909.07649v3}{arXiv:1909.07649v3}.

\bibitem{GSLogGW}
M.~Gross and B.~Siebert,
\emph{Logarithmic Gromov--Witten invariants},
J. Amer. Math. Soc. \textbf{26} (2013), no.~2, 451--510.
\href{https://doi.org/10.1090/S0894-0347-2012-00757-7}
{doi:10.1090/S0894-0347-2012-00757-7}.

\bibitem{GHSperiod}
M.~Gross, P.~Hacking and B.~Siebert,
\emph{Theta functions on varieties with effective anti-canonical class},
\href{https://arxiv.org/abs/1601.07081v4}{arXiv:1601.07081v4}.

\bibitem{EGAIV3}
A.~Grothendieck, with J.~Dieudonn\'e,
\emph{\'El\'ements de g\'eom\'etrie alg\'ebrique IV. \'Etude locale des
sch\'emas et des morphismes de sch\'emas, troisi\`eme partie},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{28} (1966), 5--255.
\href{https://doi.org/10.1007/BF02684343}{doi:10.1007/BF02684343}.

\bibitem{HackingKeating}
P.~Hacking and A.~Keating,
\emph{Homological mirror symmetry for log Calabi--Yau surfaces},
with an appendix by W.~Lutz,
Geom. Topol. \textbf{26} (2022), no.~8, 3747--3833.
\href{https://doi.org/10.2140/gt.2022.26.3747}{doi:10.2140/gt.2022.26.3747}.

\bibitem{HartPeriod}
R.~Hartshorne, \emph{On the de Rham cohomology of algebraic varieties},
Publ. Math. IH\'ES \textbf{45} (1975), 5--99.

\bibitem{JohnstonComparison}
S.~Johnston,
\emph{Comparison of non-Archimedean and logarithmic mirror constructions
via the Frobenius structure theorem},
J. Lond. Math. Soc. \textbf{110} (2024), no.~5, e12998.
\href{https://doi.org/10.1112/jlms.12998}{doi:10.1112/jlms.12998}.
Version with the numbering used here:
\href{https://arxiv.org/abs/2204.00940v3}{arXiv:2204.00940v3}.

\bibitem{JohnstonRoot}
S.~Johnston,
\emph{Intrinsic mirror symmetry and Frobenius structure theorem via
Gromov--Witten theory of root stacks},
preprint (2024),
\href{https://arxiv.org/abs/2403.05376}{arXiv:2403.05376}.

\bibitem{JohnstonPeriod}
S.~Johnston,
\emph{Quantum periods, toric degenerations and intrinsic mirror symmetry},
preprint (2025),
\href{https://arxiv.org/abs/2501.01408v3}{arXiv:2501.01408v3}.

\bibitem{KawakitaPeriod}
M.~Kawakita, \emph{Inversion of adjunction on log canonicity},
Invent. Math. \textbf{167} (2007), 129--133.
\href{https://arxiv.org/abs/math/0511254v2}{arXiv:math/0511254v2}.

\bibitem{KeelYu}
S.~Keel and T.~Y.~Yu,
\emph{The Frobenius structure theorem for affine log Calabi--Yau
varieties containing a torus},
Ann. of Math. (2) \textbf{198} (2023), no.~2, 419--536.
\href{https://arxiv.org/abs/1908.09861v2}{arXiv:1908.09861v2}.

\bibitem{KWYTrace}
S.~Keel, L.~White and T.~Y.~Yu,
\emph{Log Calabi--Yau mirror symmetry and non-archimedean disks},
preprint (2026),
\href{https://arxiv.org/abs/2411.04067v2}{arXiv:2411.04067v2}.

\bibitem{KellerDG}
B.~Keller,
\emph{On differential graded categories},
International Congress of Mathematicians, Vol.~II (Madrid, 2006),
Eur. Math. Soc., Z\"urich, 2006, pp.~151--190.
\href{https://doi.org/10.4171/022-2/8}{doi:10.4171/022-2/8}.

\bibitem{KollarFamiliesTrace}
J.~Koll\'ar, \emph{Families of varieties of general type},
with the collaboration of K.~Altmann and S.~Kov\'acs,
Cambridge Tracts in Mathematics \textbf{231}, Cambridge University
Press, 2023. Numbering as in the
\href{https://web.math.princeton.edu/~kollar/FromMyHomePage/modbook.pdf}
{author's version of 30 August 2021}, pp.~170--171.

\bibitem{KMTrace}
J.~Koll\'ar and S.~Mori, \emph{Birational geometry of algebraic varieties},
Cambridge Tracts in Mathematics \textbf{134},
Cambridge University Press, 1998.

\bibitem{KollarLinks}
J.~Koll\'ar, \emph{Sources of log canonical centers},
\href{https://arxiv.org/abs/1107.2863v3}{arXiv:1107.2863v3}.

\bibitem{KollarSingTrace}
J.~Koll\'ar, \emph{Singularities of the minimal model program},
with the collaboration of S.~Kov\'acs,
Cambridge Tracts in Mathematics \textbf{200},
Cambridge University Press, 2013.

\bibitem{LaiZhou}
J.~Lai and Y.~Zhou,
\emph{Mirror symmetry for log Calabi--Yau surfaces II},
Compos. Math. \textbf{161} (2025), no.~8, 2025--2090.
\href{https://doi.org/10.1112/S0010437X25007080}{doi:10.1112/S0010437X25007080}.
We use the numbering of
\href{https://arxiv.org/abs/2201.12703v3}{arXiv:2201.12703v3}.

\bibitem{MandelTrace}
T.~Mandel,
\emph{Tropical theta functions and log Calabi--Yau surfaces},
Selecta Math. (N.S.) \textbf{22} (2016), no.~3, 1289--1335.
\href{https://doi.org/10.1007/s00029-015-0221-y}{doi:10.1007/s00029-015-0221-y}.

\bibitem{MirandaPersson}
R.~Miranda and U.~Persson,
\emph{On extremal rational elliptic surfaces},
Math. Z. \textbf{193} (1986), 537--558.

\bibitem{MiyaokaMoriTrace}
Y.~Miyaoka and S.~Mori, \emph{A numerical criterion for
uniruledness}, Ann. of Math. \textbf{124} (1986), 65--69.

\bibitem{PomerleanoIntrinsic}
D.~Pomerleano,
\emph{Intrinsic mirror symmetry and categorical crepant resolutions},
preprint (2021),
\href{https://arxiv.org/abs/2103.01200}{arXiv:2103.01200}.

\bibitem{SaitoTrace}
M.~Saito, \emph{Modules de Hodge polarisables},
Publ. Res. Inst. Math. Sci. \textbf{24} (1988), 849--995.

\bibitem{LF}
\emph{The Loop--Floer conjecture},
companion manuscript, Loop Cohomology project (2026).

\bibitem{Stacks}
The Stacks Project Authors,
\emph{The Stacks Project},
\url{https://stacks.math.columbia.edu}.

\bibitem{VanGarrelRuddatSiebert}
M.~van Garrel, H.~Ruddat, and B.~Siebert,
\emph{Intrinsic enumerative mirror symmetry: Takahashi's log mirror
symmetry for $(\Pj^2,E)$ revisited},
J. Math. Study \textbf{58} (2025), no.~4, 575--609.
\href{https://doi.org/10.4208/jms.v58n4.25.12}
{doi:10.4208/jms.v58n4.25.12}.
The section and proposition numbers used here refer to
\href{https://arxiv.org/abs/2505.22380v2}{arXiv:2505.22380v2}.

\bibitem{Varolgunes}
U.~Varolg\"une\c{s},
\emph{Homological mirror symmetry for affine log Calabi--Yau surfaces},
preprint (2026),
\href{https://arxiv.org/abs/2608.13779v1}{arXiv:2608.13779v1}.

\bibitem{WeibelCyclic}
C.~A.~Weibel,
\emph{Cyclic homology for schemes},
Proc. Amer. Math. Soc. \textbf{124} (1996), no.~6, 1655--1662.
\href{https://doi.org/10.1090/S0002-9939-96-02913-9}
{doi:10.1090/S0002-9939-96-02913-9}.

\end{thebibliography}
\end{document}